\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\renewcommand{\needspace}[1]{\Needspace*{#1}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}

\newcommand{\Spin}{\mathrm{Spin}}

\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\fsl}{\mathfrak{sl}}

\newcommand{\isosum}{\boxplus}
\newcommand{\fg}{\mathfrak{g}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\Lie}{\operatorname{Lie}}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}

\begin{document}

\title[The image of the adjoint lifting from $\mathrm{GL}_3$]{The image of the adjoint lifting from $\texorpdfstring{\boldsymbol{\mathrm{GL}_3}}{GL₃}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{January 1, 2027}
\hypersetup{pdftitle={The image of the adjoint lifting from GL₃},pdfauthor={Manvir Jaswal},pdfkeywords={Functoriality, adjoint lifting, automorphic descent, Eisenstein series on E₈, Fourier coefficients, nilpotent orbits}}

\begin{abstract}
Let $F$ be a number field. We prove a conjecture of Takanashi: if the Satake classes of a cuspidal automorphic representation of $\mathrm{GL}_8$ over $F$ meet the image of the adjoint representation of $\mathrm{PGL}_3(\mathbb{C})$ at almost all places, then at almost all places they are the adjoint images of the Satake classes of a cuspidal automorphic representation of $\mathrm{GL}_3$. The proof is unconditional: it is a descent from a residual Eisenstein series on $E_8$ to $\mathrm{SL}_3$, by a Fourier coefficient attached to the nilpotent orbit $E_6(a_1)$. A companion paper applies the theorem to the functorial transfer from the exceptional group $G_2$ to $\mathrm{GL}_7$.
\end{abstract}

\maketitle
\enlargethispage{2pt}
\contents

\section{Introduction}\label{sec:intro}

Let $F$ be a number field with ring of adeles $\A$. We write $c(\Pi_v)$ for the Satake class of an automorphic representation $\Pi$ at a place $v$ where it is unramified, a semisimple conjugacy class of the dual group. The dual group of $\SL_3$ is $\PGL_3(\C)$, which acts on its Lie algebra by the adjoint representation $\Ad\colon\PGL_3(\C)\to\GL(\fsl_3)=\GL_8(\C)$, and the principle of functoriality predicts a lifting along $\Ad$ from $\SL_3$, or from $\GL_3$, to $\GL_8$. Gan, Shin and Takanashi obtain it in its weak form: every cuspidal automorphic representation $\tau$ of $\GL_3(\A)$ has an adjoint lift $\Ad\tau$, an isobaric automorphic representation of $\GL_8(\A)$ with $c((\Ad\tau)_v)=\Ad(c(\tau_v))$ for almost all places $v$ \cite[Corollary~3.11]{GST26}. This paper shows that the cuspidal representations of $\GL_8(\A)$ in the image of this lifting are characterized by their Satake classes. For $\GL_2$ in place of $\GL_3$ this is known: a cuspidal automorphic representation $\Pi$ of $\GL_3(\A)$ whose Satake classes meet the image of $\Ad\colon\PGL_2(\C)\to\GL_3(\C)$ at almost all places has trivial central character and is self-dual, by strong multiplicity one \cite[Theorem~4.4]{JS81}. It is then the adjoint lift of Gelbart and Jacquet \cite[Theorem~9.3]{GJ78} of a cuspidal automorphic representation of $\GL_2(\A)$, by Flicker \cite[Part~1, Theorem~V.2.7(4)]{Fli06}, who obtains it as a lift from $\SL_2$, and by Ramakrishnan \cite[Theorem~A]{Ram14}. Our result has an application to the functorial transfer from the exceptional group $G_2$ to $\GL_7$.

By the eigenvalues of an element of $\PGL_3(\C)$ we mean those of a lift to $\GL_3(\C)$, which are determined up to a common factor. An element of $\PGL_3(\C)$ whose eigenvalues $\lambda_1,\lambda_2,\lambda_3$ have successive ratios $a=\lambda_1/\lambda_2$ and $b=\lambda_2/\lambda_3$ acts on $\fsl_3$ with eigenvalues
\begin{equation}\label{eq:shape}
1,\ 1,\ a,\ a^{-1},\ b,\ b^{-1},\ ab,\ (ab)^{-1}.
\end{equation}
We say that an element of $\GL_8(\C)$ \emph{has $G_2$ shape} if its eigenvalues, with multiplicity, are those of \eqref{eq:shape} for some $a,b\in\C^\times$. A semisimple class of $\GL_8(\C)$ has $G_2$ shape exactly when it meets $\Ad(\PGL_3(\C))$. The name comes from the complex group $G_2(\C)$ and its irreducible representation $\std$ of dimension seven: the elements of $G_2(\C)$ act on $1\oplus\std$ with the eigenvalues \eqref{eq:shape}.

For cuspidal representations of $\GL_8(\A)$, Takanashi conjectures that the $G_2$ shape of the Satake classes characterizes the adjoint lifts.

\needspace{6\baselineskip}
\begin{conjecture}[Takanashi {\cite[Conjecture~5.11]{Tak26a}}, in our notation]\label{conj:takanashi}
Let $\Pi$ be a cuspidal automorphic representation of $\GL_8(\A)$ such that, at almost every place $v$ of $F$, the Satake class $c(\Pi_v)$ meets the image of $\Ad\colon\PGL_3(\C)\to\GL_8(\C)$. Then there is a cuspidal automorphic representation $\sigma$ of $\SL_3(\A)$ with $c(\Pi_v)=\Ad(c(\sigma_v))$ for almost every place $v$.
\end{conjecture}

We prove it.

\begin{theorem}\label{thm:descent}
Let $\Pi$ be a cuspidal automorphic representation of $\GL_8(\A)$ such that, at almost every place $v$ of $F$, the Satake class $c(\Pi_v)$ meets the image of $\Ad\colon\PGL_3(\C)\to\GL_8(\C)$. Then there is a cuspidal automorphic representation $\tau$ of $\GL_3(\A)$ such that
\[
c(\Pi_v)=\Ad(c(\tau_v))\qquad\text{for almost all places $v$ of $F$.}
\]
The restriction of $\tau$ to $\SL_3(\A)$ contains a cuspidal automorphic representation $\sigma$ of $\SL_3(\A)$, and $c(\Pi_v)=\Ad(c(\sigma_v))$ for almost all $v$. In particular \cref{conj:takanashi} holds.
\end{theorem}

By strong multiplicity one \cite[Theorem~4.4]{JS81}, $\Pi$ is then the adjoint lift $\Ad\tau$ of \cite[Corollary~3.11]{GST26}. Twisting $\tau$ by a power of $|\det|$, we may take it unitary without changing its adjoint. Takanashi then shows that $\tau$ is unique up to twists by Hecke characters and the contragredient \cite[Theorem~A(1)]{Tak26a}, and that the local Langlands parameter of $\Pi_v$ is the adjoint of that of $\tau_v$ at every place $v$, the archimedean places included \cite[Theorem~A(2)]{Tak26a}.

The proof is a descent through $E_8$, outlined below, and the step that carries it is the non-vanishing of the descent: if a family of Fourier coefficients attached to the orbit $E_8(b_6)$ vanished, a non-zero Fourier coefficient attached to the orbit $A_7$ would be invariant under the unipotent radical of a Borel subgroup of an $\SL_2$ that commutes with the principal $\fsl_2$-triple of $A_7$, which is impossible because the metaplectic cover of this $\SL_2$ does not split.

Using the statements of the Lean library \cite{gln} listed in \cite[Section~2]{Pul26}, among them a correspondence between the isobaric automorphic representations of $\GL_n(\A)$ and the representations of dimension $n$ of a locally compact group $L_F$ attached to $F$, Pullagurla proves the conjecture when the parameter of $\Pi$ has finite image \cite[Theorem~2(ii)]{Pul26} and when $\Pi$ is $L$-algebraic in the sense of Buzzard and Gee \cite{BG14}, \cite[Theorem~2(i)]{Pul26}. Examples with projective image of order $72$ and $216$ are in \cite[Theorem~5.13]{Tak26a}, after Gan \cite[Theorem~11.2]{Gan26} and Wang \cite[Theorem~1.1]{Wan26}.

The question behind the conjecture is Gan's. For a cuspidal representation $\tau$ of $\GL_3(\A)$ not fixed by a non-trivial cubic twist, he shows that the order of the pole at $s=1$ of the partial exterior cube $L$-function of $\Ad\tau$ is the number of its isobaric summands \cite[Corollary~10.6]{Gan26}; when the summands have degrees $(4,4)$ or $(8)$, the cases of his Theorem~10.1, this is for a lift $\Ad\tau$ obtained through the split group $\SO_8$. He asks whether this property characterizes the adjoint lifts, and observes that the exterior cube $L$-function of $\GL_8$ is the Langlands--Shahidi $L$-function of the maximal parabolic subgroup of $E_8$ with Levi subgroup of type $A_7$, so that a descent from $\GL_8$ to $\GL_3$ through $E_8$ is conceivable \cite[Section~10.1 and the proof of Theorem~9.2]{Gan26}. Takanashi shows that for $\Pi$ as in \cref{conj:takanashi} the function $L^S(s,\Pi,\Lambda^3)$ has a simple pole at $s=1$ \cite[Lemma~5.12]{Tak26a}, a pole which reflects the invariant $3$-form on $\fsl_3$, and he proposes to take the Fourier coefficients attached to the nilpotent orbit $E_6(a_1)$ of the Eisenstein series on $E_8$ induced from $\Pi$. The proof of \cref{thm:descent} is a descent in the sense of Ginzburg, Rallis and Soudry \cite{GRS99}, on the model of the descent of Hundley and Liu from $\GL_7$ to $G_2$ through $E_7$ \cite{HL23}, along the route that Gan and Takanashi suggest.

Here is the proof in outline. The Satake classes of $\Pi$ have $G_2$ shape, so they have determinant one and are stable under inversion. Hence $\Pi$ has trivial central character, it is unitary, and it is self-dual by strong multiplicity one. Let $P=MN$ be the maximal parabolic subgroup of $E_8$ whose Levi subgroup $M$ has type $A_7$. There is a homomorphism of $M$ onto $\GL_8$ with kernel $\mu_3$ (\cref{lem:levi}(c)), and composing with it makes $\Pi$ a cuspidal representation of $M(\A)$. The radical $N$ has three steps, on which $\SL_8$ acts by $\Lambda^3$, $\Lambda^2$ and the standard representation up to duals, so the constant term of the Eisenstein series $E(s)$ induced from $\Pi$ involves the quotient
\[
\prod_{j=1}^{3}\frac{L^S(js,\Pi,r_j)}{L^S(js+1,\Pi,r_j)},\qquad (r_1,r_2,r_3)=(\Lambda^3,\Lambda^2,\mathrm{std}).
\]
By Gan's identity \cite[Corollary~2.3]{Gan26}, $L^S(s,\Pi,\Lambda^3)=L^S(s,\Pi\times\Pi)/L^S(s,\Pi)$, which has a simple pole at $s=1$ by the theorems of Jacquet and Shalika. The other five values lie in the region of absolute convergence, by the bound of Luo, Rudnick and Sarnak \cite{LRS99} towards the Ramanujan conjecture and the shape \eqref{eq:shape} of the classes. At each place $v$ of $S$ we show that, on a suitable section, the local intertwining operator does not vanish at $s=1$. For this choice of section $E(s)$ has a pole at $s=1$ (\cref{ss:residual}), which is simple by a theorem of Langlands \cite[Proposition~IV.1.11(c)]{MW95}, \cite[p.~839]{Kim99}.
The translates of its leading coefficient span a non-zero space $\mathcal{E}$ of square-integrable automorphic forms on $E_8(\A)$. At almost every place $v$ the translates of such a form under $E_8(F_v)$ span the spherical representation with Satake class $\Ad(t_v)\,\varpi_2(q_v)$ in $E_8(\C)$, where $t_v\in\PGL_3(\C)$ is a semisimple element with $\Ad(t_v)$ in the class $c(\Pi_v)$ and $\varpi_2$ is the fundamental coweight that centralizes the Levi subgroup of type $A_7$.

The descent takes a Fourier coefficient of $\mathcal{E}$ along the unipotent radical $U$ of the parabolic subgroup attached to the orbit $E_6(a_1)$. This orbit is the subregular orbit of a subgroup of type $E_6$ of $E_8$, which commutes with a subgroup $\SL_3$ of type $A_2$, and the stabilizer of the character of $U$ in the Levi subgroup has identity component the commuting $\SL_3$, or a quasi-split form of it. Restricted to this group, which we call the descent group, the coefficient is an automorphic function $D$ on it. Three things have to be proved about it.

The first, proved in \cref{sec:raising,sec:descent}, is that $D$ is not zero, for a suitable rational form of the orbit. From the constant term, $\mathcal{E}$ has a non-zero degenerate Whittaker coefficient along the maximal unipotent subgroup, generic on the simple roots of $A_7$ and trivial on the remaining one. The principal $\fsl_2$-triple of $A_7$ commutes with an $\SL_2$ in $E_8$, and adding to its nilpotent element a non-zero nilpotent element of the Lie algebra of this $\SL_2$ gives an element of the orbit $E_8(b_6)$, which is also the orbit of the sum of a subregular nilpotent element of $E_6$ and a regular nilpotent element of $\SL_3$. Raising an orbit in this way is the device of Jiang, Liu and Savin \cite[Proposition~6.5 and Corollary~6.6]{JLS16}; their conditions exclude the symmetric cube that occurs in the representation below. To pass from the first coefficient to one attached to $E_8(b_6)$ we use two exchanges of roots and the comparison of Whittaker pairs of Gomez, Gourevitch and Sahi \cite[Theorem~C]{GGS17}.

The point is that the coefficient attached to $A_7$ given by this comparison, which is not zero, cannot be invariant under the unipotent radical of a Borel subgroup of the commuting $\SL_2$, whereas by the two exchanges it would be invariant if the coefficients attached to the elements of $E_8(b_6)$ obtained by raising all vanished. This $\SL_2$ acts on a Heisenberg quotient whose symplectic space is the sum of five copies of its standard representation and one copy of its symmetric cube, and the Dynkin index of this representation is odd \cite[Table~5 and Section~3.6.3]{GLT25}. So the metaplectic cover of this $\SL_2$ does not split. We see this as a sign in a product of seven quadratic Gauss sums at one finite place, and with this sign invariance under that unipotent subgroup would force the coefficient attached to $A_7$ to vanish. A third exchange shows that $D$ has a non-zero Whittaker coefficient. The centralizer in $E_8$ of the $\fsl_2$-triple of the element of $E_8(b_6)$ is a finite group scheme over $F$, with group of points $S_3$ over an algebraic closure. Its subgroup of order three is characteristic, so it is defined over $F$, and its centralizer in $E_8$ is the product of the subgroup of type $E_6$ and the descent group, so that both are defined over $F$. The descent group contains a regular nilpotent element over $F$, hence a Borel subgroup over $F$, and it is $\SL_3$ or a quasi-split $\SU_3$.

The second, the subject of \cref{sec:local}, is local. At an unramified place $v$, an element of the Weyl group of $E_8$ carries the Satake class $\Ad(t_v)\,\varpi_2(q_v)$ to the product of a central element of the dual of a Levi subgroup of type $D_4\times A_2$, given by $t_v$, and of the Satake class of the representation of this Levi subgroup that is the minimal representation on the $D_4$ factor and trivial on the $A_2$ factor. The spherical representation just described is a subquotient of the representation induced from this representation, twisted by the character given by $t_v$. We compute the Jacquet module of this induced representation along $U$ twisted by the character of the descent, filtering it by double cosets as in \cite[Section~3.2]{HL23}. Because the minimal representation is so small, only the conjugates of this parabolic subgroup in a closed subvariety $X$ of their variety contribute; $X$ is a finite union of orbits of the descent group, each a copy of its flag variety, and each orbit contributes through at most a line, whose character we read off from Savin's model in the form given by Gurevich and Kazhdan \cite{GK25}. The facts about the minimal representation of the adjoint group that this uses are proved in \cref{sec:minimal-adjoint}. Every spherical constituent of the twisted Jacquet module is then a subquotient of the unramified principal series of the descent group at $v$ with Satake class $t_v$ or $t_v^{-1}$. If the descent group were a unitary group, then at a place inert in its quadratic field $X$ would have no rational point: such a point would cut out a Borel subgroup and give a rational character of it with different values on the two simple coroots, which the Galois group exchanges. So the twisted Jacquet module and $D$ would vanish. Hence the descent group is $\SL_3$.

The third, in \cref{sec:cuspidal}, is the passage from $D$ to a cusp form. If $D$ is cuspidal, we project it to an irreducible summand $\sigma$ of the cuspidal spectrum of $\SL_3$, which by Labesse and Schwermer \cite[Theorems~1.1.1 and~5.2.2]{LS19} lies in the restriction of a cuspidal representation $\tau$ of $\GL_3(\A)$, and $\Ad(c(\tau_v))=\Ad(t_v^{\pm1})=c(\Pi_v)$. If $D$ has a non-zero constant term, the same reasoning on a Levi subgroup produces an isobaric representation $\tau'$ of $\GL_3(\A)$ that is not cuspidal and has $\Ad(c(\tau'_v))=c(\Pi_v)$ at almost all places. By the lift of Gelbart and Jacquet \cite{GJ78} there is an isobaric representation of $\GL_8(\A)$ with at least three summands and these Satake classes, and by strong multiplicity one it is $\Pi$, against the cuspidality of $\Pi$.

\Cref{thm:descent} is proved in \crefrange{sec:residue}{sec:cuspidal}. Some computations in the root system and the Weyl group of $E_8$ were done by machine, with the programs of \cite{Record}; they are described in \cref{sec:computations}.

When $\Pi$ is the adjoint lift $\Ad\tau$ of a cuspidal representation $\tau$ of $\GL_3(\A)$, the representation $\sigma$ that the proof produces lies in the restriction of $\tau$ or of $\tau^\vee$ to $\SL_3(\A)$, by the uniqueness quoted after \cref{thm:descent}, and the proof does not say which. The descents $D$ are cusp forms with a non-zero Whittaker coefficient; whether the space they span is irreducible, and which constituents of that restriction it contains, is left open.

\subsection*{An application to the transfer from \texorpdfstring{$G_2$}{G₂} to \texorpdfstring{$\GL_7$}{GL₇}}
Gan, Shin and Takanashi attach to every discrete automorphic representation of the split group $G_2(\A)$ a weak lift to $\GL_8$, whose Satake classes have $G_2$ shape \cite[Corollary~3.10]{GST26}, and expect the automorphic representations of $\GL_8$ that intervene in their description of the discrete spectrum of $G_2$ to contain the trivial representation of $\GL_1(\A)$ as an isobaric summand \cite[p.~2]{GST26}. The companion paper \cite{Jas26b} deduces from \cref{thm:descent} and from the twisted trace formula of \cite{GST26} that the weak lift contains it.
\section{The residual representation of \texorpdfstring{$E_8$}{E₈}}\label{sec:residue}

From here on $\Pi$ is a cuspidal automorphic representation of $\GL_8(\A)$ whose Satake class $c(\Pi_v)$ meets $\Ad(\PGL_3(\C))$ for almost every place $v$. We fix a non-trivial character $\psi$ of $F\backslash\A$. For an algebraic group over $F$ we write $[\,\cdot\,]$ for the quotient of its adelic points by its rational points, so that $[G]=G(F)\backslash G(\A)$, and for a place $v$ we write $F_v$ for the completion, and $\mathcal{O}_v$ and $q_v$ for its ring of integers and the cardinality of its residue field when $v$ is finite. Integrals over the quotient $[\,\cdot\,]$ of a unipotent group use the invariant probability measure. This section constructs, from the Eisenstein series on $E_8$ induced from $\Pi$, a space $\cE$ of square-integrable automorphic forms on $E_8(\A)$ and records the three properties of $\cE$ that the descent uses (\cref{prop:residue}).

\subsection{The group and the parabolic subgroup}\label{ss:group}
Let $G$ be the split group of type $E_8$ over $F$, with Lie algebra $\fg$, a split maximal torus $T_0$ and a Chevalley basis. We number the simple roots $\alpha_1,\dots,\alpha_8$ as in Bourbaki, so that $\alpha_1,\alpha_3,\alpha_4,\dots,\alpha_8$ form a chain and $\alpha_2$ is joined to $\alpha_4$. The root lattice of $E_8$ is unimodular. Hence $G$ is simply connected and adjoint, and the Weyl-invariant form with $(\alpha,\alpha)=2$ identifies the characters of $T_0$ with its cocharacters. We use this identification throughout, and write $\varpi_1,\dots,\varpi_8$ for the fundamental weights, which are also the fundamental coweights. A cocharacter $\lambda$ of $T_0$ is given by its \emph{labels} $(\langle\alpha_1,\lambda\rangle,\dots,\langle\alpha_8,\lambda\rangle)$, and it grades the Lie algebra, $\fg=\bigoplus_i\fg_i^\lambda$, where $\lambda(c)$ acts on $\fg_i^\lambda$ by $c^i$. At each finite place $K_v=G(\mathcal{O}_v)$ is the hyperspecial subgroup given by the Chevalley basis, at each archimedean place $K_v$ is the maximal compact subgroup of $G(F_v)$ given by the Chevalley basis, the group of fixed points of the Cartan involution that exchanges the root vector of each root $\alpha$ with the negative of that of $-\alpha$, and $K=\prod_vK_v$. The representatives of the elements of the Weyl group that the Chevalley basis provides lie in $G(F)\cap K$. For a finite place $v$ we attach to an element $s=\prod_i\lambda_i(u_i)$ of the complex torus $X_*(T_0)\otimes\C^\times$ the unramified character $z\mapsto\prod_iu_i^{\operatorname{val}(\lambda_i(z))}$ of $T_0(F_v)$, each cocharacter $\lambda_i$ being regarded as a character of $T_0$. The \emph{unramified representation with Satake class $s$}, of $G(F_v)$ or of a Levi subgroup that contains $T_0$, is the unramified subquotient of the representation induced, with normalization, from this character.

Let $P=MN$ be the maximal parabolic subgroup with $\Lie M=\fg_0^{\varpi_2}$ and $\Lie N=\bigoplus_{j>0}\fg_j^{\varpi_2}$. Its Levi subgroup $M$ has the simple roots $\alpha_i$ with $i\ne2$ and is of type $A_7$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:levi}
\begin{enumerate}
\item The derived group $M'$ of $M$ is isomorphic to $\SL_8$, the center of $M$ is $\varpi_2(\mathbb{G}_m)$, and $M=M'\cdot\varpi_2(\mathbb{G}_m)$.
\item We have $\fg_j^{\varpi_2}=0$ for $|j|>3$, and the spaces $\fg_{-1}^{\varpi_2}$, $\fg_{-2}^{\varpi_2}$, $\fg_{-3}^{\varpi_2}$ have dimensions $56$, $28$ and $8$. The isomorphism $M'\cong\SL_8$ can be chosen so that, as representations of $\SL_8$, they are $\Lambda^3$, $\Lambda^6$ and the first exterior power of the standard representation. The space $\fg_j^{\varpi_2}$ is dual to $\fg_{-j}^{\varpi_2}$.
\item There is a unique homomorphism $r\colon M\to\GL_8$ which is the identity on $M'=\SL_8$ and satisfies $r(\varpi_2(c))=c^{-3}$. It is surjective with kernel $\varpi_2(\mu_3)$. There is a homomorphism $i\colon\GL_8\to M$ with $r(i(g))=\det(g)\,g$ for all $g$. The map $i$ is surjective with kernel the group $\mu_3$ of scalar matrices of order dividing $3$, so $M\cong\GL_8/\mu_3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The derived group of a Levi subgroup of a simply connected group is simply connected, and it has type $A_7$. Since $G$ is adjoint, the characters of $T_0$ are the root lattice, and its quotient by the span of the $\alpha_i$ with $i\ne2$ is free of rank one. The center of $M$ is a torus of dimension one, and it contains $\varpi_2(\mathbb{G}_m)$, which is primitive.

(b) The coefficient of $\alpha_2$ in the highest root is $3$. On the chain $\alpha_1,\alpha_3,\alpha_4,\dots,\alpha_8$ of $M'$, the spaces $\fg_{1}^{\varpi_2}$, $\fg_{2}^{\varpi_2}$ and $\fg_{3}^{\varpi_2}$ are irreducible of dimensions $56$, $28$ and $8$, and their highest weights are the fundamental weights of the fifth, the second and the seventh node \cite[Section~5.9.2 and the table of Section~5.9, node~2]{MS12}. For the isomorphism $M'\cong\SL_8$ that numbers the chain in this order they are the duals of $\Lambda^3$, of $\Lambda^6$ and of the standard representation, and the Killing form gives the duality.

(c) The group $\varpi_2(\mathbb{G}_m)$ acts faithfully on $\fg_{-1}^{\varpi_2}=\Lambda^3$, by $c\mapsto c^{-1}$, and a central element $\lambda\in\mu_8$ of $\SL_8$ acts on it by $\lambda^3$; so $\lambda=\varpi_2(\lambda^{-3})$ in $M$, and $M'\cap\varpi_2(\mathbb{G}_m)=\mu_8$. Hence $u\,\varpi_2(c)\mapsto c^{-3}u$ is well defined on $M=M'\cdot\varpi_2(\mathbb{G}_m)$, as $\lambda\,\varpi_2(\lambda^{3})=1$ goes to $\lambda^{-8}=1$, and $cu\mapsto\varpi_2(c^{-3})u$ is well defined on $\GL_8=\mathbb{G}_m\cdot\SL_8$, as $\varpi_2(\lambda^{-3})\lambda^{-1}=1$. These are $r$ and $i$; they are surjective homomorphisms defined over $F$, and $r(i(cu))=c^9u=\det(cu)\,cu$. If $c^{-3}u=1$, then $u=c^3\in\mu_8$ and $u\,\varpi_2(c)=\varpi_2(c^{-8})$ with $c^{24}=1$, so the kernel of $r$ is $\varpi_2(\mu_3)$. If $i(g)=1$, then $\det(g)\,g=1$, so $g$ is a scalar $t$ with $t^9=1$, and $i(t)=\varpi_2(t^{-3})$ is trivial exactly when $t^3=1$.
\end{proof}

\subsection{The representation \texorpdfstring{$\Pi$}{Π} and its \texorpdfstring{$L$}{L}-functions}\label{ss:Lfunctions}
Let $S$ be a finite set of places of $F$ containing the archimedean places, the places where $\Pi$ or $\psi$ is ramified, the places of residue characteristic $2$ (needed in \cref{sec:local}), and the remaining places $v$ where $c(\Pi_v)$ does not meet $\Ad(\PGL_3(\C))$. It is fixed from here on.
For $v\notin S$ we fix a semisimple element $t_v\in\PGL_3(\C)$ such that $\Ad(t_v)$ represents the class $c(\Pi_v)$, and we write $c(\Pi_v)=\Ad(t_v)$.
The eigenvalues of $\Ad(t_v)$ are $1$, $1$ and the six ratios of the eigenvalues of a representative of $t_v$, as in \eqref{eq:shape}. They are stable under inversion and their product is $1$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:Pi}
\begin{enumerate}
\item The central character of $\Pi$ is trivial, $\Pi$ is unitary, and $\Pi\cong\Pi^\vee$.
\item For $v\notin S$ every eigenvalue of $c(\Pi_v)$ has absolute value between $q_v^{-1/2+1/65}$ and $q_v^{1/2-1/65}$, and every eigenvalue of $\Lambda^2c(\Pi_v)$ and of $\Lambda^3c(\Pi_v)$ has absolute value at most $q_v^{1-2/65}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The central character $\omega_\Pi$ is unramified outside $S$ and takes the value $\det c(\Pi_v)=1$ on a uniformizer, so it is trivial on $F_v^\times$ for $v\notin S$. By weak approximation the product of $F^\times$ and of the restricted product of the groups $F_v^\times$, $v\notin S$, is dense in $\A^\times$, so $\omega_\Pi=1$, and a cuspidal representation with unitary central character is unitary. The class $c(\Pi_v^\vee)=c(\Pi_v)^{-1}$ equals $c(\Pi_v)$ for $v\notin S$, so $\Pi\cong\Pi^\vee$ by \cite[Theorem~4.4]{JS81}.

(b) The first assertion is the theorem of Luo, Rudnick and Sarnak \cite[Theorem~2(a)]{LRS99}, which applies to unitary cuspidal representations of $\GL_n$ over any number field and gives the exponent $\tfrac12-\tfrac1{n^2+1}$. For the second, order the absolute values of the eigenvalues of a representative of $t_v$ decreasingly, and let $x,y\ge0$ be the logarithms to base $q_v$ of the two successive quotients. The logarithms of the absolute values of the eigenvalues of $\Ad(t_v)$ are $0,0,\pm x,\pm y,\pm(x+y)$, so $x+y\le\tfrac12-\tfrac1{65}$. The largest sum of two of them is $2x+y$ or $x+2y$, and the largest sum of three is $(x+y)+x+y$. Both are at most $2(x+y)\le1-\tfrac2{65}$.
\end{proof}

For a representation $\rho$ of $\SL_8(\C)$ let
\[
L^S(s,\Pi,\rho)=\prod_{v\notin S}\det\bigl(1-\rho(c(\Pi_v))q_v^{-s}\bigr)^{-1}
\]
for the $s$ at which the product converges absolutely. By \cref{lem:Pi}(b) this is so for $\Re s>\tfrac32-\tfrac1{65}$ when $\rho$ is the standard representation and for $\Re s>2-\tfrac2{65}$ when $\rho$ is $\Lambda^2$ or $\Lambda^3$, and the product is then holomorphic and non-zero. Since the classes $c(\Pi_v)$ are stable under inversion, $\rho$ may be replaced by its dual.

\needspace{4\baselineskip}
\begin{lemma}[{\cite[Lemma~5.12]{Tak26a}}, with the same proof]\label{lem:pole}
The function $L^S(s,\Pi,\Lambda^3)$ extends to a holomorphic function on $\Re s>1$, without zeros, and $(s-1)L^S(s,\Pi,\Lambda^3)$ has a finite non-zero limit as $s$ tends to $1$ through real numbers $s>1$.
\end{lemma}

\begin{proof}
Gan's isomorphism $\Ad\otimes\Ad\cong\Ad\oplus\Lambda^3\Ad$ of representations of $\GL_3(\C)$ \cite[Corollary~2.3]{Gan26} is one of representations of $\PGL_3(\C)$, since the scalar matrices act trivially on both sides. Evaluating at $t_v$ gives, for $v\notin S$,
\[
\det\bigl(1-(c(\Pi_v)\otimes c(\Pi_v))q_v^{-s}\bigr)^{-1}=\det\bigl(1-c(\Pi_v)q_v^{-s}\bigr)^{-1}\det\bigl(1-\Lambda^3c(\Pi_v)q_v^{-s}\bigr)^{-1}.
\]
Hence $L^S(s,\Pi,\Lambda^3)=L^S(s,\Pi\times\Pi)/L^S(s,\Pi)$ where all three products converge absolutely. The Euler products of $L^S(s,\Pi\times\Pi)$ and of $L^S(s,\Pi)$ converge absolutely for $\Re s>1$ \cite[Section~3.2]{JS81}, and the quotient defines the extension. Since $\Pi\cong\Pi^\vee$, the product $(s-1)L^S(s,\Pi\times\Pi)$ has a finite non-zero limit at $s=1$ \cite[Proposition~3.6]{JS81}, and $L^S(s,\Pi)$ extends to a continuous function on $\Re s\ge1$ which does not vanish there \cite[Proposition~3.3 and Theorem~3.7]{JS81}.
\end{proof}

Put
\begin{equation}\label{eq:mS}
m^S(s)=\prod_{j=1}^{3}\frac{L^S(js,\Pi,r_j)}{L^S(js+1,\Pi,r_j)},\qquad(r_1,r_2,r_3)=(\Lambda^3,\Lambda^2,\mathrm{std}).
\end{equation}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:mS}
The function $m^S(s)$ is holomorphic on $\Re s>1$, and $(s-1)m^S(s)$ has a finite non-zero limit as $s$ tends to $1$ through real numbers $s>1$.
\end{corollary}

\begin{proof}
For $\Re s>\tfrac{64}{65}$ the real parts of $s+1$, $2s$ and $2s+1$ exceed $\tfrac{128}{65}=2-\tfrac2{65}$ and those of $3s$ and $3s+1$ exceed $\tfrac32$. So the five factors of \eqref{eq:mS} other than $L^S(s,\Pi,\Lambda^3)$ are holomorphic and non-zero on this half-plane, and \cref{lem:pole} applies to the remaining one.
\end{proof}

\subsection{The Eisenstein series}\label{ss:eisenstein}
Let $\mathcal{A}_\Pi$ be the space of smooth cusp forms in $\Pi$, and let $\Pi_M$ be the space of functions $\phi\circ r$ on $[M]$ with $\phi\in \mathcal{A}_\Pi$. The group $M(\A)$ acts on $\Pi_M$ by right translation, through $r$. By \cref{lem:levi}(c) and \cref{lem:Pi}(a) the element $i(g)$ acts on $\mathcal{A}_\Pi$ as $g$ does, for every $g\in\GL_8(\A)$. Thus $\Pi_M$ is an irreducible cuspidal representation of $M(\A)$, and it is irreducible at each place. The functions in $\Pi_M$ are cuspidal because $r$ is an isomorphism on unipotent subgroups.

The weight $\varpi_2$ is a character of $M$, and $\delta_P$ is a power of $|\varpi_2|$. For $s\in\C$ let $I(s)$ be the space of smooth, right $K$-finite functions $f$ on $N(\A)M(F)\backslash G(\A)$ such that for every $g$ the function $m\mapsto\delta_P(m)^{-1/2}|\varpi_2(m)|^{-s}f(mg)$ on $M(\A)$ belongs to $\Pi_M$. It is the normalized induction of $\Pi_M\otimes|\varpi_2|^s$. A root $\beta$ of $N$ in $\fg_j^{\varpi_2}$ satisfies $\langle s\varpi_2,\beta\rangle=js$. A \emph{flat section} is a family $f_s\in I(s)$ whose restriction to $K$ does not depend on $s$. The Eisenstein series is
\[
E(s,f)(g)=\sum_{\gamma\in P(F)\backslash G(F)}f_s(\gamma g).
\]
By the theorem of Bernstein and Lapid \cite[Section~2.3, Theorem]{BL24}, it converges for $\Re s$ large, and it extends to a meromorphic function of $s$ with values in the space of smooth functions of uniform moderate growth on $[G]$, in the sense of \cite[I.2.3]{MW95} and \cite[Section~7.1]{BL24}.

Let $w\in G(F)\cap K$ be the representative, given by the Chevalley basis, of the product of the longest elements of the Weyl groups of $G$ and of $M$. It preserves $M$ and the positive roots of $M$, and it maps $N$ to the opposite radical. For $\Re s$ large put
\[
(M(s)f_s)(g)=\int_{N(\A)}f_s(w^{-1}ng)\,dn .
\]
Then $M(s)f_s$ lies in the space $I^w(-s)$ defined like $I(-s)$ with $\Pi_M$ replaced by the space $\Pi_M^w$ of functions $m\mapsto\phi(r(w^{-1}mw))$, and it extends meromorphically in $s$, with values, after restriction to $K$, in a finite-dimensional space for each flat section \cite[Section~2.3, Theorem, (3)]{BL24}. A proper Levi subgroup that contains a conjugate of $M$ is that conjugate, since $M$ is maximal, and $M$ is the only standard Levi subgroup of type $A_7$: removing a node other than $\alpha_2$ from the diagram of $E_8$ leaves the types $D_7$, $A_1\times A_6$, $A_1\times A_2\times A_4$, $A_4\times A_3$, $D_5\times A_2$, $E_6\times A_1$ and $E_7$. So a standard parabolic subgroup whose Levi subgroup contains a conjugate of $M$ is $P$ or $G$. The \emph{constant term} of a function $\varphi$ on $[G]$ along a unipotent subgroup $N'$, or along a parabolic subgroup with unipotent radical $N'$, is the function $g\mapsto\int_{[N']}\varphi(ng)\,dn$. By cuspidality of $\Pi_M$ and \cite[(6.17)]{BL24}, the constant term of $E(s,f)$ along the unipotent radical of any proper standard parabolic subgroup other than $P$ vanishes, and
\begin{equation}\label{eq:constant-term}
\int_{[N]}E(s,f)(ng)\,dn=f_s(g)+(M(s)f_s)(g).
\end{equation}

The representation $\Pi_M$ is the restricted tensor product of representations $\Pi_{M,v}$ of $M(F_v)$. Each $\Pi_{M,v}$ is irreducible: it is $\Pi_v\circ r$, the group $\GL_8(F_v)$ is generated by its center and by $r(M(F_v))$, since $r(i(x))=\det(x)\,x$, and $\Pi_v$ is irreducible with trivial central character. Accordingly $I(s)$ is the restricted tensor product of the local induced representations $I_v(s)$. For $\Re s$ large the operator $M(s)$ is the product of the local operators $M_v(s)$ given by the same integral over $N(F_v)$. We factor $dn$ so that $N(F_v)\cap K_v$ has volume $1$ for every $v\notin S$. For $v\notin S$ the representation $\Pi_{M,v}$ is unramified, with Satake class the image of $c(\Pi_v)$ in the dual group of $M$. This class lies in $\SL_8(\C)$, the derived group of the dual Levi subgroup of $E_8(\C)$, on which the dual of $r$ is the identity up to the outer automorphism. Let $f^0_{v,s}$ be the flat section of $I_v(s)$ fixed by $K_v$ with a fixed value at $1$, and $f^{0,w}_{v,-s}$ the corresponding section of $I^w_v(-s)$. The formula of Gindikin and Karpelevich \cite[Theorem~3.1 and Remark~3.3]{Cas80}, applied to the unramified principal series of $G(F_v)$ that contains $I_v(s)$, expresses $M_v(s)f^0_{v,s}$ as $f^{0,w}_{v,-s}$ times the product, over the roots $\beta$ of $N$, of $(1-q_v^{-1}z_\beta)/(1-z_\beta)$, where $z_\beta$ is the value on the coroot of $\beta$ of an element $t$ of the dual torus in the Satake class of $\Pi_{M,v}\otimes|\varpi_2|^s$ in the dual group of $M$. The product does not depend on $t$, since the Weyl group of $M$ permutes the roots of $N$. Casselman assumes the character regular; the formula holds without this where the integral converges absolutely, so for $\Re s$ large, since both sides are holomorphic in the character there and the regular characters are dense. For $\beta$ in $\fg_j^{\varpi_2}$ these values are $q_v^{-js}$ times the eigenvalues of $c(\Pi_v)$ on the $j$-th grade of the dual radical, and by \cref{lem:levi}(b) the three grades are $\Lambda^3$, $\Lambda^2$ and the standard representation of $\SL_8(\C)$, up to duals. Hence, for $\Re s$ large and $f_s=\bigotimes_{v\in S}f_{v,s}\otimes\bigotimes_{v\notin S}f^0_{v,s}$,
\begin{equation}\label{eq:GK}
M(s)f_s=m^S(s)\,\bigotimes_{v\in S}M_v(s)f_{v,s}\otimes\bigotimes_{v\notin S}f^{0,w}_{v,-s}.
\end{equation}

\subsection{The local intertwining operators at the places in \texorpdfstring{$S$}{S}}\label{ss:local-intertwining}
At a place $v\in S$ we use only that $\Pi_v$ is irreducible, unitary and generic, with trivial central character (\cref{lem:Pi}(a)). For an integer $d\ge0$ we say that a meromorphic family \emph{has pole order $d$ at $s=1$} if $(s-1)^d$ times the family is holomorphic near $s=1$ with a non-zero value there, its \emph{leading coefficient}. A family that has a pole order at $s=1$ does not vanish there, and for $d=0$ it is holomorphic and non-zero at $s=1$. The following lemma says that on a suitable section the local operator has no zero at $s=1$; it has no pole there either, by the paragraph after the proof of \cref{prop:residue}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:local-intertwining}
For every place $v\in S$ the operator $M_v(s)$ extends meromorphically in $s$ on the flat $K_v$-finite sections, and there is a flat $K_v$-finite section $f_{v,s}$ of $I_v(s)$ such that $M_v(s)f_{v,s}$ does not vanish at $s=1$: it has pole order $d_v$ at $s=1$ for an integer $d_v\ge0$.
\end{lemma}

\begin{proof}
The double coset $P(F_v)w^{-1}N(F_v)$ is open in $G(F_v)$, and $(p,n)\mapsto pw^{-1}n$ is a bijection of $P(F_v)\times N(F_v)$ onto it, because $N\cap wPw^{-1}$ is trivial. Fix a non-zero smooth vector $\xi\in \Pi_{M,v}$ and a smooth compactly supported function $b$ on $N(F_v)$ with $\int b=1$. Let $F_s$ be the function supported on the open cell with
\[
F_s(nmw^{-1}n')=\delta_P(m)^{1/2}|\varpi_2(m)|^s\,b(n')\,\Pi_{M,v}(m)\xi\qquad(n,n'\in N(F_v),\ m\in M(F_v)).
\]
It is a smooth section of $I_v(s)$, with values in $\Pi_{M,v}$, and for $\Re s$ large
\begin{equation}\label{eq:open-cell}
(M_v(s)F_s)(1)=\int_{N(F_v)}F_s(w^{-1}n')\,dn'=\xi .
\end{equation}

Let $v$ be finite. Then $F_s$ is right invariant under an open subgroup of $K_v$ independent of $s$, and its restriction to $K_v$ is a finite sum $\sum_ic_i(s)f_i$ with $c_i$ a Laurent polynomial in $q_v^{-s}$ and $f_i$ the restriction of a flat $K_v$-finite section. The operator $M_v(s)$ is a rational function of $q_v^{-s}$ on flat sections \cite[Th\'eor\`eme~IV.1.1]{Wal03}. The identity \eqref{eq:open-cell} holds identically in $s$. If $M_v(s)f_{i,s}$ were holomorphic at $s=1$ with value zero for every $i$, the left side of \eqref{eq:open-cell} would vanish at $s=1$. One of the $f_i$ has the required property.

Let $v$ be archimedean. In the compact picture the representations $I_v^\infty(s)$, and those induced from the parabolic subgroup opposite to $P$, are realized on one Fr\'echet space $\mathcal{I}$ of smooth functions on $K_v$, in which the $K_v$-finite vectors are dense, and with $(Jh)(g)=h(wg)$ the composite $A(s)=JM_v(s)$ is the standard intertwining operator between them; since $(Jh)(w^{-1})=h(1)$, \eqref{eq:open-cell} reads $(A(s)F_s)(w^{-1})=\xi$ for $\Re s$ large. As $\Pi_{M,v}$ is irreducible and unitary and the split component of the center of $M(F_v)$ acts trivially on it, there is a non-zero polynomial $q$ such that $q(s)A(s)$ is a holomorphic family of continuous operators on $\mathcal{I}$ for $\Re s>0$, with seminorm bounds uniform for $s$ in compact sets \cite[Sections~10.1.1 and~10.1.4 to~10.1.6]{Wal92}, \cite[Corollary~1.4 and Theorem~1.5]{vdBS12}. The restriction of $F_s$ to $K_v$ is a holomorphic family in $\mathcal{I}$, since on its support the dependence on $s$ is through the exponential of a bounded smooth function, so $q(s)(A(s)F_s)(w^{-1})=q(s)\xi$ for $\Re s>0$. Write $q(s)=(s-1)^{\ell}u(s)$ with $u(1)\ne0$. If $M_v(s)f_s$ were holomorphic at $s=1$ with value zero for every flat $K_v$-finite section, the Taylor coefficients of order at most $\ell$ at $s=1$ of $(s-1)^{\ell}A(s)$, continuous operators on $\mathcal{I}$ by Cauchy's formula, would vanish on the $K_v$-finite vectors, hence everywhere, and $(s-1)^{\ell}(A(s)F_s)(w^{-1})$ would vanish to order $\ell+1$ at $s=1$, whereas it is $(s-1)^{\ell}\xi$.
\end{proof}

\subsection{The residual representation}\label{ss:residual}
Let $N_0$ be the unipotent radical of the Borel subgroup of $G$ containing $T_0$ attached to the simple roots $\alpha_i$. A character of $[N_0]$ is determined by its restrictions to the root subgroups of the simple roots. Let $\psi_0$ be a character of $[N_0]$ that is non-trivial on the root subgroup of $\alpha_i$ for each $i\ne2$ and trivial on that of $\alpha_2$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:residue}
Let $f_s=\bigotimes_{v\in S}f_{v,s}\otimes\bigotimes_{v\notin S}f^0_{v,s}$ with $f_{v,s}$ as in \cref{lem:local-intertwining} for $v\in S$, and let $d=1+\sum_{v\in S}d_v$. Then $E(s,f)$ has pole order $d$ at $s=1$. Let $\varphi_0=\lim_{s\to1}(s-1)^dE(s,f)$, and let $\cE$ be the space spanned by the right translates of $\varphi_0$ under $G(\A)$.
\begin{enumerate}
\item The function $\varphi_0$ is a non-zero automorphic form on $[G]$, and it is square integrable. Every function in $\cE$ is smooth, right invariant under a compact open subgroup of $G(\A_f)$, of uniform moderate growth and square integrable.
\item For every $v\notin S$ the function $\varphi_0$ is fixed by $K_v$ and is an eigenfunction of the spherical Hecke algebra of $G(F_v)$, with Satake class $\Ad(t_v)\varpi_2(q_v)$, where $\Ad(t_v)=c(\Pi_v)$ is viewed in the subgroup $\SL_8(\C)$ of $E_8(\C)$. For every non-zero $\varphi\in\cE$ there is a finite set $S_\varphi\supset S$ of places such that, for $v\notin S_\varphi$, the function $\varphi$ is fixed by $K_v$ and the representation of $G(F_v)$ on the span of the right translates of $\varphi$ under $G(F_v)$ is irreducible, and is the unramified representation with this Satake class. If $\varphi$ is a right translate of $\varphi_0$ by an element of $G(\A)$ whose component at $v$ lies in $K_v$ for all $v\notin S$, one can take $S_\varphi=S$.
\item There is a function $\varphi\in\cE$ with
\[
\int_{[N_0]}\varphi(u)\,\psi_0(u)^{-1}\,du\ne0 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For $\Re s$ large, \eqref{eq:constant-term} and \eqref{eq:GK} give the constant term of $E(s,f)$ along $N$ as
\begin{equation}\label{eq:ct-factored}
f_s+m^S(s)\,\bigotimes_{v\in S}M_v(s)f_{v,s}\otimes\bigotimes_{v\notin S}f^{0,w}_{v,-s}.
\end{equation}
The left side of \eqref{eq:GK} is meromorphic in $s$, and so is each local factor on the right, which is not identically zero. Hence $m^S(s)$ extends to a meromorphic function on $\C$ and \eqref{eq:ct-factored} holds for all $s$. By \cref{cor:mS} the function $m^S$ has a simple pole at $s=1$. Let $a\ne0$ be its residue and let $\Phi_v$ be the leading coefficient of $M_v(s)f_{v,s}$ at $s=1$ for $v\in S$. The second term of \eqref{eq:ct-factored} then has pole order $d$ at $s=1$, with leading coefficient
\begin{equation}\label{eq:leading}
\Phi=a\,\bigotimes_{v\in S}\Phi_v\otimes\bigotimes_{v\notin S}f^{0,w}_{v,-1},
\end{equation}
a non-zero element of $I^w(-1)$. At the leading power the transformation law under $M(\A)$ specializes to that of $I^w(-1)$, because the further terms of the expansion of $|\varpi_2(m)|^{-s}$ around $s=1$ raise the power of $s-1$. The first term $f_s$ is holomorphic.

Let $d'$ be the order of the pole of $E(s,f)$ at $s=1$ and $\varphi'$ its leading coefficient, so that $d'\ge d$. Suppose $d'>d$. Then the constant term of $\varphi'$ along $N$ vanishes, and so do its constant terms along the other proper standard parabolic subgroups. So $\varphi'$ is cuspidal, and being of uniform moderate growth it is rapidly decreasing \cite[Lemma~1.4]{Art80}. For a cusp form $\phi'$ on $[G]$ and $\Re s$ large, unfolding gives
\[
\int_{[G]}E(s,f)\,\overline{\phi'}=\int_{P(F)\backslash G(\A)}f_s\,\overline{\phi'}=\int_{N(\A)P(F)\backslash G(\A)}f_s(g)\int_{[N]}\overline{\phi'(ng)}\,dn\,dg=0 .
\]
The pairing with $\phi'$ is continuous on each space of functions of a fixed moderate growth, so the left side is meromorphic in $s$ and vanishes identically, and its coefficients at $s=1$ vanish. Taking $\phi'=\varphi'$ gives $\varphi'=0$, a contradiction. Hence $d'=d$ and $\varphi_0$ is non-zero with constant term $\Phi$ along $N$.

(a) Laurent coefficients of a meromorphic function with values in the functions of uniform moderate growth are of uniform moderate growth, and $\varphi_0$ is right $K$-finite because $f$ is. An element $Z$ of the center of the enveloping algebra at an archimedean place acts on $E(s,f)$ by a scalar $p_Z(s)$, polynomial in $s$, so $Z\varphi_0=p_Z(1)\varphi_0$. Thus $\varphi_0$ is an automorphic form. Its only non-zero constant term along a proper standard parabolic subgroup is $\Phi$, which satisfies $\Phi(zg)=\delta_P(z)^{1/2}|\varpi_2(z)|^{-1}\Phi(g)$ for $z$ in the center of $M(\A)$ and is cuspidal on $M$. The exponent $-\varpi_2$ is a negative multiple of the fundamental weight of $P$. By the criterion of \cite[Lemma~I.4.11]{MW95}, $\varphi_0$ is square integrable. The function $\varphi_0$ is right invariant under a compact open subgroup of $G(\A_f)$ because $f$ is. Right translation preserves smoothness, this invariance up to conjugation of the subgroup, uniform moderate growth and square integrability.

(b) For $v\notin S$ and $\Re s$ large, $E(s,f)$ is fixed by $K_v$ and is an eigenfunction of the spherical Hecke algebra, the eigenvalue of an element $h$ being a Laurent polynomial $\chi_s(h)$ in $q_v^{-s}$ given by the Satake class of $I_v(s)$. This persists by continuation, and comparing leading coefficients gives $\varphi_0*h=\chi_1(h)\varphi_0$. The Satake class of $I_v(1)$ is the product of the image of $c(\Pi_v)$ and of $\varpi_2(q_v)$ or its inverse. The Weyl group of $E_8$ contains $-1$, and $\Ad(t_v)$ is conjugate to its inverse and to its transpose in $\SL_8(\C)$. So the class is that of $\Ad(t_v)\varpi_2(q_v)$.

Let $v\notin S$. In the span of the translates of $\varphi_0$ under $G(F_v)$, a unitary representation, the vectors fixed by $K_v$ are the averages over $K_v$ of these translates, which are multiples of $\varphi_0$ by the Hecke eigenvalues, and a unitary representation generated by a vector whose space of $K_v$-fixed vectors is the line through it is irreducible. A general element $\varphi$ of $\cE$ is a finite sum $\sum_ic_iR(g_i)\varphi_0$. Let $S_\varphi$ be the union of $S$ and of the places where some $g_i$ has its component outside $K_v$. For $v\notin S_\varphi$ the function $\varphi$ is fixed by $K_v$ and has the same Hecke eigenvalues as $\varphi_0$, and the argument just given applies to it.

(c) For $g\in G(\A)$ the function $m\mapsto\Phi(mg)$ on $M(\A)$ is $\delta_P^{1/2}|\varpi_2|^{-1}$ times an element $\phi_g$ of $\Pi_M^w$, and $\phi_{g_0}\ne0$ for some $g_0$ because $\Phi\ne0$. The elements of $\Pi_M^w$ are the functions $m\mapsto\phi(r(w^{-1}mw))$ with $\phi\in \mathcal{A}_\Pi$, and conjugation by $w$ maps the maximal unipotent subgroup $N_0\cap M$ of $M$ to a maximal unipotent subgroup of $M$. Since $r$ identifies the unipotent subgroups of $M$ and of $\GL_8$, the integral
\[
\mathcal{W}(\phi_g)=\int_{[N_0\cap M]}\phi_g(u)\,\psi_0(u)^{-1}\,du
\]
is the Whittaker coefficient of a cusp form in $\Pi$ with respect to a non-degenerate character of a maximal unipotent subgroup of $\GL_8$. All such pairs are conjugate under $\GL_8(F)$. By the Fourier expansion of cusp forms on $\GL_8$ \cite[Theorem~5.9]{Sha74}, the Whittaker function $x\mapsto\mathcal{W}(R(x)\phi)$ of a non-zero $\phi\in \mathcal{A}_\Pi$ does not vanish identically on $\GL_8(\A)$. The center acts trivially and $x\,\det(x)=r(i(x))$, so there is $m\in M(\A)$ with $\mathcal{W}(R(m)\phi_{g_0})\ne0$. Now $R(m)\phi_{g_0}$ is a non-zero multiple of $\phi_{mg_0}$. Since $\psi_0$ is trivial on $N$ and $N_0=(N_0\cap M)N$,
\[
\int_{[N_0]}\varphi_0(umg_0)\,\psi_0(u)^{-1}\,du=\int_{[N_0\cap M]}\Phi(umg_0)\,\psi_0(u)^{-1}\,du
\]
is a non-zero multiple of $\mathcal{W}(\phi_{mg_0})$. The function $\varphi=R(mg_0)\varphi_0$ has the required property.
\end{proof}

By a theorem of Langlands \cite[Proposition~IV.1.11(c)]{MW95}, \cite[p.~839]{Kim99}, an Eisenstein series induced from a unitary cuspidal representation of the Levi subgroup of a maximal parabolic subgroup, trivial on the identity component of the real points of the maximal split central torus, has only simple poles in the half-plane $\Re s>0$, for every $K$-finite section whose restriction to $K$ in the vector-valued model of normalized induction is independent of $s$. The sections of \cref{prop:residue} have this property at each place. This applies to $E(s,f)$: $\Pi_M$ is cuspidal, the center $\varpi_2(\A^\times)$ of $M(\A)$ acts trivially on it by \cref{lem:levi}(c) and \cref{lem:Pi}(a), so that $\Pi_M$ is unitary, and $\Re s>0$ is the positive chamber, since $\langle s\varpi_2,\beta\rangle=js$ with $j>0$ for each root $\beta$ of $N$; hence $d=1$ in \cref{prop:residue}, and $d_v=0$ for every $v\in S$.

\section{From the Whittaker coefficient to the orbit \texorpdfstring{$E_8(b_6)$}{E₈(b₆)}}\label{sec:raising}

The form $\varphi$ of \cref{prop:residue}(c) has a non-zero Fourier coefficient attached to the nilpotent orbit $A_7$ of $E_8$. That $A_7$ is not maximal among the orbits supporting a non-zero Fourier coefficient of an automorphic representation of the linear group $E_8(\A)$ follows from the criterion and the table of Gao, Liu and Tsai \cite[Proposition~2.5 and Table~5]{GLT25} with \cite[Corollary~8.8]{GGS21}. In this section we show directly that some function in $\cE$ has a non-zero Fourier coefficient attached to a larger orbit, for a nilpotent element given over $F$ up to one parameter in $F^\times$ (\cref{prop:raising}). \Cref{sec:descent} starts from this coefficient: it identifies the orbit as $E_8(b_6)$ and reads the form of $\SL_3$ off the nilpotent element.

\subsection{Fourier coefficients}\label{ss:fourier}
Let $\kappa$ be the invariant symmetric bilinear form on $\fg$ for which $\kappa(e_\alpha,e_{-\alpha})=1$ for the root vectors $e_{\pm\alpha}$ of the Chevalley basis. Let $h\in\fg(F)$ be a semisimple element whose eigenvalues in the adjoint representation are integers, with eigenspaces $\fg^h_i$, and let $u\in\fg^h_{-2}(F)$. The group $\exp(\fg^h_{\ge2})$ is unipotent, and
\[
\psi_u(\exp X)=\psi(\kappa(u,X))
\]
is a character of its adelic points, trivial on its rational points, because $\kappa(u,\cdot)$ vanishes on $\fg^h_{\ge4}$, which contains all commutators. For a smooth function $\varphi$ on $[G]$ we put
\begin{equation}\label{eq:fourier}
\mathcal{F}_{h,u}(\varphi)(g)=\int_{[\exp(\fg^h_{\ge2})]}\varphi(ng)\,\psi_u(n)^{-1}\,dn\qquad(g\in G(\A)).
\end{equation}
The pair $(h,\kappa(u,\cdot))$ is a \emph{Whittaker pair} in the sense of Gomez, Gourevitch and Sahi \cite[Definition~2.5.1]{GGS17}: a semisimple element of $\fg(F)$ whose eigenvalues in the adjoint representation are rational, together with a linear form on $\fg(F)$ of weight $-2$ for it. Since $\cE$ is stable under right translation, $\mathcal{F}_{h,u}$ is non-zero on $\cE$ as a function of $g$ if and only if $\mathcal{F}_{h,u}(\varphi)(1)\ne0$ for some $\varphi\in\cE$.

Let $2\rho^\vee$ be the cocharacter with all labels equal to $2$, so that $\exp(\fg^{2\rho^\vee}_{\ge2})=N_0$. The character $\psi_0$ of \cref{ss:residual} is $\psi_{f_7}$ with
\[
f_7=\sum_{i\ne2}a_i\,e_{-\alpha_i},\qquad a_i\in F^\times .
\]
The element $f_7$ is a regular nilpotent element of $\Lie M'=\mathfrak{sl}_8$. Let $h_7$ be the cocharacter of $T_0\cap M'$ with $\langle\alpha_i,h_7\rangle=2$ for $i\ne2$, and let $e_7\in\Lie M'$ be the element for which $(e_7,h_7,f_7)$ is an $\mathfrak{sl}_2$-triple. The cocharacter $\varpi_2$ is central in $M$, so it commutes with the triple.

\begin{proposition}\label{prop:raising}
There is an $\mathfrak{sl}_2$-triple $(e',\varpi_2,f')$ in $\fg(F)$ commuting with $(e_7,h_7,f_7)$, unique up to replacing $(e',f')$ by $(ce',c^{-1}f')$. There are $\lambda\in F^\times$ and $\varphi\in\cE$ with
\[
\mathcal{F}_{h_7+\varpi_2,\,f_7+\lambda f'}(\varphi)(1)\ne0 .
\]
The triple $(e_7+\lambda^{-1}e',\,h_7+\varpi_2,\,f_7+\lambda f')$ is an $\mathfrak{sl}_2$-triple, and all eigenvalues of $h_7+\varpi_2$ on $\fg$ are even.
\end{proposition}

The proof occupies the rest of this section. It turns on one sign: \cref{lem:gauss} gives $\epsilon(\pi\theta)=-\epsilon(\pi)$ at a finite place, which forces the coefficient $L_0$ of \cref{cor:three-integrals} to vanish if all the coefficients of the proposition do. \Cref{ss:bigrading,ss:exchange,ss:three-integrals} show, by the comparison of Whittaker pairs, that $L_0$ is not zero on $\cE$, and, by two exchanges of roots, that $L_0$ would be invariant under the one-parameter group $C(\A)$ if all the coefficients of the proposition vanished (\cref{cor:three-integrals}). \Cref{ss:heisenberg} turns this invariance into a transformation rule for Schwartz functions on a Lagrangian subspace of the Heisenberg quotient (\cref{lem:pg}), and \cref{ss:gauss} computes the operators of that rule at one finite place, where their product is $-1$.

\subsection{The bigrading}\label{ss:bigrading}
The commuting cocharacters $h_7$ and $\varpi_2$ give a bigrading $\fg=\bigoplus_{i,j}\fg_{(i,j)}$, where $h_7$ acts on $\fg_{(i,j)}$ by $i$ and $\varpi_2$ by $j$. We call $(i,j)$ the \emph{bidegree}, $i$ the \emph{first degree} and $j$ the \emph{second degree}. The form $\kappa$ pairs $\fg_{(i,j)}$ perfectly with $\fg_{(-i,-j)}$, and $f_7\in\fg_{(-2,0)}$. The \emph{weighted diagram} of a nilpotent orbit consists of the labels of the dominant neutral element of an $\mathfrak{sl}_2$-triple of the orbit; part (e) of the next lemma gives that of the orbit of the elements $f_7+\lambda f'$ of \cref{prop:raising}.

\begin{lemma}\label{lem:bigrading}
\begin{enumerate}
\item We have $\langle\alpha_2,h_7\rangle=-15$. If $\fg_{(i,j)}\ne0$ then $|j|\le3$ and $i\equiv j\pmod 2$.
\item For $0\le i\le3$ and $j\ge0$ the dimensions of the spaces $\fg_{(i,j)}$ are as follows, and $\dim\fg_{(i,-j)}=\dim\fg_{(i,j)}$.
\begin{center}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
$(i,j)$&$(0,0)$&$(0,2)$&$(1,1)$&$(1,3)$&$(2,0)$&$(2,2)$&$(3,1)$&$(3,3)$\\
\midrule
$\dim\fg_{(i,j)}$&$8$&$4$&$6$&$1$&$7$&$3$&$6$&$1$\\
\bottomrule
\end{tabular}
\end{center}
\item The centralizer of $(e_7,h_7,f_7)$ in $\fg$ has dimension $3$. It is spanned by $\varpi_2$ and by vectors $e'\in\fg_{(0,2)}(F)$ and $f'\in\fg_{(0,-2)}(F)$ which can be normalized so that $(e',\varpi_2,f')$ is an $\mathfrak{sl}_2$-triple. The corresponding homomorphism $\iota\colon\SL_2\to G$ is defined over $F$ and injective, and $\iota(\operatorname{diag}(a,a^{-1}))=\varpi_2(a)$.
\item The space $W=\fg^{h_7}_1$ has dimension $14$. As a representation of $\SL_2$ through $\iota$ it is the sum of five copies of the standard representation and one copy of its symmetric cube.
\item The Weyl group conjugate of $h_7+\varpi_2$ in the closed dominant chamber has labels $(0,0,0,2,0,0,0,2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:levi}, $\fg^{\varpi_2}_0=\mathfrak{gl}_8$, and $\fg^{\varpi_2}_{j}$ for $j=\pm1,\pm2,\pm3$ is the third exterior power, the second exterior power and the standard representation of $\SL_8$, up to duals. The cocharacter $h_7$ is the principal one of $\SL_8$, with weights $7,5,3,1,-1,-3,-5,-7$ on the standard representation. Its weights on $\mathfrak{gl}_8$ and on the second exterior power are even and those on the third exterior power and on the standard representation are odd, which gives the parity in (a). The lowest weight of $h_7$ on the third exterior power is $-(7+5+3)$, and $\alpha_2$ is the lowest weight of $\fg^{\varpi_2}_1$. The table in (b) counts the differences, the sums of two distinct weights and the sums of three distinct weights that equal $i$. For example the sums of three distinct weights equal to $1$ are $7+1-7$, $7-1-5$, $5+3-7$, $5+1-5$, $5-1-3$ and $3+1-3$.

(c) By the representation theory of $\mathfrak{sl}_2$, the centralizer of the triple in $\fg^{\varpi_2}_j$ has dimension $\dim\fg_{(0,j)}-\dim\fg_{(2,j)}$, which is $1$ for $j\in\{0,\pm2\}$ and $0$ for the odd $j$. The centralizer of an $\mathfrak{sl}_2$-triple is reductive and $\kappa$ is non-degenerate on it. So there are $e'$ and $f'$ in its parts of $\varpi_2$-weights $2$ and $-2$ with $\kappa(e',f')\ne0$, and $[e',f']$ is a non-zero multiple of $\varpi_2$ because $\kappa([e',f'],\varpi_2)=\kappa(e',[f',\varpi_2])=2\kappa(e',f')$. All these spaces are defined over $F$. Since $G$ is simply connected the triple integrates to $\iota$, and $\varpi_2$ is the coroot. The element $-1$ of $\SL_2$ maps to $\varpi_2(-1)$, which acts by $-1$ on $\fg_{(1,1)}$, so $\iota$ is injective.

(d) By (b) the weights of $\varpi_2$ on $W$ are $\pm1$, each six times, and $\pm3$, each once. A representation of $\SL_2$ in characteristic zero is determined by its weights.

(e) By (a) the labels of $h_7+\varpi_2$ are $(2,-14,2,2,2,2,2,2)$. The chain of $33$ simple reflections of \cref{ss:comp-bigrading} takes it to the cocharacter with the labels stated, which lies in the closed dominant chamber.
\end{proof}

We fix the triple $(e',\varpi_2,f')$ and write
\[
u(s)=\exp(se')=\iota\begin{pmatrix}1&s\\0&1\end{pmatrix},\qquad w_0=\iota\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad C=\{u(s)\}\cong\mathbb{G}_a .
\]
The group $\iota(\SL_2)$ centralizes $h_7$ and $f_7$. The last assertion of \cref{prop:raising} follows from the lemma: the two triples commute, so the sum is a triple, and $i+j$ is even on every $\fg_{(i,j)}$.

\subsection{Exchange of roots}\label{ss:exchange}
The following lemma is the exchange of roots of Ginzburg, Rallis and Soudry \cite[Section~2.2]{GRS99b}. Its formula is that of Ginzburg and Lapid \cite[Lemma~2.5, (12)]{GL07}, whose hypotheses are stated for subgroups. We need it for two subspaces of the Lie algebra, in duality, whose brackets lie in a subalgebra that they normalize, and we give the short proof in this setting, with one addition on invariance under a further group.

Let $\mathfrak{r}$ be a subalgebra of $\fg(F)$ and let $\mathfrak{x}$, $\mathfrak{y}$ be subspaces of $\fg(F)$ such that $\mathfrak{d}=\mathfrak{r}\oplus\mathfrak{x}\oplus\mathfrak{y}$ is a direct sum and a subalgebra consisting of nilpotent elements. Let $\ell$ be a linear form on $\mathfrak{r}$. Assume that
\begin{equation}\label{eq:exchange-hyp}
[\mathfrak{d},\mathfrak{r}]\subset\mathfrak{r},\qquad[\mathfrak{x},\mathfrak{x}]+[\mathfrak{y},\mathfrak{y}]+[\mathfrak{x},\mathfrak{y}]\subset\mathfrak{r},\qquad\ell\bigl([\mathfrak{d},\mathfrak{r}]+[\mathfrak{x},\mathfrak{x}]+[\mathfrak{y},\mathfrak{y}]\bigr)=0,
\end{equation}
and that $(x,y)\mapsto\ell([x,y])$ is a perfect pairing between $\mathfrak{x}$ and $\mathfrak{y}$. Let $R=\exp\mathfrak{r}$, and let $D_{\mathfrak{x}}=\exp(\mathfrak{r}\oplus\mathfrak{x})$ and $D_{\mathfrak{y}}=\exp(\mathfrak{r}\oplus\mathfrak{y})$. These are unipotent groups over $F$ in which $R$ is normal. By \eqref{eq:exchange-hyp} the form $\ell$, extended by zero on $\mathfrak{x}$ and on $\mathfrak{y}$, vanishes on the commutators of $\mathfrak{r}\oplus\mathfrak{x}$ and of $\mathfrak{r}\oplus\mathfrak{y}$. It follows that $\psi_\ell(\exp X)=\psi(\ell(X))$ is a character of $D_{\mathfrak{x}}(\A)$ and of $D_{\mathfrak{y}}(\A)$, trivial on rational points. For a smooth function $\varphi$ on $[G]$ put
\[
I_{\mathfrak{x}}(\varphi)(g)=\int_{[D_{\mathfrak{x}}]}\varphi(ng)\psi_\ell(n)^{-1}dn,\qquad I_{\mathfrak{y}}(\varphi)(g)=\int_{[D_{\mathfrak{y}}]}\varphi(ng)\psi_\ell(n)^{-1}dn .
\]

\needspace{4\baselineskip}
\begin{lemma}\label{lem:exchange}
In this situation, for every smooth function $\varphi$ on $[G]$ and every $g\in G(\A)$,
\begin{equation}\label{eq:exchange}
I_{\mathfrak{x}}(\varphi)(g)=\int_{\mathfrak{x}(\A)}I_{\mathfrak{y}}(\varphi)(\exp(x)g)\,dx ,
\end{equation}
where $dx$ is the Haar measure for which $\mathfrak{x}(F)\backslash\mathfrak{x}(\A)$ has volume one, the integral being absolutely convergent, and the same holds with $\mathfrak{x}$ and $\mathfrak{y}$ interchanged. In particular $I_{\mathfrak{x}}(\varphi)$ vanishes identically on $G(\A)$ if and only if $I_{\mathfrak{y}}(\varphi)$ does.

Let moreover $c\in G(\A)$ be such that $c^{-1}\exp(x)\,c\,\exp(-x)$ lies in $R(\A)$ and in the kernel of $\psi_\ell$ for every $x\in\mathfrak{x}(\A)$. If $I_{\mathfrak{y}}(\varphi)(cg)=I_{\mathfrak{y}}(\varphi)(g)$ for all $g\in G(\A)$, then $I_{\mathfrak{x}}(\varphi)(cg)=I_{\mathfrak{x}}(\varphi)(g)$ for all $g\in G(\A)$.
\end{lemma}

\begin{proof}
Let $A(g)=\int_{[R]}\varphi(rg)\psi_\ell(r)^{-1}dr$. Then $A(rg)=\psi_\ell(r)A(g)$ for $r\in R(\A)$. For $\gamma=\exp(\xi)$ with $\xi\in\mathfrak{x}(F)$ or $\xi\in\mathfrak{y}(F)$ we have $A(\gamma g)=A(g)$: conjugation by $\gamma$ preserves $R(\A)$, $R(F)$ and the measure, and it preserves $\psi_\ell$ because $\ell(\operatorname{ad}(\xi)^nX)=0$ for $X\in\mathfrak{r}$ and $n\ge1$ by \eqref{eq:exchange-hyp}, and $\varphi$ is left invariant under $\gamma$.

For $y\in\mathfrak{y}(\A)$ and $x\in\mathfrak{x}(\A)$ the commutator $\exp(y)\exp(x)\exp(-y)\exp(-x)$ is the exponential of $[y,x]$ plus iterated brackets of $[y,x]$ with $x$ and $y$. It lies in $R(\A)$, and $\ell$ vanishes on the iterated brackets, which lie in $[\mathfrak{d},\mathfrak{r}]$. Hence
\begin{equation}\label{eq:commute-xy}
A(\exp(y)\exp(x)g)=\psi(\ell([y,x]))\,A(\exp(x)\exp(y)g).
\end{equation}
Similarly $\exp(y)\exp(y')$ and $\exp(y+y')$ differ by an element of $R(\A)$ in the kernel of $\psi_\ell$, so $y\mapsto A(\exp(y)g)$ is a smooth function on the compact group $\mathfrak{y}(F)\backslash\mathfrak{y}(\A)$, and $I_{\mathfrak{y}}(\varphi)(g)=\int_{\mathfrak{y}(F)\backslash\mathfrak{y}(\A)}A(\exp(y)g)\,dy$. The same holds for $\mathfrak{x}$. By the perfect pairing, the characters of $\mathfrak{y}(F)\backslash\mathfrak{y}(\A)$ are the functions $y\mapsto\psi(\ell([y,\xi]))$ with $\xi\in\mathfrak{x}(F)$, each once. By \eqref{eq:commute-xy} with $x=\xi$,
\[
I_{\mathfrak{y}}(\varphi)(\exp(\xi)g)=\int_{\mathfrak{y}(F)\backslash\mathfrak{y}(\A)}A(\exp(y)g)\,\psi(\ell([y,\xi]))\,dy .
\]
These are the Fourier coefficients of $y\mapsto A(\exp(y)g)$. The Fourier series of a smooth function on a compact abelian group of this kind converges absolutely, and its value at $y=0$ gives
\begin{equation}\label{eq:exchange-sum}
A(g)=\sum_{\xi\in\mathfrak{x}(F)}I_{\mathfrak{y}}(\varphi)(\exp(\xi)g).
\end{equation}
Replacing $g$ by $\exp(x)g$ and integrating over $x\in\mathfrak{x}(F)\backslash\mathfrak{x}(\A)$ gives \eqref{eq:exchange}, since $\exp(\xi)\exp(x)$ and $\exp(\xi+x)$ differ by an element of $R(\A)$ in the kernel of $\psi_\ell$, under which $I_{\mathfrak{y}}(\varphi)$ is invariant on the left. The convergence is locally uniform, so the integral over $\mathfrak{x}(\A)$ converges absolutely. If $I_{\mathfrak{y}}(\varphi)=0$ then $I_{\mathfrak{x}}(\varphi)=0$, and the hypotheses are symmetric.

For the last assertion, write $c^{-1}\exp(x)c=r_x\exp(x)$ with $r_x\in R(\A)$ and $\psi_\ell(r_x)=1$. Then
\[
I_{\mathfrak{y}}(\varphi)(\exp(x)cg)=I_{\mathfrak{y}}(\varphi)(c\,r_x\exp(x)g)=I_{\mathfrak{y}}(\varphi)(r_x\exp(x)g)=I_{\mathfrak{y}}(\varphi)(\exp(x)g),
\]
and \eqref{eq:exchange} gives $I_{\mathfrak{x}}(\varphi)(cg)=I_{\mathfrak{x}}(\varphi)(g)$.
\end{proof}

\begin{remark*}
By \eqref{eq:exchange-hyp} the kernel of $\ell$ in $\mathfrak{r}$ is an ideal of $\mathfrak{d}$. When $\mathfrak{x}\ne0$ the quotient is a Heisenberg algebra whose center is the image of $\mathfrak{r}$, and modulo this center the images of $\mathfrak{x}$ and $\mathfrak{y}$ are complementary Lagrangian subspaces. The lemma passes from one of these two polarizations to the other.
\end{remark*}

\subsection{The integrals before and after the exchanges}\label{ss:three-integrals}
Let $\ell=\kappa(f_7,\cdot)$. It vanishes on every $\fg_{(i,j)}$ other than $\fg_{(2,0)}$. Put $W_\pm=\bigoplus_{j>0}\fg_{(1,\pm j)}$, so that $W=W_+\oplus W_-$, and
\[
\mathfrak{l}_0=\fg^{h_7}_{\ge2}\oplus W_+,\qquad\mathfrak{y}_1=[f_7,\fg_{(2,2)}]\subset\fg_{(0,2)} .
\]
By the representation theory of $\mathfrak{sl}_2$, $\operatorname{ad}f_7$ is injective on $\fg^{h_7}_i$ for $i>0$, and $\fg_{(0,2)}=Fe'\oplus\mathfrak{y}_1$. We consider the three subspaces
\begin{align*}
\mathfrak{l}_0&,\\
\mathfrak{l}_1&=(\mathfrak{l}_0\ominus\fg_{(2,-2)})\oplus\mathfrak{y}_1,\\
\mathfrak{l}_2&=(\mathfrak{l}_1\ominus\fg_{(3,-3)})\oplus\fg_{(-1,3)},
\end{align*}
where $\ominus$ removes a direct summand of the decomposition into the spaces $\fg_{(i,j)}$. The integral over $\exp\mathfrak{l}_0$ is the one that the theorem of Gomez, Gourevitch and Sahi shows to be non-zero on $\cE$ (\cref{cor:three-integrals}(a)). Each of the two exchanges of roots replaces a summand by one of the same dimension and leads to the next space (\cref{lem:exchange-data}(b)), and $\mathfrak{l}_2$ has codimension one in $\fg^{h_7+\varpi_2}_{\ge2}$, the Lie algebra of the unipotent group of the larger orbit (\cref{lem:exchange-data}(a)).

\needspace{6\baselineskip}
\begin{lemma}\label{lem:exchange-data}
\begin{enumerate}
\item The spaces $\mathfrak{l}_0$, $\mathfrak{l}_1$, $\mathfrak{l}_2$ are subalgebras of $\fg(F)$ consisting of nilpotent elements, and $\ell$ vanishes on their commutators. We have $\mathfrak{l}_2\oplus Fe'=\fg^{h_7+\varpi_2}_{\ge2}$, and $\mathfrak{l}_2$ is an ideal in it.
\item The hypotheses of \cref{lem:exchange} hold for $\mathfrak{r}=\mathfrak{l}_0\ominus\fg_{(2,-2)}$, $\mathfrak{x}=\fg_{(2,-2)}$, $\mathfrak{y}=\mathfrak{y}_1$, and for $\mathfrak{r}=\mathfrak{l}_1\ominus\fg_{(3,-3)}$, $\mathfrak{x}=\fg_{(3,-3)}$, $\mathfrak{y}=\fg_{(-1,3)}$, in both cases with every $c\in C(\A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Brackets add bidegrees, and $\ell$ is non-zero only on $\fg_{(2,0)}$. By \cref{lem:bigrading}(a) and (b) the spaces $\fg_{(i,j)}$ with $-1\le i\le3$ that are not zero have the following dimensions.
\begin{center}
\begin{tabular}{@{}rccccc@{}}
\toprule
&$i=-1$&$i=0$&$i=1$&$i=2$&$i=3$\\
\midrule
$j=3$&$1^{(2)}$&&$\mathbf{1}$&&$\mathbf{1}$\\
$j=2$&&$4^{(1)}$&&$\mathbf{3}$&\\
$j=1$&$6$&&$\mathbf{6}$&&$\mathbf{6}$\\
$j=0$&&$8$&&$\mathbf{7}$&\\
$j=-1$&$6$&&$6$&&$\mathbf{6}$\\
$j=-2$&&$4$&&$\mathbf{3}^{(1)}$&\\
$j=-3$&$1$&&$1$&&$\mathbf{1}^{(2)}$\\
\bottomrule
\end{tabular}
\end{center}
The bidegrees of $\mathfrak{l}_0$ are those in bold and all those with $i\ge4$. The index $(1)$ marks the spaces of the first exchange, $\mathfrak{x}=\fg_{(2,-2)}$ and $\fg_{(0,2)}=Fe'\oplus\mathfrak{y}$ with $\mathfrak{y}=\mathfrak{y}_1$, and the index $(2)$ those of the second, $\mathfrak{x}=\fg_{(3,-3)}$ and $\mathfrak{y}=\fg_{(-1,3)}$. Thus $\mathfrak{l}_1$ is $\mathfrak{l}_0$ with $\fg_{(2,-2)}$ replaced by $\mathfrak{y}_1$, and $\mathfrak{l}_2$ is $\mathfrak{l}_1$ with $\fg_{(3,-3)}$ replaced by $\fg_{(-1,3)}$.

The spaces with $i+j\ge2$ are $\fg_{(-1,3)}$, $\fg_{(0,2)}$ and the spaces of $\mathfrak{l}_0$ other than $\fg_{(2,-2)}$ and $\fg_{(3,-3)}$, because $i+j$ is even and $j\ge-3$. This gives $\mathfrak{l}_2\oplus Fe'=\fg^{h_7+\varpi_2}_{\ge2}$. The cocharacter $2h_7+\varpi_2$ takes the value $2i+j$ on $\fg_{(i,j)}$. This is $1$ and $2$ on $(-1,3)$ and $(0,2)$, at least $3$ on $(1,1)$ and $(1,3)$, and at least $2i-3>0$ for $i\ge2$. So it is positive on the spaces of $\mathfrak{l}_0$, $\mathfrak{l}_1$ and $\mathfrak{l}_2$, and every subalgebra of their sum consists of nilpotent elements.

In each exchange let $\xi$ and $\eta$ be the bidegrees of $\mathfrak{x}$ and $\mathfrak{y}$, and let $m=2$ in the first exchange and $m=3$ in the second. The cocharacter $mh_7+(m-1)\varpi_2$ takes the value $mi+(m-1)j$ on $\fg_{(i,j)}$, which we call the \emph{weight} of the bidegree. The three conditions of \eqref{eq:exchange-hyp} have one reason: $\xi$ and $\eta$ have weight $m$, the bidegree $(2,0)$ on which $\ell$ is supported has weight $2m$, the weights of $\mathfrak{r}$ are greater than $m$, and every $\fg_{(i,j)}$ of weight at least $2m$ lies in $\mathfrak{r}$. This is read off the table. For $m=2$ and for $m=3$ the bidegrees of weight at least $2m$ are $(1,3)$, $(2,0)$, $(2,2)$ and those with $i\ge3$ other than $(3,-3)$, and they are bidegrees of $\mathfrak{r}$. Besides these spaces, $\mathfrak{r}$ contains $\fg_{(1,1)}$ and $\fg_{(3,-3)}$, of weight $3$, in the first exchange, and $\mathfrak{y}_1$ and $\fg_{(1,1)}$, of weights $4$ and $5$, in the second.

Brackets add weights. The weights of $\mathfrak{d}$ are at least $m$, so those of $[\mathfrak{d},\mathfrak{r}]$ are greater than $2m$: this space lies in $\mathfrak{r}$ and in the kernel of $\ell$. Since $\xi+\eta=(2,0)$, we have $[\mathfrak{x},\mathfrak{y}]\subset\fg_{(2,0)}\subset\mathfrak{r}$. The brackets $[\mathfrak{x},\mathfrak{x}]$ and $[\mathfrak{y},\mathfrak{y}]$ vanish, because $2\xi$ and $2\eta$ have second degrees $-2m$ and $2m$, and $|j|\le3$ by \cref{lem:bigrading}(a).

For the pairing, $\ell([x,y])=\kappa([f_7,x],y)$. In the first exchange the map $\operatorname{ad}f_7$ embeds $\fg_{(2,-2)}$ in $\fg_{(0,-2)}$, and the elements $y\in\fg_{(0,2)}$ orthogonal to the image are those with $\kappa(x,[f_7,y])=0$ for all $x\in\fg_{(2,-2)}$, that is, with $[f_7,y]=0$. These are the multiples of $e'$. So the pairing between $\fg_{(2,-2)}$ and $\fg_{(0,2)}/Fe'$ is perfect, and so is the pairing with $\mathfrak{y}_1$. In the second exchange $\mathfrak{x}$ and $\mathfrak{y}$ have dimension one, and $\operatorname{ad}f_7$ maps $\fg_{(3,-3)}$ isomorphically onto $\fg_{(1,-3)}$, which $\kappa$ pairs perfectly with $\fg_{(-1,3)}$.

For $c=u(s)$ and $x\in\mathfrak{x}(\A)$, the commutator $c^{-1}\exp(x)c\exp(-x)$ is the exponential of a sum of iterated brackets, each containing $e'$ and $x$ at least once. In the first exchange their bidegrees are $(2,0)$, $(2,2)$, or have first degree at least $4$, so they lie in $\mathfrak{r}$. The component in $\fg_{(2,0)}$ is a multiple of $[e',x]$, and $\ell([e',x])=\kappa([f_7,e'],x)=0$. In the second exchange their bidegrees are $(3,-1)$, $(3,1)$, $(3,3)$ or have first degree at least $6$, and they lie in $\mathfrak{r}$ and in the kernel of $\ell$. This is (b).

By \eqref{eq:exchange-hyp} the spaces $\mathfrak{r}\oplus\mathfrak{x}$ and $\mathfrak{r}\oplus\mathfrak{y}$ are subalgebras on whose commutators $\ell$ vanishes. They are $\mathfrak{l}_0$ and $\mathfrak{l}_1$ in the first exchange, $\mathfrak{l}_1$ and $\mathfrak{l}_2$ in the second. Finally $[e',\mathfrak{l}_2]\subset\mathfrak{l}_2$, because $\operatorname{ad}e'$ adds $(0,2)$ and $\fg_{(0,0)}$ does not occur in $\mathfrak{l}_2$.
\end{proof}

For $a=0,1,2$ let $L_a(\varphi)(g)=\int_{[\exp\mathfrak{l}_a]}\varphi(ng)\psi_\ell(n)^{-1}dn$.

\begin{corollary}\label{cor:three-integrals}
\begin{enumerate}
\item There is $\varphi\in\cE$ with $L_0(\varphi)(1)\ne0$.
\item Suppose that $\mathcal{F}_{h_7+\varpi_2,f_7+\lambda f'}$ vanishes on $\cE$ for every $\lambda\in F^\times$. Then $L_0(\varphi)(cg)=L_0(\varphi)(g)$ for all $\varphi\in\cE$, $c\in C(\A)$ and $g\in G(\A)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The pair $(2\rho^\vee,\kappa(f_7,\cdot))$ is a Whittaker pair, and its Fourier coefficient is the integral of \cref{prop:residue}(c), which is non-zero on $\cE$. The comparison \cite[Theorem~C]{GGS17} is stated for an automorphic representation of $G(\A)$; the space $\cE$ is a space of smooth automorphic forms on $[G]$ stable under right translation by $G(\A)$, and the proof of the theorem applies to it: at each step of the deformation between $2\rho^\vee$ and $h_7$ it compares two coefficients by integration over a compact quotient of a unipotent group and by a Fourier expansion on a compact abelian quotient, and this replaces the form only by right translates \cite[Section~6, Lemma~6.0.2]{GGS17}, \cite[Lemma~8.3]{GGS21}. By that theorem the coefficient $\mathcal{F}_{h_7,f_7}$ of the neutral pair $(h_7,\kappa(f_7,\cdot))$, in which $h_7$ is the neutral element of an $\mathfrak{sl}_2$-triple of $f_7$, is non-zero on $\cE$. The form $(X,Y)\mapsto\ell([X,Y])$ on $W$ is non-degenerate and pairs $\varpi_2$-weights $j$ and $-j$, so $W_+$ is a Lagrangian subspace and $\mathfrak{l}_0$ is a maximal isotropic subalgebra of $\fg^{h_7}_{\ge1}$. By \cite[Lemma~6.0.2]{GGS17}, $L_0$ is non-zero on $\cE$.

(b) Let $U'=\exp(\fg^{h_7+\varpi_2}_{\ge2})$. By \cref{lem:exchange-data}(a) it is the semidirect product of $C$ and the normal subgroup $\exp\mathfrak{l}_2$. Since $\kappa(f',\mathfrak{y}_1)=\kappa([f',f_7],\fg_{(2,2)})=0$, the character $\psi_{f_7+\lambda f'}$ of $U'(\A)$ restricts to $\psi_\ell$ on $\exp\mathfrak{l}_2$ and to $u(s)\mapsto\psi(\lambda\kappa(f',e')s)$ on $C$. The group $C$ centralizes $f_7$, so conjugation by $C(\A)$ preserves $\psi_\ell$ on $\exp\mathfrak{l}_2$. Hence $s\mapsto L_2(\varphi)(u(s)g)$ is a smooth function on $F\backslash\A$, and its Fourier coefficients are the numbers $\mathcal{F}_{h_7+\varpi_2,f_7+\lambda f'}(\varphi)(g)$ with $\lambda\in F$. If they vanish for all $\lambda\ne0$, the function is constant, so $L_2(\varphi)$ is invariant on the left under $C(\A)$. By \cref{lem:exchange-data}(b) and the last assertion of \cref{lem:exchange}, applied to the second exchange and then to the first, $L_1(\varphi)$ and $L_0(\varphi)$ are invariant on the left under $C(\A)$.
\end{proof}

\subsection{The Heisenberg group}\label{ss:heisenberg}
It remains to show that the invariance in \cref{cor:three-integrals}(b) is impossible.

Let $\omega(X,Y)=\ell([X,Y])$ be the symplectic form on $W$. The group $\iota(\SL_2)$ preserves $\omega$, and $W_+$ and $W_-$ are Lagrangian subspaces in duality, exchanged by $w_0$ and preserved by $\varpi_2$. Let $\mathrm{Heis}(W)=W\times\mathbb{G}_a$ be the Heisenberg group with the law $(X,t)(X',t')=(X+X',t+t'+\tfrac12\omega(X,X'))$. Write $X=X_1+X_2+\cdots$ for the components of $X\in\fg^{h_7}_{\ge1}$. By the Campbell--Hausdorff formula the map
\[
\exp(X)\mapsto(X_1,\ell(X_2))
\]
is a surjective homomorphism from $\exp(\fg^{h_7}_{\ge1})$ to $\mathrm{Heis}(W)$. It is equivariant for $\iota(\SL_2)$, acting on $\mathrm{Heis}(W)$ through $W$, and its kernel is contained in $\exp(\fg^{h_7}_{\ge2})$ and in the kernel of $\psi_\ell$. We write $x$ and $y$ for elements of $W_+$ and $W_-$, and also for the elements $(x,0)$ and $(y,0)$ of $\mathrm{Heis}(W)$. Then
\begin{equation}\label{eq:heis}
y\,x=x\,y\,(0,\omega(y,x)),\qquad x+y=x\,y\,(0,-\tfrac12\omega(x,y)).
\end{equation}

Fix $\varphi\in\cE$. For $g\in G(\A)$ the function $n\mapsto\mathcal{F}_{h_7,f_7}(\varphi)(ng)$ on the adelic points of $\exp(\fg^{h_7}_{\ge1})$ factors through a function $A_g$ on $\mathrm{Heis}(W)(\A)$, which is left invariant under $\mathrm{Heis}(W)(F)$ and satisfies $A_g((0,t)h)=\psi(t)A_g(h)$. For $y\in W_-(\A)$ put
\[
p_g(y)=\int_{[W_+]}A_g(x\,y)\,dx=L_0(\varphi)(\exp(y)g).
\]

Let $\mathcal{S}(W_-(\A))$ be the space of Schwartz--Bruhat functions. For $s\in\A$ write the action of $u(-s)$ on $W=W_+\oplus W_-$ in block form, so that $u(-s)r=B_sr+D_sr$ for $r\in W_-$, with $B_sr\in W_+$ and $D_sr\in W_-$, and put
\[
Q_s(r)=\omega(B_sr,D_sr).
\]
We define operators on $\mathcal{S}(W_-(\A))$ by
\begin{equation}\label{eq:operators}
(\mathsf{F}p)(y)=\int_{W_-(\A)}\psi(\omega(r,w_0^{-1}y))\,p(r)\,dr,\qquad(\mathsf{N}(s)p)(r)=\psi(-\tfrac12Q_s(r))\,p(D_sr),
\end{equation}
with the measure on $W_-(\A)$ for which $W_-(F)$ has covolume one. The operator $\mathsf{F}$ is a Fourier transform composed with the linear isomorphism $w_0^{-1}\colon W_-\to W_+$, and it is invertible. The map $D_s$ is unipotent, and $\mathsf{N}(s)$ is invertible.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:pg}
\begin{enumerate}
\item The function $p_g$ belongs to $\mathcal{S}(W_-(\A))$.
\item For all $g\in G(\A)$ we have $p_{w_0g}=\mathsf{F}p_g$.
\item If $L_0(\varphi')$ is invariant on the left under $C(\A)$ for every $\varphi'\in\cE$, then $p_{u(s)g}=\mathsf{N}(s)p_g$ for all $s\in\A$ and $g\in G(\A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\eta\in W_-(F)$, \eqref{eq:heis} and the invariance of $A_g$ under $\eta$ give
\begin{equation}\label{eq:pg-coeff}
p_g(y+\eta)=\int_{[W_+]}\psi(\omega(x,\eta))\,A_g(x\,y)\,dx .
\end{equation}
The numbers $p_g(y+\eta)$ are the Fourier coefficients of the smooth function $x\mapsto A_g(x\,y)$ on the compact group $[W_+]$, whose characters are the $x\mapsto\psi(\omega(\eta,x))$, and
\begin{equation}\label{eq:pg-series}
A_g(x\,y)=\sum_{\eta\in W_-(F)}\psi(\omega(\eta,x))\,p_g(y+\eta).
\end{equation}

(a) Let $\Omega$ be a compact subset of $W_-(\A)$ with $\Omega+W_-(F)=W_-(\A)$. The function $(x,y)\mapsto A_g(x\,y)$ is smooth, and for $y$ in a compact neighborhood of $\Omega$ it is invariant under translation of $x$ by one compact open subgroup of the finite adeles of $W_+$, because $\varphi$ is fixed on the right by an open subgroup of $G$ at the finite places. The coefficients \eqref{eq:pg-coeff} with $y\in\Omega$ vanish unless $\eta$ lies in a lattice of $W_-(F)$, so the support of $p_g$ in the finite adeles is compact. The same argument applied to translations of $y$ shows that $p_g$ is invariant under a compact open subgroup of the finite adeles. At the archimedean places, the derivatives of $A_g(x\,y)$ in $x$ and $y$ are bounded on $[W_+]\times\Omega$, and integration by parts in \eqref{eq:pg-coeff} shows that $p_g(y+\eta)$ and its derivatives in $y$ decrease faster than any power of the archimedean norm of $\eta$ as $\eta$ runs through that lattice.

(b) Since $w_0\in G(F)$ normalizes $\exp(\fg^{h_7}_{\ge2})$ and fixes $\psi_{f_7}$, we have $A_{w_0g}(h)=A_g(w_0^{-1}\cdot h)$. For $y\in W_-(\A)$ put $x'=w_0^{-1}y\in W_+(\A)$. The substitution $y'=w_0^{-1}x$ and \eqref{eq:heis} give
\[
p_{w_0g}(y)=\int_{[W_-]}A_g(y'\,x')\,dy'=\int_{[W_-]}\psi(\omega(y',x'))\,A_g(x'\,y')\,dy'.
\]
Inserting \eqref{eq:pg-series} and unfolding the sum over $\eta$ gives $\int_{W_-(\A)}\psi(\omega(r,x'))p_g(r)\,dr$.

(c) By the invariance and the definition of $B_s$ and $D_s$,
\[
p_{u(s)g}(r)=L_0(\varphi)(\exp(r)u(s)g)=L_0(\varphi)\bigl(u(-s)\exp(r)u(s)g\bigr)=L_0(\varphi)(\exp(B_sr+D_sr)g).
\]
By \eqref{eq:heis}, $B_sr+D_sr=(B_sr)\,(D_sr)\,(0,-\tfrac12Q_s(r))$ in $\mathrm{Heis}(W)$. The integral defining $L_0$ is invariant under left translation by $W_+(\A)$, and the center acts by $\psi$. This gives $\psi(-\tfrac12Q_s(r))\,p_g(D_sr)$.
\end{proof}

\needspace{6\baselineskip}
\begin{lemma}\label{lem:Qs}
For $r=r'+r''$ with $r'\in\fg_{(1,-1)}$ and $r''\in\fg_{(1,-3)}$ we have $Q_s(r'+r'')=s\,Q_1(r'+s\,r'')$. The quadratic form $Q_1$ on the space $W_-$, of dimension $7$, is non-degenerate.
\end{lemma}

\begin{proof}
Let $s=\lambda^2$. Then $u(-s)=\varpi_2(\lambda)u(-1)\varpi_2(\lambda)^{-1}$, and $\varpi_2(\lambda)$ preserves $W_\pm$ and $\omega$, so $Q_s(r)=Q_1(\varpi_2(\lambda)^{-1}r)$. Now $\varpi_2(\lambda)^{-1}(r'+r'')=\lambda r'+\lambda^3r''$ and $Q_1(\lambda(r'+\lambda^2r''))=\lambda^2Q_1(r'+\lambda^2r'')$. Both sides of the asserted identity are polynomials in $s$, and they agree at the squares of an algebraic closure. Since $u(-1)$ preserves $\omega$ and $W_\pm$ are isotropic, $\omega(B_1r,D_1r_1)$ is symmetric in $r$ and $r_1$. It is the polar form of $Q_1$. The map $D_1$ is invertible and $\omega$ pairs $W_+$ and $W_-$ perfectly, so $Q_1$ is non-degenerate if $B_1\colon W_-\to W_+$ is injective. By \cref{lem:bigrading}(d) it suffices to check this on the standard representation of $\SL_2$ and on its symmetric cube. On the standard representation, $B_1$ maps a vector of weight $-1$ to a non-zero vector of weight $1$. On the cubic forms in $P$ and $Q$, with $u(-1)$ the substitution $Q\mapsto Q-P$, the images of $PQ^2$ and $Q^3$ have components $P^3-2P^2Q$ and $-P^3+3P^2Q$ in weights $3$ and $1$, and these are independent.
\end{proof}

\subsection{Gauss sums at one place}\label{ss:gauss}
The sign in \cref{lem:gauss} below is that of a product of seven quadratic Gauss sums over a finite field: multiplying the uniformizer by a unit that is not a square changes the sign of each of them.

Let $v_0$ be a finite place of $F$ of odd residue characteristic at which $\psi$ is unramified, with residue field of cardinality $q$, and such that there is a lattice $\Delta$ in $W_-(F_{v_0})$ on which the polar form of $Q_1$ takes values in $\mathcal{O}_{v_0}$ and is unimodular. Almost every place qualifies, by \cref{lem:Qs}. We write $k=F_{v_0}$, with ring of integers $\mathcal{O}$ and a uniformizer $\pi$, and we fix a unit $\theta\in\mathcal{O}^\times$ that is not a square.

The formulas \eqref{eq:operators} with $\A$ replaced by $k$ define operators $\mathsf{F}_k$ and $\mathsf{N}_k(s)$, $s\in k$, on the space $\mathcal{S}_k=\mathcal{S}(W_-(k))$ of locally constant functions of compact support, for a Haar measure on $W_-(k)$. The group $\mathrm{Heis}(W)(k)$ acts on $\mathcal{S}_k$ by
\[
\rho\bigl(x\,y\,(0,t)\bigr)p(r)=\psi(t+\omega(r,x))\,p(r+y).
\]

\needspace{4\baselineskip}
\begin{lemma}\label{lem:schur}
\begin{enumerate}
\item A linear operator on $\mathcal{S}_k$ that commutes with $\rho(h)$ for all $h\in \mathrm{Heis}(W)(k)$ is a scalar.
\item For all $h\in \mathrm{Heis}(W)(k)$ and $s\in k$ we have $\mathsf{N}_k(s)\rho(h)\mathsf{N}_k(s)^{-1}=\rho(u(s)\cdot h)$ and $\mathsf{F}_k\rho(h)\mathsf{F}_k^{-1}=\rho(w_0\cdot h)$. For $a\in k^\times$ the operator $(\mathsf{D}(a)p)(r)=p(\varpi_2(a)^{-1}r)$ satisfies $\mathsf{D}(a)\rho(h)\mathsf{D}(a)^{-1}=\rho(\varpi_2(a)\cdot h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The representation $\rho$ is the Schr\"odinger model for the polarization $W=W_+\oplus W_-$, which is irreducible \cite[Chapter~I, Lemma~2.1(ii)]{Kud96}. Since $\mathcal{S}_k$ has countable dimension, Schur's lemma gives (a).

(b) It suffices to take $h=x_0\in W_+(k)$ and $h=y_0\in W_-(k)$. For $\mathsf{D}(a)$ this is immediate, since $\varpi_2(a)$ preserves $\omega$. For $\mathsf{F}_k$, translation of $p$ by $y_0$ multiplies $\mathsf{F}_kp(y)$ by $\psi(-\omega(y_0,w_0^{-1}y))=\psi(\omega(y,w_0y_0))$, and multiplication of $p$ by $\psi(\omega(r,x_0))$ translates $\mathsf{F}_kp$ by $w_0x_0$. For $\mathsf{N}_k(s)$ write $u(s)x_0=A_s'x_0$ and $u(s)y_0=B_s'y_0+D_s'y_0$, so that $D_s'=D_s^{-1}$. Then $\mathsf{N}_k(s)\rho(x_0)p(r)=\psi(-\tfrac12Q_s(r)+\omega(D_sr,x_0))p(D_sr)$, and $\omega(D_sr,x_0)=\omega(u(-s)r,x_0)=\omega(r,A_s'x_0)$. Next, $u(s)\cdot y_0=(B'_sy_0)(D'_sy_0)(0,-\tfrac12\omega(B'_sy_0,D'_sy_0))$ by \eqref{eq:heis}, so
\[
\rho(u(s)\cdot y_0)\mathsf{N}_k(s)p(r)=\psi\bigl(-\tfrac12\omega(B'_sy_0,D'_sy_0)+\omega(r,B'_sy_0)-\tfrac12Q_s(r+D'_sy_0)\bigr)\,p(D_sr+y_0).
\]
Let $b_s(r,r_1)=\omega(B_sr,D_sr_1)$ be the polar form of $Q_s$. Applying $u(-s)$ to both arguments gives $\omega(r,B'_sy_0)=\omega(D_sr,A_{-s}'B'_sy_0)$ and $\omega(B'_sy_0,D'_sy_0)=\omega(A'_{-s}B'_sy_0,y_0)$, and $u(-s)u(s)y_0=y_0$ gives $B_sD'_sy_0=-A'_{-s}B'_sy_0$. Hence $b_s(r,D'_sy_0)=\omega(r,B'_sy_0)$ and $Q_s(D'_sy_0)=-\omega(B'_sy_0,D'_sy_0)$, and the exponent reduces to $-\tfrac12Q_s(r)$.
\end{proof}

For $a\in k^\times$ put
\[
\mathsf{M}(a)=\mathsf{N}_k(a)\,\mathsf{F}_k\,\mathsf{N}_k(a^{-1})\,\mathsf{F}_k^{-1}\,\mathsf{N}_k(a),\qquad\mathsf{T}(a)=\mathsf{M}(a)\mathsf{M}(1)^{-1}.
\]
In $\iota(\SL_2(k))$ we have $u(a)\,w_0\,u(a^{-1})\,w_0^{-1}\,u(a)=\varpi_2(a)\,w_0$ for $a\in k^\times$, by a computation with $2\times2$ matrices.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:gauss}
There is a function $\epsilon\colon k^\times\to\C^\times$ with $\mathsf{T}(a)=\epsilon(a)\mathsf{D}(a)$ for all $a\in k^\times$, and
\[
\epsilon(\theta)=1,\qquad\epsilon(\pi\theta)=-\epsilon(\pi).
\]
\end{lemma}

\begin{proof}
By \cref{lem:schur}(b) and the identity above, $\mathsf{T}(a)\rho(h)\mathsf{T}(a)^{-1}=\rho(\varpi_2(a)\cdot h)$, so $\mathsf{T}(a)\mathsf{D}(a)^{-1}$ commutes with $\rho$ and is a scalar $\epsilon(a)$ by \cref{lem:schur}(a). Thus $\mathsf{M}(a)=\epsilon(a)\mathsf{D}(a)\mathsf{M}(1)$, and evaluating at the origin gives
\begin{equation}\label{eq:chi}
(\mathsf{M}(a)p)(0)=\epsilon(a)\,(\mathsf{M}(1)p)(0)\qquad(p\in\mathcal{S}_k).
\end{equation}

The maps $D_a$ with $a\in\mathcal{O}$ form a compact group of unipotent maps, so there are arbitrarily small lattices $L$ in $W_-(k)$ which they preserve and on which $\tfrac12Q_a$ takes values in $\mathcal{O}$ for all $a\in\mathcal{O}$. For such $L$ we have $\mathsf{N}_k(a)1_L=1_L$ for $a\in\mathcal{O}$. By Fourier inversion $\mathsf{F}_k^{-1}1_L$ is a positive multiple $c_L1_{L^*}$ of the characteristic function of the lattice $L^*=\{r:\psi(\omega(r,w_0^{-1}y))=1\text{ for all }y\in L\}$. Since $(\mathsf{N}_k(a)p)(0)=p(0)$ for every $p$, we get for $a\in\mathcal{O}\smallsetminus\{0\}$
\[
(\mathsf{M}(a)1_L)(0)=\bigl(\mathsf{F}_k\mathsf{N}_k(a^{-1})c_L1_{L^*}\bigr)(0)=c_L\int_{D_{1/a}^{-1}L^*}\psi\bigl(-\tfrac12Q_{1/a}(r)\bigr)\,dr .
\]
Substitute $r=r'+a\,r''$ with $r'\in\fg_{(1,-1)}(k)$ and $r''\in\fg_{(1,-3)}(k)$. By \cref{lem:Qs}, $Q_{1/a}(r'+ar'')=a^{-1}Q_1(r'+r'')$, and so
\begin{equation}\label{eq:Ma}
(\mathsf{M}(a)1_L)(0)=c_L\,|a|\int_{\Omega}\psi\Bigl(-\frac{Q_1(\rho)}{2a}\Bigr)d\rho ,
\end{equation}
where $\Omega$ is a lattice depending on $a$ and $L$, which contains $\Delta$ when $L$ is small enough.

Let $b$ be the polar form of $Q_1$, let $u\in k$ have valuation $0$ or $-1$, and let $\Omega\supset\Delta$ be a lattice. We claim that
\begin{equation}\label{eq:stationary}
\int_\Omega\psi\bigl(\tfrac12uQ_1(\rho)\bigr)d\rho=\int_\Delta\psi\bigl(\tfrac12uQ_1(\rho)\bigr)d\rho .
\end{equation}
For $m\ge1$ let $\Omega_m$ be the set of $\rho\in\Omega$ with $\pi^m\rho\in\Delta$ and $\pi^{m-1}\rho\notin\Delta$. Let $n=m$ if $u$ has valuation $-1$ and $n=m-1$ if $u$ is a unit. Then $\Omega_m$ is stable under translation by $\pi^n\Delta$, and for $\rho\in\Omega_m$ and $t\in\pi^n\Delta$
\[
\tfrac12uQ_1(\rho+t)-\tfrac12uQ_1(\rho)=u\,b(\rho,t)+\tfrac12uQ_1(t),
\]
where $\tfrac12uQ_1(t)\in\mathcal{O}$. Since $\pi^m\rho$ is a primitive vector of $\Delta$ and $b$ is unimodular, $t\mapsto u\,b(\rho,t)$ maps $\pi^n\Delta$ onto $\pi^{-1}\mathcal{O}$. So $t\mapsto\psi(u\,b(\rho,t))$ is a non-trivial character of $\pi^n\Delta$, and the integral over each coset of $\pi^n\Delta$ in $\Omega_m$ vanishes. This proves \eqref{eq:stationary}.

Normalize the measure so that $\Delta$ has volume one, and let $I(u)$ be the right side of \eqref{eq:stationary}. If $u$ is a unit, $I(u)=1$. If $u$ has valuation $-1$, the integrand depends only on $\rho$ modulo $\pi\Delta$, and $I(u)=q^{-7}\sum_x\psi(\tfrac12u\bar Q(x))$, the sum over $x\in\Delta/\pi\Delta$, where $\bar Q$ is the reduction of $Q_1$, a non-degenerate quadratic form in seven variables over the residue field. Diagonalizing $\bar Q$ gives $I(u)=q^{-7}\prod_{i=1}^7G(u\,u_i)$ with units $u_i$ and $G(c)=\sum_x\psi(\tfrac12cx^2)$, the sum over the residue field, for $c$ of valuation $-1$. For a unit $\theta'$ that is not a square, each non-zero residue class is of the form $x^2$ for two values of $x$ or of the form $\theta'x^2$ for two values of $x$, so $G(c)+G(c\,\theta')$ is twice the sum of a non-trivial character over the residue field, which is zero. Also $|G(c)|^2=q$. Hence
\[
I(u\,\theta')=(-1)^7I(u)=-I(u)\ne0 .
\]
By \eqref{eq:chi}, \eqref{eq:Ma} and \eqref{eq:stationary}, for $L$ small enough,
\[
\epsilon(a)=|a|\,\frac{I(-1/a)}{I(-1)}=|a|\,I(-1/a)\qquad\text{for }a\in\{\theta,\pi,\pi\theta\}.
\]
This gives $\epsilon(\theta)=1$, and $\epsilon(\pi\theta)=q^{-1}I(-\theta^{-1}\pi^{-1})=-q^{-1}I(-\pi^{-1})=-\epsilon(\pi)$.
\end{proof}

\begin{remark*}
The sign in \cref{lem:gauss} is the statement that the metaplectic cover of the symplectic group of $W$ restricts to the non-trivial cover of $\iota(\SL_2(k))$. The Dynkin index of $W$, the sum $5\cdot1+10=15$ of the indices of its summands in \cref{lem:bigrading}(d), is odd, and the criterion of Gao, Liu and Tsai gives this non-splitting as well \cite[Proposition~2.5 with $n=1$, Table~5 and Section~3.6.3]{GLT25}.
\end{remark*}

\begin{proof}[Proof of \cref{prop:raising}]
The existence of the triple and the last assertion are in \cref{lem:bigrading}. Suppose that $\mathcal{F}_{h_7+\varpi_2,f_7+\lambda f'}$ vanishes on $\cE$ for all $\lambda\in F^\times$. By \cref{cor:three-integrals}(b) and \cref{lem:pg}, for every $\varphi\in\cE$ the functions $p_g\in\mathcal{S}(W_-(\A))$ satisfy $p_{w_0g}=\mathsf{F}p_g$ and $p_{u(s)g}=\mathsf{N}(s)p_g$ for all $g$ and all $s\in\A$. We apply this with $s\in k$, embedded in $\A$ at the place $v_0$. For $a\in k^\times$ let $m(a)=u(a)\,w_0\,u(a^{-1})\,w_0^{-1}\,u(a)\in G(\A)$. Its component at $v_0$ is $\varpi_2(a)\,w_0$, by the identity before \cref{lem:gauss}, and its components at the other places are $w_0w_0^{-1}=1$. So $m(a)m(1)^{-1}$ is the element $\varpi_2(a)$ of $G(k)$, and
\[
\bigl(m(\pi\theta)m(1)^{-1}\bigr)^{-1}\,m(\pi)m(1)^{-1}\,m(\theta)m(1)^{-1}=\varpi_2(\pi\theta)^{-1}\varpi_2(\pi)\varpi_2(\theta)=1 .
\]
The space $\mathcal{S}(W_-(\A))$ is the tensor product of $\mathcal{S}_k$ and of the space of Schwartz--Bruhat functions of the remaining variables. With a factorization of the measure, $\mathsf{F}$ is the tensor product of $\mathsf{F}_k$ and a Fourier transform $\mathsf{F}^k$ in the remaining variables, and $\mathsf{N}(s)=\mathsf{N}_k(s)\otimes1$ for $s\in k$. Hence $p_{m(a)g}=(\mathsf{M}(a)\otimes1)p_g$, the factors $\mathsf{F}^k$ and $(\mathsf{F}^k)^{-1}$ cancelling, and all these operators are invertible. The displayed relation in $G(\A)$ and \cref{lem:gauss} give
\[
p_g=\bigl(\mathsf{T}(\pi\theta)^{-1}\mathsf{T}(\pi)\mathsf{T}(\theta)\otimes1\bigr)p_g=\frac{\epsilon(\pi)\epsilon(\theta)}{\epsilon(\pi\theta)}\bigl(\mathsf{D}(\pi\theta)^{-1}\mathsf{D}(\pi)\mathsf{D}(\theta)\otimes1\bigr)p_g=-p_g .
\]
Hence $p_g=0$ for all $g$ and all $\varphi\in\cE$, and $L_0(\varphi)(g)=p_g(0)=0$. This contradicts \cref{cor:three-integrals}(a).
\end{proof}

\section{The descent to \texorpdfstring{$\SL_3$}{SL₃}}\label{sec:descent}

The orbit found in \cref{sec:raising} has a second description, as the orbit of the sum of a subregular nilpotent element of a subgroup of type $E_6$ and a regular nilpotent element of the commuting subgroup of type $A_2$. In this section we pass to that description over $F$. It produces a quasi-split form $H$ of $\SL_3$ over $F$, the descent group. The Fourier coefficient of $\cE$ along the subregular element of $E_6$ restricts to a space $\mathcal{D}$ of functions on $[H]$ with a non-zero Whittaker coefficient.

\subsection{The subgroup of type \texorpdfstring{$E_6\times A_2$}{E₆×A₂}}\label{ss:E6A2}
Let $\tilde\alpha$ be the highest root of $E_8$. It equals $\varpi_8$, and $\tilde\alpha-\alpha_8$ is a root. Let $A^{\circ}$ be the subgroup of $G$ generated by the root subgroups of $\pm\alpha_1,\dots,\pm\alpha_6$, and $H^{\circ}$ the subgroup generated by the root subgroups of the roots $\pm\alpha_8$, $\pm(\tilde\alpha-\alpha_8)$, $\pm\tilde\alpha$. They have types $E_6$ and $A_2$, and they commute, since $\tilde\alpha$ and $\alpha_8$ are orthogonal to $\alpha_1,\dots,\alpha_6$. The root lattice of $A_2$ has index three in its dual lattice, whose other classes contain no vector of integral norm, so it is saturated in the lattice of $E_8$. Hence $H^\circ$ is simply connected, and $H^\circ\cong\SL_3$. Let $T^\circ=T_0\cap H^\circ$ be its maximal torus, and $Z^\circ\cong\mu_3$ its center.

Let $x^\circ$ be a subregular nilpotent element of $\Lie A^\circ$, with a neutral element $h^\circ\in\Lie(T_0\cap A^\circ)$ that is dominant for $\alpha_1,\dots,\alpha_6$ and for which $x^\circ$ has weight $-2$. Let $z_3^\circ=2\tilde\alpha$, a cocharacter of $T^\circ$, which pairs to $2$ with $\alpha_8$ and with $\tilde\alpha-\alpha_8$, and let $y^\circ=e_{-\alpha_8}+e_{-(\tilde\alpha-\alpha_8)}$, a regular nilpotent element of $\Lie H^\circ$ of weight $-2$ for $z_3^\circ$. As in \cref{ss:bigrading}, the commuting cocharacters $h^\circ$ and $z_3^\circ$ give a bigrading of $\fg$, and we use the words bidegree, first degree and second degree for it.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:E6grading}
\begin{enumerate}
\item The labels of $h^\circ$ are $(2,2,2,0,2,2,-12,0)$. Those of $z_3^\circ$ are $2$ at $\alpha_8$ and $0$ at the other simple roots.
\item All bidegrees are pairs of even integers. The dimensions of the spaces of bidegree $(i,j)$ with $0\le i\le4$ and $j\ge0$ are as follows. There is no bidegree with $|j|>4$, the dimensions are unchanged under $i\mapsto-i$ and under $j\mapsto-j$, and $j=\pm4$ occurs only for $i=0$.
\begin{center}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
$(i,j)$&$(0,0)$&$(0,2)$&$(0,4)$&$(2,0)$&$(2,2)$&$(4,0)$&$(4,2)$\\
\midrule
dimension&$16$&$8$&$1$&$14$&$6$&$13$&$6$\\
\bottomrule
\end{tabular}
\end{center}
\item The centralizer in $\fg$ of an $\mathfrak{sl}_2$-triple containing $h^\circ$ and $x^\circ$ is $\Lie H^\circ$. The orbit of $x^\circ$ in $\fg$, which is the orbit $E_6(a_1)$ of $E_8$, has dimension $214$.
\item The Weyl group conjugate of $h^\circ+z_3^\circ$ in the closed dominant chamber has labels $(0,0,0,2,0,0,0,2)$. The eigenvalues of $h^\circ+z_3^\circ$ on $\fg$ are even, and its eigenspaces for the eigenvalues $0$ and $2$ both have dimension $28$.
\item The centralizer of $Z^\circ$ in $G$ is $A^\circ H^\circ$.
\end{enumerate}
\end{lemma}

\begin{proof}
The weighted diagram of the subregular orbit of $E_6$ has the label $0$ at the node $\alpha_4$ and $2$ elsewhere. The element of $\Lie(T_0\cap A^\circ)$ with these labels at $\alpha_1,\dots,\alpha_6$ is
\[
h^\circ=12\alpha_1^\vee+16\alpha_2^\vee+22\alpha_3^\vee+30\alpha_4^\vee+22\alpha_5^\vee+12\alpha_6^\vee ,
\]
and its labels at $\alpha_7$ and $\alpha_8$ are $-12$ and $0$, since among $\alpha_1,\dots,\alpha_6$ only $\alpha_6$ is joined to $\alpha_7$, and none to $\alpha_8$. The labels of $z_3^\circ=2\tilde\alpha$ follow from $\tilde\alpha=\varpi_8$. The table in (b) is the count of the roots $\beta$ of $E_8$ by the pair $(\langle\beta,h^\circ\rangle,\langle\beta,z_3^\circ\rangle)$, with $\Lie T_0$ added in bidegree $(0,0)$; the count was made with the programs of \cite{Record}. The chain of $30$ simple reflections of \cref{ss:comp-E6} takes $h^\circ+z_3^\circ$ to the cocharacter of (d), which lies in the closed dominant chamber. By (b) the eigenspaces of $h^\circ$ for $0$ and $2$ have dimensions $16+2\cdot8+2\cdot1=34$ and $14+2\cdot6=26$. So the centralizer of the triple has dimension $8$, and it contains $\Lie H^\circ$. The centralizer of $x^\circ$ has the dimension $34$ of $\fg^{h^\circ}_0$, because $h^\circ$ is even. In the same way the eigenspaces of $h^\circ+z_3^\circ$ for $0$ and $2$ have dimensions $16+6+6$ and $14+8+6$, the summands being the bidegrees $(0,0)$, $(\pm2,\mp2)$ and $(2,0)$, $(0,2)$, $(4,-2)$. For (e), the centralizer of a semisimple element in the simply connected group $G$ is connected and reductive, and that of a generator of $Z^\circ$ contains $T_0$ and $A^\circ H^\circ$. The root system of type $E_6+A_2$ is a maximal closed subsystem of that of $E_8$, and $G$ has trivial center.
\end{proof}

The nilpotent orbit of $E_8$ with weighted diagram $(0,0,0,2,0,0,0,2)$ is the orbit $E_8(b_6)$. It has dimension $220$, and the centralizer of an element of it in the adjoint group $G$ has component group $S_3$ \cite[Section~13.1, the table for type~$E_8$]{Car85}.

\subsection{The form of \texorpdfstring{$\SL_3$}{SL₃} over \texorpdfstring{$F$}{F}}\label{ss:form}
Let $u=f_7+\lambda f'$ and $h_u=h_7+\varpi_2$ be as in \cref{prop:raising}, with the triple $(e_u,h_u,u)$, where $e_u=e_7+\lambda^{-1}e'$. Let $\bar F$ be an algebraic closure of $F$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:forms-over-F}
There are connected semisimple subgroups $A$ and $H$ of $G$, defined over $F$ and commuting with each other, and elements $x,h\in\Lie A(F)$ and $y,z_3\in\Lie H(F)$, with the following properties.
\begin{enumerate}
\item We have $u=x+y$ and $h_u=h+z_3$.
\item There is $g\in G(\bar F)$ whose conjugation maps $A$, $H$, $x$, $h$, $y$, $z_3$ to $A^\circ$, $H^\circ$, $x^\circ$, $h^\circ$, $y^\circ$, $z_3^\circ$, in this order.
\item The group $H$ is simply connected and quasi-split over $F$. So $H$ is isomorphic to $\SL_3$, or to the special unitary group $\SU_3$ of a hermitian space of dimension three with an isotropic vector over a quadratic extension of $F$.
\end{enumerate}
\end{proposition}

\begin{proof}
By \cref{lem:bigrading}(e) and \cref{lem:E6grading}(d) there is $g_1\in G(\bar F)$ with $\operatorname{Ad}(g_1)h_u=h^\circ+z_3^\circ$. The elements $\operatorname{Ad}(g_1)u$ and $x^\circ+y^\circ$ both lie in the eigenspace of $h^\circ+z_3^\circ$ for $-2$, and each is the nilnegative element of an $\mathfrak{sl}_2$-triple with this neutral element, the second because the triples of $x^\circ$ and of $y^\circ$ commute. Such elements form one orbit of the centralizer of $h^\circ+z_3^\circ$, the open orbit in that eigenspace \cite[Section~0]{EK05}. We can choose $g\in G(\bar F)$ with $\operatorname{Ad}(g)h_u=h^\circ+z_3^\circ$ and $\operatorname{Ad}(g)u=x^\circ+y^\circ$, and then $\operatorname{Ad}(g)e_u$ is the sum of the nilpositive elements of the two triples, by the uniqueness of the third element of a triple.

Let $C_u$ be the centralizer of the triple $(e_u,h_u,u)$ in $G$. It is a group scheme over $F$. Its Lie algebra has dimension $28-28=0$ by \cref{lem:E6grading}(d), so it is finite, and $C_u(\bar F)$ is the component group of the centralizer of $u$, which is $S_3$. The subgroup of order three of $S_3$ is characteristic, so it defines a subgroup scheme $Z_3$ of $C_u$ over $F$. The group $Z^\circ$ centralizes $x^\circ$, $y^\circ$ and their triples and has order three. So conjugation by $g$ maps $Z_3$ to $Z^\circ$.

Let $G_3$ be the centralizer of $Z_3$ in $G$, a subgroup defined over $F$. By \cref{lem:E6grading}(e), conjugation by $g$ maps $G_3$ to $A^\circ H^\circ$. It follows that $G_3$ is connected and semisimple with two simple factors, of types $E_6$ and $A_2$. The Galois group permutes the simple factors and preserves their types, so both are defined over $F$. We call them $A$ and $H$. The triple $(e_u,h_u,u)$ is centralized by $Z_3$, so it lies in $\Lie G_3(F)=\Lie A(F)\oplus\Lie H(F)$, and its components are triples $(e_x,h,x)$ and $(e_y,z_3,y)$ over $F$. This gives (a) and (b).

(c) By (b), $H$ is simply connected of type $A_2$ and $y$ is a regular nilpotent element of $\Lie H(F)$. A regular nilpotent element lies in a unique Borel subalgebra, which is therefore stable under the Galois group. The group $H$ has a Borel subgroup over $F$. The simply connected quasi-split groups of type $A_2$ over $F$ are $\SL_3$ and the groups $\SU_3$ named in the statement.
\end{proof}

From now on $A$, $H$, $x$, $h$, $y$ and $z_3$ are as in the proposition. The elements $h$ and $z_3$ are semisimple with integral eigenvalues, so they are the differentials of cocharacters of $G$ defined over $F$, and the bigrading of $\fg$ by $(h,z_3)$ is defined over $F$. By (b) its dimensions are those of \cref{lem:E6grading}(b). By \cref{lem:E6grading}(c),
\begin{equation}\label{eq:centralizer-H}
\Lie H=\{X\in\fg^{h}_0:[x,X]=0\},\qquad\fg^h_0=\Lie H\oplus[x,\fg^h_2].
\end{equation}
Let $B_H$ be the Borel subgroup of $H$ whose Lie algebra is the sum of the eigenspaces of $z_3$ in $\Lie H$ for the eigenvalues $0$, $2$, $4$. It is defined over $F$. Let $N_H$ be its unipotent radical and $T_H$ the centralizer of $z_3$ in $H$, a maximal torus of $B_H$ defined over $F$. The character $\psi_y$ of $N_H(\A)$, defined as in \cref{ss:fourier} inside $H$, is non-degenerate.

\subsection{The functions on \texorpdfstring{$H$}{H}}\label{ss:functions-on-H}
Let $U=\exp(\fg^h_{\ge2})$. Since $h$ is even, this is the unipotent radical of the parabolic subgroup $Q$ of $G$ with Lie algebra $\fg^h_{\ge0}$, and $H$ lies in the Levi subgroup of $Q$ that centralizes $h$. For $\varphi\in\cE$ let
\begin{equation}\label{eq:D}
D(\varphi)(g)=\mathcal{F}_{h,x}(\varphi)(g)=\int_{[U]}\varphi(ng)\,\psi_x(n)^{-1}\,dn\qquad(g\in H(\A)).
\end{equation}
The group $H$ centralizes $h$ and $x$, so it normalizes $U$ and fixes $\psi_x$, and conjugation by $H(F)$ acts on $[U]$ and preserves its measure. Hence $D(\varphi)$ is a smooth function on $[H]$, and $D(R(g)\varphi)=R(g)D(\varphi)$ for $g\in H(\A)$. We write
\[
\mathcal{D}=\{D(\varphi):\varphi\in\cE\},
\]
a space of smooth functions on $[H]$ stable under right translation by $H(\A)$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:whittaker-D}
There is $\varphi\in\cE$ with
\[
\int_{[N_H]}D(\varphi)(n)\,\psi_y(n)^{-1}\,dn\ne0 .
\]
In particular $\mathcal{D}\ne0$.
\end{proposition}

\begin{proof}
We apply \cref{lem:exchange} once more, with subspaces $\mathfrak{a}$ and $\mathfrak{b}$ in the places of its $\mathfrak{x}$ and $\mathfrak{y}$. Write $\fg_{(i,j)}$ for the spaces of the bigrading by $(h,z_3)$, and $\mathfrak{n}_H=\Lie N_H$, which is the sum of $\Lie H\cap\fg_{(0,2)}$, of dimension $2$, and $\fg_{(0,4)}$. Put
\[
\mathfrak{a}=\fg_{(2,-2)},\qquad\mathfrak{b}=[x,\fg_{(2,2)}]\subset\fg_{(0,2)},\qquad\mathfrak{r}=\bigl(\fg^h_{\ge2}\ominus\fg_{(2,-2)}\bigr)\oplus\mathfrak{n}_H,
\]
and let $\ell$ be the restriction of $\kappa(x+y,\cdot)$ to $\mathfrak{r}$. Both $\mathfrak{a}$ and $\mathfrak{b}$ have dimension $6$, and $\fg_{(0,2)}=(\Lie H\cap\fg_{(0,2)})\oplus\mathfrak{b}$ by \eqref{eq:centralizer-H}. By \cref{lem:E6grading}(b), the bidegrees $(i,j)$ with $i\ge2$ and $i+j<2$ reduce to $(2,-2)$, and those with $i<2$ and $i+j\ge2$ are $(0,2)$ and $(0,4)$. Hence
\[
\mathfrak{r}\oplus\mathfrak{a}=\fg^h_{\ge2}\oplus\mathfrak{n}_H=\Lie(UN_H),\qquad\mathfrak{r}\oplus\mathfrak{b}=\fg^{h+z_3}_{\ge2}.
\]
The form $\kappa(x+y,\cdot)$ vanishes on $\mathfrak{a}$, and on $\mathfrak{b}$ because $\kappa(y,[x,X])=\kappa([y,x],X)=0$. So the two integrals of \cref{lem:exchange} are
\begin{align*}
I_{\mathfrak{a}}(\varphi)(g)&=\int_{[N_H]}\int_{[U]}\varphi(n'ng)\psi_x(n')^{-1}\psi_y(n)^{-1}\,dn'\,dn,\\
I_{\mathfrak{b}}(\varphi)&=\mathcal{F}_{h+z_3,\,x+y}(\varphi)=\mathcal{F}_{h_u,u}(\varphi),
\end{align*}
and the first is the integral of the statement when $g=1$. By \cref{prop:raising}, $I_{\mathfrak{b}}$ is non-zero on $\cE$. It suffices to verify the hypotheses of \cref{lem:exchange}.

The sum $\mathfrak{d}=\mathfrak{r}\oplus\mathfrak{a}\oplus\mathfrak{b}$ is the sum of the $\fg_{(i,j)}$ with $i\ge2$, of $\fg_{(0,2)}$ and of $\fg_{(0,4)}$. It is a subalgebra, and the cocharacter $2h+z_3$ is positive on it, since $j\ge-2$ when $i\ge2$. The bidegrees of $\mathfrak{r}$ are those with $i\ge2$ other than $(2,-2)$, and $(0,2)$, $(0,4)$, the first of these two in the part $\Lie H\cap\fg_{(0,2)}$. A bracket of two elements of $\mathfrak{d}$ of bidegree $(2,-2)$ would need a factor of bidegree $(2,-4)$ or $(2,-6)$, and one of bidegree $(0,2)$ a factor of bidegree $(0,0)$ or $(0,-2)$. Neither exists in $\mathfrak{d}$. Brackets of bidegree $(0,4)$ lie in $\fg_{(0,4)}\subset\mathfrak{r}$. So $[\mathfrak{d},\mathfrak{d}]\subset\mathfrak{r}$, which gives the first two conditions of \eqref{eq:exchange-hyp}. The form $\ell$ is non-zero only on $\fg_{(2,0)}$, through $x$, and on $\Lie H\cap\fg_{(0,2)}$, through $y$. No bracket of two elements of $\mathfrak{d}$ has bidegree $(0,2)$. A bracket of bidegree $(2,0)$ with a factor in $\mathfrak{r}$ is a bracket of $X\in\fg_{(2,-2)}=\mathfrak{a}$ with an element $n$ of $\Lie H\cap\fg_{(0,2)}$, since $\fg_{(2,-2)}$ is not in $\mathfrak{r}$, and then $\kappa(x,[X,n])=\kappa([n,x],X)$ up to sign, which is zero because $H$ centralizes $x$. The brackets $[\mathfrak{a},\mathfrak{a}]$ vanish and $[\mathfrak{b},\mathfrak{b}]\subset\fg_{(0,4)}$, where $\ell$ is zero. This is the third condition. Finally, for $X\in\mathfrak{a}$ and $Y\in\fg_{(0,2)}$ we have $\ell([X,Y])=\kappa([x,X],Y)$. The map $\operatorname{ad}x$ is injective on $\fg_{(2,-2)}$, and $Y$ is orthogonal to its image if and only if $\kappa(X,[x,Y])=0$ for all $X\in\fg_{(2,-2)}$, that is, if and only if $[x,Y]=0$, that is, $Y\in\Lie H$ by \eqref{eq:centralizer-H}. The pairing of $\mathfrak{a}$ with $\fg_{(0,2)}/(\Lie H\cap\fg_{(0,2)})$ is perfect, and so is the pairing with $\mathfrak{b}$.
\end{proof}

\section{The twisted Jacquet module at an unramified place}\label{sec:local}

This section is local. Its theorem shows that a twisted Jacquet module of the unramified components of $\cE$ has a finite filtration by subquotients of unramified principal series of $H$ when $H$ is split, and that it vanishes when $H$ is not split; this vanishing is what decides, in \cref{sec:cuspidal}, between the two possibilities for $H$ left by \cref{prop:forms-over-F}(c). Let $k$ be a non-archimedean local field of characteristic zero and odd residue characteristic, with absolute value $|\cdot|$, a uniformizer $\pi$, and residue field of cardinality $q$. The residue characteristic is odd because two results that we use are proved under this condition: the character expansion of a minimal representation of Gan and Savin \cite[Proposition~3.7]{GS05}, used in \cref{lem:minimal-irreducible}, and the results of M\oe glin and Waldspurger \cite[p.~427]{MW87}, used in the proof of \cref{prop:minimal}(a). We write $G$ for $G(k)$ and similarly for other groups, when no confusion can arise. For a semisimple element $t\in\PGL_3(\C)$ let $J(t)$ be the irreducible unramified representation of $G$ with Satake class $\Ad(t)\varpi_2(q)$, as in \cref{prop:residue}(b); Satake classes are those of \cref{ss:group}, with $k$ for $F_v$.

We consider data over $k$ of the kind produced by \cref{prop:forms-over-F}: commuting connected semisimple $k$-subgroups $A$ and $H$ of $G$ and elements $x,h\in\Lie A(k)$ which are conjugate under $G(\bar k)$ to $A^\circ$, $H^\circ$, $x^\circ$, $h^\circ$, such that $H$ is quasi-split over $k$. As in \cref{ss:functions-on-H}, $U=\exp(\fg^h_{\ge2})$, the parabolic subgroup $Q$ has Lie algebra $\fg^h_{\ge0}$ and Levi subgroup $L_Q$, the centralizer of $h$, and $H\subset L_Q$ fixes the character $\psi_x(\exp X)=\psi(\kappa(x,X))$ of $U$, where $\psi$ is now a non-trivial character of $k$. For a smooth representation $\rho$ of $G$, the \emph{twisted Jacquet module} $\rho_{U,\psi_x}$ is the quotient of $\rho$ by the span of the vectors $\rho(n)v-\psi_x(n)v$ with $n\in U$ and $v$ in the space of $\rho$. It is a smooth representation of $H$, and $\rho\mapsto\rho_{U,\psi_x}$ is an exact functor. We use the same notation for other unipotent groups and characters.

The dual group of $\SL_3$ is $\PGL_3(\C)$. An unramified character $\xi$ of a split maximal torus $T$ of $H\cong\SL_3$ corresponds to the element $\hat s$ of the diagonal torus of $\PGL_3(\C)$ with $\beta^\vee(\hat s)=\xi(\beta^\vee(\pi))$ for the coroots $\beta^\vee$ of $H$, which are the roots of $\PGL_3(\C)$. The \emph{unramified principal series with class} $\hat s$ is the normalized induction of $\xi$ from a Borel subgroup containing $T$.

\begin{theorem}\label{thm:local}
Let $t\in\PGL_3(\C)$ be semisimple.
\begin{enumerate}
\item If $H$ is split over $k$, the representation $J(t)_{U,\psi_x}$ of $H$ has a finite filtration by subrepresentations, each of whose successive quotients is a subquotient of an unramified principal series of $H$ with class $t$ or $t^{-1}$. In particular it has finite length, its space of vectors fixed by a given compact open subgroup of $H$ is finite dimensional, and each of its irreducible subquotients with a non-zero vector fixed by a hyperspecial maximal compact subgroup of $H$, of any of the three conjugacy classes of these, has Satake class $t$ or $t^{-1}$.
\item If $H$ is not split over $k$, then $J(t)_{U,\psi_x}=0$.
\end{enumerate}
\end{theorem}

No condition is put on $t$. In particular the eigenvalues of $t$ need not have equal absolute values. Which of $t$ and $t^{-1}$ occurs on a quotient depends on the order of the two simple roots of the Borel subgroup of $H$ attached to it (\cref{ss:proof-local}); $\Ad(t)$ and $\Ad(t^{-1})$ are conjugate. The proof follows the method of Hundley and Liu for the unramified descent from $\GL_7$ to $G_2$: $J(t)$ occurs as a subquotient of a representation induced from a parabolic subgroup, and the induced representation is filtered by double cosets \cite[Sections~3.2 and~7.5]{HL23}. In their case the double coset that contributes is determined, and the exponents are computed, in \cite[Propositions~7.5.2, 7.5.4 and~7.5.5]{HL23}. Here the inducing representation involves the minimal representation of a group of type $D_4$. What is new is the calculation with the minimal representation: its twisted Jacquet modules (\cref{prop:minimal}), the double cosets that can contribute (\cref{prop:X}) and the exponents on them (\cref{lem:weights}).

For reference, \cref{tab:local} lists the groups of this section and where each is introduced; $T_0$ is the split maximal torus of $G$ of \cref{ss:group}.
\begin{table}[!htbp]
\caption{The groups of \cref{sec:local}}\label{tab:local}
\centering\small\begin{tabular}{@{}lp{0.6\textwidth}l@{}}
\toprule
notation&meaning&introduced in\\
\midrule
$Q=L_QU$&the parabolic subgroup with Lie algebra $\fg^h_{\ge0}$; $L_Q$ is the centralizer of $h$ and $U=\exp(\fg^h_{\ge2})$&above\\
$T_Q$&a split maximal torus of $L_Q$&\cref{ss:filtration}\\
$P'=L'N'$&the standard parabolic subgroup of $G$ of type $D_4\times A_2$&\cref{ss:inducing}\\
$L_1$, $L_2$&the adjoint groups of the factors of $L'$ of types $D_4$ and $A_2$, with Lie algebras $\mathfrak{l}_1$, $\mathfrak{l}_2$&\cref{ss:inducing}\\
$\sigma$, $\sigma''$&the representation \eqref{eq:sigma} of $P'$, and its conjugate on $P''$; in this section only&\cref{ss:inducing}\\
$T_1$, $T_1^d$&the image of $T_0$ in $L_1$, and the subgroup of $T_1$ that fixes a root vector $d$&\cref{ss:minimal}\\
$R_1$, $R_1^{\mathrm{ad}}$&the stabilizers of an isotropic line in the orthogonal group and in $L_1$, with Levi subgroups $M_1$, $M_1^{\mathrm{ad}}$ and radical $N_1$&\cref{sec:minimal-adjoint}\\
$\mathcal{P}$, $P''$&the variety of the conjugates of $P'$, and one of them; $\mathfrak{l}_1''$ and $\mathfrak{l}_2''$ are the ideals of types $D_4$ and $A_2$ of its Levi quotient&\cref{ss:X}\\
$P_\lambda$&the member of $\mathcal{P}$ containing $T_0$ attached to an element $\lambda$ of the orbit $\Lambda$ of $(\varpi_1,\varpi_6)$ under the Weyl group&\cref{ss:X}\\
$B''$&the Borel subgroup $H\cap P''$ of $H$, for $P''$ in the subvariety $X$ of $\mathcal{P}$&\cref{ss:X}\\
$T$&a maximal torus of $H$: $T_0\cap H$ in \cref{ss:X}, a split maximal torus of $B''$ in \cref{ss:exponents}&\cref{ss:X}, \cref{ss:exponents}\\
$T''$, $L''$&a split maximal torus of $P''$ containing $T$ and the torus of $h$, and the Levi subgroup of $P''$ containing it&\cref{ss:exponents}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The inducing data}\label{ss:inducing}
Let $P'=L'N'$ be the standard parabolic subgroup of $G$ whose Levi subgroup $L'\supset T_0$ has the simple roots $\alpha_2,\alpha_3,\alpha_4,\alpha_5$ and $\alpha_7,\alpha_8$. It has type $D_4\times A_2$. The fundamental weights $\varpi_1$ and $\varpi_6$ vanish on the coroots of $L'$, so they are characters of $L'$ and of $P'$, and as cocharacters they are central in $L'$. Let $L_1$ and $L_2$ be the adjoint groups of the two simple factors of $L'$, of types $D_4$ and $A_2$, with the projections $\mathrm{pr}_i\colon P'\to L'\to L_i$. Let $\mathfrak{l}_1$ and $\mathfrak{l}_2$ be their Lie algebras, which are the two simple ideals of $\Lie L'$.

Let $c_1$ and $c_2$ be the cocharacters of the diagonal torus of $M'=\SL_8$ given by
\[
c_1(u_1)=\operatorname{diag}(u_1,u_1,1,1,1,1,u_1^{-1},u_1^{-1}),\qquad c_2(u_2)=\operatorname{diag}(u_2^2,u_2,u_2,1,1,u_2^{-1},u_2^{-1},u_2^{-2}),
\]
the diagonal entries being taken along the chain $\alpha_1,\alpha_3,\alpha_4,\dots,\alpha_8$. For a representative $\operatorname{diag}(t_1,t_2,t_3)$ of $t$, the element $c_1(u_1)c_2(u_2)$ with
\begin{equation}\label{eq:uv}
u_1\,u_2=t_1/t_2,\qquad u_2=t_2/t_3
\end{equation}
has the eigenvalues $t_1/t_3$, $t_1/t_2$, $t_2/t_3$, $1$, $1$ and their inverses. The element $\Ad(t)$ is conjugate to $c_1(u_1)c_2(u_2)$ in $\SL_8(\C)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:torus}
There is an element $w_1$ of the Weyl group of $E_8$ with $w_1c_1=\varpi_1$ and $w_1c_2=\varpi_6$, and for which $\mu=w_1\varpi_2$ has the labels $(-2,1,1,0,1,-3,1,1)$. In terms of the coroots of $L'$,
\[
\mu=2\alpha_2^\vee+2\alpha_3^\vee+3\alpha_4^\vee+2\alpha_5^\vee+\alpha_7^\vee+\alpha_8^\vee .
\]
\end{lemma}

\begin{proof}
In the basis of $\fsl_3$ formed by the root vectors of $e_1-e_3$, $e_1-e_2$, $e_2-e_3$, two diagonal elements and the root vectors of $e_3-e_2$, $e_2-e_1$, $e_3-e_1$, the cocharacters $c_1$ and $c_2$ are the composites of $\Ad$ with the cocharacters $u\mapsto\operatorname{diag}(u,1,1)$ and $u\mapsto\operatorname{diag}(u,1,u^{-1})$ of $\PGL_3$, so that $c_1(u_1)c_2(u_2)=\Ad(\operatorname{diag}(u_1u_2,1,u_2^{-1}))$ in this basis; the target $(\varpi_1,\varpi_6)$ is a basis of the cocharacters of the connected center of $L'$, and the lemma conjugates the torus with cocharacters $c_1$ and $c_2$ to that center, so that its centralizer in $G$ is conjugate to $L'$. Let $w_1$ be the product of $39$ simple reflections written in \cref{ss:comp-torus}. A direct computation with this word gives $w_1c_1=\varpi_1$, $w_1c_2=\varpi_6$ and the labels of $w_1\varpi_2$. The labels of the combination of coroots in the statement are given by the Cartan matrix, and they are the same.
\end{proof}

The labels of $\mu$ at the simple roots $\alpha_2,\alpha_3,\alpha_4,\alpha_5$ of $L_1$ are $(1,1,0,1)$, and at $\alpha_7,\alpha_8$ they are $(1,1)$. In coordinates $e_1,\dots,e_4$ in which the simple roots of $D_4$ are $e_1-e_2$, $e_2-e_3$, $e_3-e_4$, $e_3+e_4$, with $e_2-e_3=\alpha_4$, the restriction of $\mu$ to $L_1$ is $(2,1,1,0)$. The restriction to $L_2$ is the half sum of the positive coroots.

By \cref{lem:torus} the component $\mu_1$ of $\mu$ on $L_1$ is a combination of the coroots of $L_1$ with integral coefficients. Under the identification of \cref{ss:group} these coroots are the roots of $L_1$, and the roots of the adjoint group $L_1$ span the characters of its maximal torus $T_1$, the image of $T_0$, which are the cocharacters of the maximal torus of its dual group $\Spin_8(\C)$. So $\mu_1$ is a cocharacter of that torus, and $\mu_1(q)$ is an element of it. Let $\Omega_{\min}$ be the irreducible unramified representation of $L_1$ whose Satake class is $\mu_1(q)$. It is the minimal representation of $L_1$ (\cref{lem:minimal-irreducible}). Let
\begin{equation}\label{eq:sigma}
\sigma=\chi\otimes\bigl(\Omega_{\min}\circ\mathrm{pr}_1\bigr),\qquad\chi(p)=u_1^{\operatorname{val}\varpi_1(p)}\,u_2^{\operatorname{val}\varpi_6(p)}\quad(p\in P'),
\end{equation}
a representation of $P'$ that is trivial on $N'$, with $u_1$ and $u_2$ as in \eqref{eq:uv}; in this section $\sigma$ is this representation, and not the cuspidal representation of \cref{thm:descent}. Let $I(\sigma)$ be the normalized induced representation of $G$, the space of smooth functions $f$ on $G$ with values in the space of $\sigma$ such that $f(pg)=\delta_{P'}(p)^{1/2}\sigma(p)f(g)$, on which $G$ acts by right translation.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:subquotient}
The representation $J(t)$ is a subquotient of $I(\sigma)$.
\end{lemma}

\begin{proof}
By \cref{lem:torus} the Satake class of $J(t)$ is the orbit under the Weyl group of $s=\varpi_1(u_1)\varpi_6(u_2)\mu(q)$. Let $\xi_s$ be the corresponding character of $T_0$. It is the product of the restriction of $\chi$ and of the character $\xi_\mu$ attached to $\mu(q)$, which factors through the image of $T_0$ in $L_1\times L_2$, because $\mu$ is in the span of the coroots of $L'$. The flag varieties of $L'$ and of $L_1\times L_2$ have the same $k$-points, so composition with $\mathrm{pr}_1\times\mathrm{pr}_2$ identifies the representation of $L_1\times L_2$ induced from $\xi_\mu$ with the representation of $L'$ induced from $\xi_\mu$. The unramified subquotient of the former is $\Omega_{\min}\otimes1$, the trivial representation of $L_2$ having the Satake class given by the half sum of the positive coroots. Inducing in stages, we find that the representation of $G$ induced from $\xi_s$ has a subquotient $I(\sigma)$, which contains the image of its vector fixed by $G(\mathcal{O}_k)$. The irreducible subquotient containing the image of this vector is $J(t)$.
\end{proof}

\subsection{The minimal representation of \texorpdfstring{$D_4$}{D₄}}\label{ss:minimal}
The group $L_1$ is the split adjoint group of type $D_4$, with split maximal torus $T_1$, the image of $T_0$. For the spherical representation of the split simply connected group of type $D_4$ over $k$ whose parameter is the image of $\mu_1(q)$, minimality in terms of the wave front set is due to Savin \cite[Theorem~2.2]{Sav94}, and unitarizability and the character expansion to Gan and Savin \cite[Section~7.5, Theorem~12.3 and Proposition~3.7]{GS05}. For the split orthogonal group there is Savin's model on the cone of isotropic vectors \cite[Theorem~6.5]{Sav94}, with the action of the Levi subgroup given up to a character, which we cite in the form of Gurevich and Kazhdan \cite[Theorem~1.2]{GK25}, with $n=3$ and $\chi_K=1$ in their notation (\cref{prop:cone}). The model describes only the action of the image of the special orthogonal group in $L_1$, and this image does not contain $T_1$. Here we need the realization of $\Omega_{\min}$ for the adjoint group, as a subspace $\Xi$ of a degenerate principal series $I_1$ of $L_1$ (\cref{lem:minimal-image,lem:omega-xi}), and the passage from the orthogonal group to $L_1$, which brings in a character $\eta$ of $T_1$ that the model leaves undetermined (\cref{lem:eta}).

We need the twisted Jacquet modules of $\Omega_{\min}$, and the next proposition gives what we use of them. Part (a) confines the quotients of the filtration of \cref{prop:strata} to the parabolic subgroups in the variety $X$ of \cref{ss:X}, and part (b) gives, at each of these, a line and the character by which a torus acts on it (\cref{ss:proof-local}).

\needspace{4\baselineskip}
\begin{proposition}\label{prop:minimal}
Let $b$ be a cocharacter of $T_1$ whose values on the roots of $L_1$ are even, let $V_b=\exp\bigl((\mathfrak{l}_1)^b_{\ge2}\bigr)$, and let $d\in(\mathfrak{l}_1)^b_{-2}$. The character $\psi_d$ of $V_b$ is formed with the restriction of $\kappa$ to $\mathfrak{l}_1$.
\begin{enumerate}
\item If $(\Omega_{\min})_{V_b,\psi_d}\ne0$, then $d=0$ or $d$ belongs to the minimal non-zero nilpotent orbit of $\mathfrak{l}_1(\bar k)$.
\item Suppose that $d$ is a non-zero vector in the root space of a root $-\gamma$ of $T_1$. Let $\mathfrak{w}$ be the sum of the root spaces of the roots $\beta$ of $L_1$ with $\langle\beta,\gamma^\vee\rangle=1$, and $\mathfrak{w}_+$ the sum of those among them with $\langle\beta,b\rangle>0$. With the root space of $\gamma$, $\mathfrak{w}$ spans a Heisenberg algebra, of which it is the symplectic space for the form $\kappa(d,[\cdot,\cdot])$, and $\mathfrak{w}_+$ is a Lagrangian subspace. Then $(\Omega_{\min})_{V_b,\psi_d}$ has dimension at most one, and the subgroup $T_1^d$ of the elements $z\in T_1$ that fix $d$ acts on it by the character $z\mapsto|\det(\operatorname{Ad}(z)|\mathfrak{w}_+)|^{1/2}$.
\end{enumerate}
\end{proposition}

\cref{prop:minimal} is proved in \cref{sec:minimal-adjoint}. Part~(a) rests on the character of $\Omega_{\min}$ as a distribution, near the identity. Part~(b) rests on the model on the cone (\cref{prop:cone}), which gives the action of $T_1$ up to a character $\eta$ of finite order; a character of finite order with positive values is trivial, and on $T_1^d$ the values of $\eta$ are seen to be positive (\cref{lem:eta}).

\subsection{The variety of parabolic subgroups}\label{ss:X}
In this subsection all varieties are over $\bar k$ and we identify them with their sets of $\bar k$-points. By assumption we can, and do, conjugate the data so that $A=A^\circ$, $H=H^\circ$, $h=h^\circ$ and $x$ is a subregular nilpotent element of $\Lie A$ with neutral element $h$. The statements and proofs of this subsection use only $A$, $H$ and $x$, and in the proof of \cref{prop:X} we replace $x$ by a conjugate under $A$, of which $h$ need not be the neutral element. Let $T=T^\circ$ be the maximal torus $T_0\cap H$ of $H$. The centralizer of $T$ in $G$ is $A\,T$, and $T_0=(T_0\cap A)\,T$.

Let $\mathcal{P}$ be the variety of the parabolic subgroups of $G$ conjugate to $P'$. It is projective of dimension $105$, the dimension of $N'$. For $P''\in\mathcal{P}$ the quotient of $\Lie P''$ by its nilpotent radical is isomorphic to $\Lie L'$, canonically up to inner automorphisms, so its ideals $\mathfrak{l}_1''$ and $\mathfrak{l}_2''$ of types $D_4$ and $A_2$ and its center are defined. Let $X\subset\mathcal{P}$ be the set of $P''$ such that $x\in\Lie P''$ and the image of $x$ in the quotient lies in $\mathfrak{l}''_1$ and is zero or in the minimal nilpotent orbit. It is closed in $\mathcal{P}$, and it is stable under $H$, which centralizes $x$. The three conditions come from \cref{ss:filtration}: for a member $P''$ of $\mathcal{P}$ with $h\in\Lie P''$, they are those under which the representation $\sigma$ of \eqref{eq:sigma}, carried to $P''$ by conjugation, can have non-zero coinvariants for the character of $U\cap P''$ given by $x$. This is shown in the proof of \cref{prop:strata}.

The parabolic subgroups in $\mathcal{P}$ that contain $T_0$ are indexed by the orbit $\Lambda$ of the pair $(\varpi_1,\varpi_6)$ under the Weyl group. For $\lambda=(\lambda_1,\lambda_6)$ in $\Lambda$ and a root $\beta$ we write $\langle\beta,\lambda\rangle$ for the pair $(\langle\beta,\lambda_1\rangle,\langle\beta,\lambda_6\rangle)$. For $\lambda=(\varpi_1,\varpi_6)$ its entries are the coefficients of $\alpha_1$ and $\alpha_6$ in $\beta$. So for every $\lambda$ the two entries are both non-negative or both non-positive, and we write $\langle\beta,\lambda\rangle\ge0$ in the first case. The subgroup $P_\lambda$ is the one for which $\Lie P_\lambda$ is the sum of $\Lie T_0$ and of the root spaces of the roots $\beta$ with $\langle\beta,\lambda\rangle\ge0$; for $\lambda=(\varpi_1,\varpi_6)$ it is $P'$. The roots with $\langle\beta,\lambda\rangle=(0,0)$ form a system $\Phi_\lambda$ of type $D_4+A_2$. We call $\lambda$ \emph{dominant} for $A$, or for $H$, if $\langle\beta,\lambda\rangle\ge0$ at the positive roots of that group.

The points of $X$ fixed by $T$ are conjugate under $A$ to subgroups $P_\lambda$. The proof of \cref{prop:X} uses the following count of the roots of $A$ in $\Phi_\lambda$, a bound from below that is attained, and, for the $\lambda$ with the fewest such roots, the position of the roots of $H$. The bound from below is wanted because the dimension of the orbit of $x$ bounds the number of these roots from above: the two bounds together show that the image of $x$ in the Levi quotient of $\Lie P_\lambda$ is not zero, and that the number is three.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:flags}
Let $\lambda\in\Lambda$.
\begin{enumerate}
\item At least three positive roots of $A$ belong to $\Phi_\lambda$.
\item Suppose that exactly three positive roots of $A$ belong to $\Phi_\lambda$, and that all three lie in the component of type $D_4$ of $\Phi_\lambda$. Then $\lambda$ is conjugate, under the product of the Weyl groups of $A$ and of $H$, to one of the two elements $(\lambda_1,\lambda_6)$ with $\lambda_6=\varpi_1+\varpi_2+\varpi_6-3\varpi_7+\varpi_8$ and with $\lambda_1$ in the first column of the following table, which also gives the positive roots of $A$ in $\Phi_\lambda$ and the pairs $\langle\beta,\lambda\rangle$ at the positive roots $\beta$ of $H$. These two elements are dominant for $A$ and for $H$, and no root of $H$ belongs to $\Phi_\lambda$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$\lambda_1$&positive roots of $A$ in $\Phi_\lambda$&$\langle\alpha_8,\lambda\rangle$&$\langle\tilde\alpha-\alpha_8,\lambda\rangle$&$\langle\tilde\alpha,\lambda\rangle$\\
\midrule
$\varpi_3-\varpi_7$&$\alpha_4$, $\alpha_5$, $\alpha_4+\alpha_5$&$(0,1)$&$(1,1)$&$(1,2)$\\
$\varpi_5-2\varpi_7+\varpi_8$&$\alpha_3$, $\alpha_4$, $\alpha_3+\alpha_4$&$(1,1)$&$(0,1)$&$(1,2)$\\
\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
\end{lemma}

In this lemma only the statement in (b) that there are no other classes rests on the computation of \cref{ss:comp-flags}.

\begin{proof}
Each class of $\Lambda$ under the product of the Weyl groups of $A$ and of $H$ contains exactly one element that is dominant for $A$ and for $H$, and the number of positive roots of $A$ in each component of $\Phi_\lambda$ is the same for all elements of a class.

For (a) we may take $\lambda$ dominant for $A$. Put $z=\lambda_1+\lambda_6$. The two entries of $\langle\beta,\lambda\rangle$ never have opposite signs, so $\Phi_\lambda$ is the set of the roots orthogonal to $z$, for the form of \cref{ss:group}. Let $\rho_A$ be the half sum of the positive roots of $A$. The Cartan matrices give $(z,z)=(\varpi_1+\varpi_6,\varpi_1+\varpi_6)=28$ and the coefficients $(8,11,15,21,15,8)$ of $\rho_A$ in the simple roots $\alpha_1,\dots,\alpha_6$ of $A$, so $(\rho_A,\rho_A)=78$, the sum of the coefficients, and $(\rho_A,z)$ is the sum of the coefficients multiplied by the labels of $z$ at these six roots, which are non-negative integers. Suppose that fewer than three positive roots of $A$ are orthogonal to $z$. Then at most two of the six labels vanish, and not at two adjacent simple roots, whose sum would be a third root orthogonal to $z$. The coefficients of $\rho_A$ at the simple roots where the label vanishes add up to at most $30$: at most $21+8$ if $\alpha_4$ is one of them, and at most $15+15$ otherwise. The other labels are at least $1$, so $(\rho_A,z)\ge78-30=48$, whereas the Cauchy--Schwarz inequality gives $(\rho_A,z)^2\le78\cdot28<48^2$. This proves (a).

By the enumeration of $\Lambda$ by computer described in \cref{ss:comp-flags}, two classes have exactly three positive roots of $A$ in $\Phi_\lambda$ with all three in the component of type $D_4$. Their dominant elements are the two elements of the table, with the roots and the pairs given there, as is shown in \cref{ss:comp-flags}, where the two elements are written as conjugates of $(\varpi_1,\varpi_6)$. This is (b).
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:X}
The variety $X$ is a finite disjoint union of orbits of $H$, and for every $P''\in X$ the following holds.
\begin{enumerate}
\item The group $B''=H\cap P''$ is a Borel subgroup of $H$, and the orbit of $P''$ is isomorphic to $H/B''$.
\item The image of $x$ in $\mathfrak{l}''_1$ is not zero.
\item Let $\varpi_1''$ and $\varpi_6''$ be the characters of $P''$ that correspond to the characters $\varpi_1$ and $\varpi_6$ of $P'$ under conjugation. The simple coroots $\beta_1^\vee$, $\beta_2^\vee$ of $B''$ can be ordered so that the pair $\bigl(\langle\varpi''_1,\beta_j^\vee\rangle,\langle\varpi''_6,\beta_j^\vee\rangle\bigr)$ is $(1,1)$ for $j=1$ and $(0,1)$ for $j=2$.
\item If $T\subset P''$, there are $a\in A$ and an element $\lambda\in\Lambda$ satisfying the hypothesis of \cref{lem:flags}(b) with $aP''a^{-1}=P_\lambda$, such that the image of $\operatorname{Ad}(a)x$ in the Levi quotient of $\Lie P_\lambda$ is a root vector of one of the three positive roots of $A$ in $\Phi_\lambda$.
\end{enumerate}
\end{proposition}

The number of orbits is not determined here, and it is not needed: \cref{prop:strata} uses only that it is finite.

\begin{proof}
\emph{The dimension of $X$ is at most $3$.} Let $\mathcal{B}_x$ be the Springer fiber of $x$, the variety of Borel subgroups of $G$ whose Lie algebra contains $x$. By Steinberg's formula \cite[Theorem~4.6]{Ste76}, the variety of Borel subgroups whose Lie algebra contains a nilpotent element has dimension half the codimension of its orbit in the nilpotent cone. The orbit of $x$ has dimension $214$ by \cref{lem:E6grading}(c), so $\dim\mathcal{B}_x=\tfrac12(240-214)=13$. Let $P''\in X$ and let $d$ be the image of $x$ in $\mathfrak{l}_1''$. The Borel subgroups $B\subset P''$ with $x\in\Lie B$ correspond to the Borel subgroups of the Levi quotient whose Lie algebra contains $d$. These form the product of the flag variety of $L_2$, of dimension $3$, and of the variety $\mathcal{B}^1_d$ of Borel subgroups of $L_1$ containing $d$ in their Lie algebra. Since $d$ is $0$ or lies in the minimal orbit, of dimension $10$, and the nilpotent cone of $\Lie L_1$ has dimension $24$, the same formula gives $\dim\mathcal{B}^1_d\ge\tfrac12(24-10)=7$. The pairs $(P'',B)$ with $P''\in X$, $B\subset P''$ and $x\in\Lie B$ form a variety of dimension at least $\dim X+10$, and it embeds in $\mathcal{B}_x$. So $\dim X\le3$.

\emph{Points fixed by $T$.} Let $P''\in X$ be fixed by $T$, that is, $T\subset P''$. A maximal torus of $P''$ containing $T$ lies in the centralizer $A\,T$ of $T$, so it is conjugate to $T_0$ by an element $a\in A$. Replacing $P''$ and $x$ by their conjugates under $a$, which does not change $H\cap P''$ and leaves $x$ subregular in $\Lie A$, we have $P''=P_\lambda$ with $\lambda\in\Lambda$. Until the end of the proof for the points fixed by $T$, $x$ is this conjugate $\operatorname{Ad}(a)x$ of the $x$ of the statement. Let $n$ be the number of positive roots of $A$ in $\Phi_\lambda$. The group $A\cap P_\lambda$ is a parabolic subgroup of $A$ with a Levi subgroup $L_A$ whose roots are the roots of $A$ in $\Phi_\lambda$, and with a unipotent radical of dimension $36-n$. The image $\bar x$ of $x$ in $\Lie L_A$ is its image in the Levi quotient of $\Lie P_\lambda$. The orbit of $x$ under $A$ has dimension $70$, and it is contained in the image of a bundle over $A/(A\cap P_\lambda)$ whose fiber is the sum of the orbit of $\bar x$ under $L_A$ and of the radical. Hence
\begin{equation}\label{eq:dimension-bound}
70\le2(36-n)+\dim(L_A\cdot\bar x).
\end{equation}
If $\bar x=0$ this gives $n\le1$, contrary to \cref{lem:flags}(a). Hence $\bar x\ne0$.

Since $\bar x$ lies in the minimal orbit of $\mathfrak{l}''_1$, the square of $\operatorname{ad}\bar x$ maps $\mathfrak{l}''_1$ to the line of $\bar x$, and the same holds on the derived algebra $\mathfrak{s}$ of $\Lie L_A$, to which $\bar x$ belongs. Take an $\mathfrak{sl}_2$-triple in $\mathfrak{s}$ with nilpositive element $\bar x$. The rank of the square of $\operatorname{ad}\bar x$ on $\mathfrak{s}$ is the sum of $m-1$ over the irreducible summands of dimension $m+1\ge3$, so the triple itself is the only summand of dimension at least $3$. The eigenvalue $2$ of the neutral element has multiplicity one, and in a Cartan subalgebra containing the neutral element $\bar x$ is a root vector. So $\bar x$ is conjugate under $L_A$ to a root vector of a positive root. The group $L_A$ lies in $A\cap P_\lambda$, so replacing $a$ by its product with an element of $L_A$ changes neither $P_\lambda$ nor the properties of $a$ used so far, and we may assume that $\bar x$ is itself a root vector, for a positive root $\gamma$ in an irreducible component $R$ of the root system of $L_A$.

The orbit of $\bar x$ is the minimal orbit of that component, of dimension $2g-2$, where $g$ is the Coxeter number of $R$. By \eqref{eq:dimension-bound},
\[
70\le2(36-n)+2g-2,\qquad\text{that is,}\qquad g\ge n .
\]
The number of positive roots of $R$ is at most $n$, and it is $rg/2$ for the rank $r$ of $R$. This gives $r\le2$, and $R$ is of type $A_1$ with $n\le2$, or of type $A_2$ with $n=3$. By \cref{lem:flags}(a) the second case holds, and the three positive roots of $R$ are all the positive roots of $A$ in $\Phi_\lambda$. They lie in the component of type $D_4$, because $\bar x\in\mathfrak{l}''_1$ is a root vector of one of them. This proves (d).

By \cref{lem:flags}(b), after conjugation by representatives of the two Weyl groups in $A$ and in the normalizer of $T$ in $H$, the element $\lambda$ is one of the two elements of the table in that lemma, and no root of $H$ lies in $\Phi_\lambda$. So $H\cap P_\lambda$ is the Borel subgroup $B''$ of $H$ containing $T$ with the simple roots $\alpha_8$ and $\tilde\alpha-\alpha_8$. Order them as $\beta_1$, $\beta_2$ so that $\langle\beta_1,\lambda\rangle=(1,1)$ and $\langle\beta_2,\lambda\rangle=(0,1)$. For $\lambda=(w\varpi_1,w\varpi_6)$ the characters $\varpi''_1$ and $\varpi''_6$ of $P_\lambda$ restrict to $T_0$ as $w\varpi_1$ and $w\varpi_6$, and the roots of $H$ are roots of $G$ with the same coroots. Under the identification of weights and coweights, these pairs are the values of the two characters on the simple coroots of $B''$. Conjugation by an element of $A$ does not change $H$, and conjugation by an element of $H$ carries $B''$ and its simple coroots along. This proves (a), (b) and (c) for the points fixed by $T$.

\emph{Conclusion.} Let $X_1$ be an irreducible component of $X$. It is stable under the connected group $H$, and it is projective, so it contains a point $P''$ fixed by $T$. The orbit of $P''$ under $H$ is isomorphic to $H/B''$, which is projective of dimension $3$. Since $\dim X_1\le3$, the orbit is $X_1$. So the components of $X$ are orbits of $H$, they are disjoint, and (a), (b) and (c) hold at all points because they are invariant under $H$.
\end{proof}

\subsection{The filtration by double cosets}\label{ss:filtration}
We return to $k$-points. Let $\mathcal{P}^h$ be the set of $P''\in\mathcal{P}(k)$ with $h\in\Lie P''$.

For $P''\in X(k)\cap\mathcal{P}^h$ let $B''=H\cap P''$, let $\mathfrak{n}''$ be the nilpotent radical of $\mathfrak{p}''=\Lie P''$, let $\sigma''$ be the representation of $P''$ obtained from $\sigma$ by conjugation, let $V''$ be the image of $U\cap P''$ in $P''/N''$, and $d$ the image of $x$. We define a space $\mathcal{L}_{P''}$ and an action $\varsigma$ of $B''(k)$ on it by
\begin{equation}\label{eq:stalk}
\mathcal{L}_{P''}=(\sigma'')_{V'',\psi_d},\qquad\varsigma(b)=\delta_{P''}(b)^{1/2}\,\bigl|\det\bigl(\operatorname{Ad}(b)\big|\,\Lie U/(\Lie U\cap\mathfrak{p}'')\bigr)\bigr|\,\sigma''(b).
\end{equation}
The determinant is the modulus of a substitution in an integral over $(U\cap P'')\backslash U$, at the end of the proof of \cref{prop:strata}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:strata}
The representation $I(\sigma)_{U,\psi_x}$ of $H$ has a finite filtration whose successive quotients are the following. For each orbit $\mathcal{O}$ of $H(k)$ in $X(k)\cap\mathcal{P}^h$, with a point $P''\in\mathcal{O}$ and $B''=H\cap P''$, there is one quotient, the space of locally constant functions $F$ on $H$ with values in the space $\mathcal{L}_{P''}$ such that $F(bg)=\varsigma(b)F(g)$ for $b\in B''(k)$. If $X(k)\cap\mathcal{P}^h$ is empty, then $I(\sigma)_{U,\psi_x}=0$.
\end{proposition}

\begin{proof}
Let $T_Q$ be a split maximal torus of $L_Q$. Its Lie algebra contains $h$. Replacing $P'$ and $\sigma$ by their conjugates under an element of $G(k)$, which does not change $I(\sigma)$ up to isomorphism, we may assume that $T_Q\subset P'$. The group $G$ is split, so $P'(k)\backslash G(k)/Q(k)$ is finite, and each double coset has a representative $w$ in the normalizer of $T_Q$. The subsets of $G$ that are unions of double cosets and open give a filtration of $I(\sigma)$ by $Q$-stable subspaces, whose quotients are the spaces $I_w$ of functions on $P'wQ$ with the equivariance of $I(\sigma)$ and with compact support modulo $P'$ \cite[1.8 and~1.16]{BZ76}; compare \cite[Section~3.2]{HL23}. The functor of twisted Jacquet modules is exact, so it suffices to treat each $I_w$.

Fix $w$ and let $P^w=w^{-1}P'w$. It contains the torus of $h$, by which we mean the image of the cocharacter of $G$ over $k$ with differential $h$, so $Q\cap P^w=(L_Q\cap P^w)(U\cap P^w)$, and $g=pwmn\mapsto m^{-1}P^wm$ maps $P'wQ$ onto the orbit $\mathcal{Y}_w$ of $P^w$ under $L_Q$ in $\mathcal{P}^h$, which is the set of $k$-points of a flag variety of $L_Q$. The sets $\mathcal{Y}_w$ exhaust $\mathcal{P}^h$: for $P''\in\mathcal{P}^h$ the group $P''\cap L_Q$ is a parabolic subgroup of $L_Q$ over $k$, so it contains a conjugate of $T_Q$ under $L_Q(k)$, and a member of $\mathcal{P}(k)$ that contains $T_Q$ is $v^{-1}P'v$ for some $v$ in the normalizer of $T_Q$. Writing $v=pw\ell$, with $w$ the representative of the double coset of $v$, $p\in P'(k)$ and $\ell\in L_Q(k)$, gives $v^{-1}P'v=\ell^{-1}P^w\ell$. The space $I_w$ is a module over the algebra of locally constant functions on the compact space $\mathcal{Y}_w$, and $U$ acts linearly over this algebra, because it preserves the fibers. Hence $I_w$ is the space of sections of a sheaf on $\mathcal{Y}_w$, and so is $(I_w)_{U,\psi_x}$, whose stalk at a point is the twisted Jacquet module of the stalk of $I_w$, by the theory of sheaves on totally disconnected spaces of Bernstein and Zelevinsky \cite[1.14 and~2.36]{BZ76}. The group $H\subset L_Q$ acts on $\mathcal{Y}_w$ and on these sheaves.

Let $P''=g_0^{-1}P'g_0\in\mathcal{Y}_w$. The stalk of $I_w$ at $P''$ is the space of the functions $\phi(n)=f(g_0n)$ on $U$. They satisfy $\phi(rn)=\sigma''(r)\phi(n)$ for $r\in U\cap P''$, where $\sigma''(p)=\sigma(g_0pg_0^{-1})$, and have compact support modulo $U\cap P''$. The map
\[
\phi\mapsto\int_{(U\cap P'')\backslash U}\psi_x(n)^{-1}\phi(n)\,dn,
\]
with values in the coinvariants of $U\cap P''$ in $\sigma''$ for the character $\psi_x$, identifies the twisted Jacquet module of the stalk with these coinvariants: after twisting by $\psi_x^{-1}$, this is Shapiro's lemma in degree zero for the representation of $U$ compactly induced from $U\cap P''$, both groups being unipotent and so unimodular. The group $U\cap N''$ acts trivially in $\sigma''$. The coinvariants vanish unless $\psi_x$ is trivial on $U\cap N''$, that is, unless $x$ is orthogonal to $\mathfrak{n}''\cap\fg^h_{\ge2}$. Since $\mathfrak{n}''$ is graded by $h$ and $x$ has degree $-2$, this means that $x$ is orthogonal to $\mathfrak{n}''$, that is, $x\in\mathfrak{p}''$. The coinvariants are then $(\sigma'')_{V'',\psi_d}$. The image of $h$ in the Levi quotient defines an even grading of it, $V''$ is the exponential of the part of degree at least $2$, and $d$ has degree $-2$. By \eqref{eq:sigma}, $\sigma''$ is the tensor product of a character, of a copy of $\Omega_{\min}$ on the factor of type $D_4$ and of the trivial representation of the factor of type $A_2$. The coinvariants vanish unless the component of $d$ in $\mathfrak{l}''_2$ is zero, its component in the center being zero because $d$ is nilpotent, and unless its component in $\mathfrak{l}''_1$ is zero or minimal, by \cref{prop:minimal}(a). The stalks vanish outside $X(k)$, and if $X(k)\cap\mathcal{P}^h$ is empty then $I(\sigma)_{U,\psi_x}=0$.

The closed subset $X(k)\cap\mathcal{Y}_w$ of $\mathcal{Y}_w$ is stable under $H(k)$. By \cref{prop:X} it is the set of $k$-points of finitely many varieties, each an orbit of $H$ over $\bar k$ of the form $H/B''$. If such an orbit has a $k$-point $P''$, then $B''=H\cap P''$ is a Borel subgroup of $H$ defined over $k$, the orbit is defined over $k$, and its $k$-points form the single orbit $H(k)/B''(k)$, which is compact. So $X(k)\cap\mathcal{Y}_w$ is a finite disjoint union of compact open orbits of $H(k)$, and the sections of the sheaf on it are the sum over these orbits of the spaces of functions $F$ on $H(k)$ with values in the stalk at $P''$ and with $F(bg)=\varsigma(b)F(g)$, where $\varsigma$ is the action of $B''(k)$ on the stalk \cite[2.23]{BZ76}. For $b\in B''(k)$ and $\phi$ as above, $(b\phi)(n)=f(g_0nb)=\delta_{P''}(b)^{1/2}\sigma''(b)\phi(b^{-1}nb)$. Since $b$ fixes $\psi_x$, the substitution $n\mapsto bnb^{-1}$ in the integral gives \eqref{eq:stalk}, the determinant being the modulus of this substitution.
\end{proof}

\subsection{The exponents}\label{ss:exponents}
Let $H$ be split over $k$, let $P''\in X(k)\cap\mathcal{P}^h$ and $B''=H\cap P''$, and let $T$ be a maximal torus of $B''$ that is split over $k$. Since $T$ and the torus of $h$ commute and are split, they lie in a split maximal torus $T''$ of $P''$, and we identify the Levi quotient of $P''$ with the Levi subgroup $L''\supset T''$. The image $d$ of $x$ lies in $\mathfrak{l}''_1$, it is fixed by $T$, and it is non-zero by \cref{prop:X}(b).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rootvector}
The torus $T''$ can be chosen so that $d$ is a root vector for $T''$.
\end{lemma}

\begin{proof}
Over $\bar k$ we may conjugate the data as in \cref{ss:X}, and then by an element of $H$, which fixes $A$, $x$ and $h$, so that $T$ becomes the torus $T_0\cap H$ of that subsection. The centralizer of $T$ in $G$ is then $A\,T$, so the roots of $G$ that vanish on $T$ are the roots of $A$. With $a$ and $\lambda$ as in \cref{prop:X}(d), the centralizer of $T$ in the Levi subgroup of $P_\lambda$ containing $T_0$ is therefore connected and reductive, with the roots of $A$ in $\Phi_\lambda$ as its roots: the three positive roots of \cref{lem:flags}(b) and their negatives, which form a system of type $A_2$. Its Lie algebra contains the image of $\operatorname{Ad}(a)x$, a root vector of one of them. Since $a$ commutes with $T$, conjugation by $a^{-1}$ carries $P_\lambda$ to $P''$, this centralizer to the centralizer of $T$ in the Levi quotient of $P''$, which is identified with $L''$ compatibly with $T$, and the image of $\operatorname{Ad}(a)x$ to $d$. The centralizer of $T$ in $L''$ is defined over $k$ and contains the split maximal torus $T''$, so it is split. Hence the centralizer of $T$ in $L''$ is generated by $T''$ and a split group of type $A_2$, whose Lie algebra $\mathfrak{s}\cong\mathfrak{sl}_3$ contains $d$, the nilpotent elements of the Lie algebra of the centralizer lying in $\mathfrak{s}$, and $d$ is conjugate over $\bar k$ to a root vector of $\mathfrak{s}$. It follows that $d$ acts on the three-dimensional representation of $\mathfrak{s}$ with rank one and square zero. This representation is graded by $h$, up to a shift, and $d$ is homogeneous of degree $-2$. The image and the kernel of $d$ are graded subspaces, and there is a basis of homogeneous vectors $v_1,v_2,v_3$ with $dv_1=v_2$ and $dv_2=dv_3=0$. The torus of $\mathfrak{s}$ that is diagonal in this basis commutes with $h$ and with $T$, and $d$ is a root vector for it.
\end{proof}

We fix $T''$ in this way, let $-\gamma$ be the root of $d$, and define $\mathfrak{w}_+$ as in \cref{prop:minimal}(b), for the grading $b$ of $\mathfrak{l}''_1$ given by $h$. For a representation $\mathsf{E}$ of $T$ we write $\mathrm{wt}(\mathsf{E})\in X^*(T)$ for the character by which $T$ acts on the highest exterior power of $\mathsf{E}$, in additive notation. Let $\mathfrak{u}=\Lie U$ and let $\mathfrak{n}_{B''}$ be the nilpotent radical of $\Lie B''$. In \eqref{eq:stalk} the torus $T$ acts through three determinants: that on $\mathfrak{n}''$ to the power $\tfrac12$, from $\delta_{P''}^{1/2}$, that on $\mathfrak{u}/(\mathfrak{u}\cap\mathfrak{p}'')$, and that on $\mathfrak{w}_+$ to the power $\tfrac12$, from $\Omega_{\min}$ by \cref{prop:minimal}(b). The next lemma says that they combine to $\delta_{B''}^{1/2}$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:weights}
We have
\[
\mathrm{wt}(\mathfrak{n}'')+2\,\mathrm{wt}\bigl(\mathfrak{u}/(\mathfrak{u}\cap\mathfrak{p}'')\bigr)+\mathrm{wt}(\mathfrak{w}_+)=\mathrm{wt}(\mathfrak{n}_{B''}).
\]
\end{lemma}

\begin{proof}
For a representation $\mathsf{E}$ of $T$ graded by integers we write $\mathsf{E}_{i}$ for the part of degree $i$ and $\mathsf{E}_{<0}$, $\mathsf{E}_{\le0}$, $\mathsf{E}_{\ge0}$ for the sums of parts. The spaces $\mathfrak{n}''$, $\fg$ and $\mathfrak{l}''_1$ are graded by $h$. As a $T$-module, $\mathfrak{u}/(\mathfrak{u}\cap\mathfrak{p}'')$ is the part of positive degree of $\fg/\mathfrak{p}''$, which is dual to $\mathfrak{n}''_{<0}$. So the left side of the identity is
\begin{equation}\label{eq:lhs}
\mathrm{wt}(\mathfrak{n}''_{\ge0})-\mathrm{wt}(\mathfrak{n}''_{<0})+\mathrm{wt}(\mathfrak{w}_+).
\end{equation}

We compute \eqref{eq:lhs} on a tangent space. The pairs formed by a member of $\mathcal{P}$ and a suitable element of its Lie algebra make up a variety that maps to $\fg$; its tangent space at $(P'',x)$ is symmetric, in a sense defined below, and so is the tangent space of the orbit of $x$, and in degrees at most $0$ what is left over is the tangent space of $H/B''$. Let $\mathcal{Z}$ be the variety, over $\bar k$, of pairs $(P_1,v)$ with $P_1\in\mathcal{P}$ and $v\in\Lie P_1$ whose image in the Levi quotient lies in the minimal non-zero orbit of the ideal of type $D_4$. It is a bundle over $\mathcal{P}$, and its fiber is a bundle over the minimal orbit with fiber the nilpotent radical. It is smooth of dimension $105+10+105=220$, which is $6$ more than the dimension $214$ of the orbit of $x$ in $\fg$ (\cref{lem:E6grading}(c)); the difference is twice the dimension of $H/B''$. The group $G$ acts on it, and $(P_1,v)\mapsto v$ is an equivariant map $\varrho\colon\mathcal{Z}\to\fg$. The torus $T\times\mathbb{G}_m$ acts on $\mathcal{Z}$ and on $\fg$, the first factor by conjugation and $c\in\mathbb{G}_m$ by $(P_1,v)\mapsto(h(c)P_1h(c)^{-1},c^2\operatorname{Ad}(h(c))v)$. It fixes the point $(P'',x)$ of $\mathcal{Z}$ and the point $x$ of $\fg$. Let $\mathsf{Y}$ be the tangent space of $\mathcal{Z}$ at $(P'',x)$, a representation of $T$ graded by the weights of $\mathbb{G}_m$. All its degrees are even. In the Grothendieck group of graded representations of $T$,
\begin{equation}\label{eq:tangent}
\mathsf{Y}=\fg/\mathfrak{p}''+\mathfrak{n}''[2]+[\mathfrak{l}''_1,d][2],
\end{equation}
where $[2]$ raises the degrees by $2$. The first term is the tangent space of $\mathcal{P}$, the second is the tangent space of the fiber of the fiber, and the third is the tangent space of the minimal orbit at $d$.

We say that a graded representation $\mathsf{E}$ of $T$ is \emph{symmetric} if $\mathsf{E}_{2-i}$ is dual to $\mathsf{E}_i$ for all $i$. The sum of the first two terms of \eqref{eq:tangent} is symmetric, because $\fg/\mathfrak{p}''$ is dual to $\mathfrak{n}''$ by $\kappa$. The third term is symmetric: the form $([Y,d],[Y',d])\mapsto\kappa(d,[Y,Y'])$ on $[\mathfrak{l}''_1,d]$ is non-degenerate and invariant under $T$, and it pairs the degrees $i$ and $i'$ only if $i+i'=2$ after the shift, because $d$ has degree $-2$. In the same way the tangent space $[\fg,x][2]$ of the orbit of $x$ in $\fg$, of dimension $214$, is symmetric. The differential of $\varrho$ maps $\mathsf{Y}$ to $\fg[2]$, and its image contains $[\fg,x][2]$, since $\varrho$ is equivariant under $G$; this is all that we use of the image of $\varrho$. Choose a subspace $\mathsf{Y}'$ of $\mathsf{Y}$, stable under $T\times\mathbb{G}_m$, which the differential maps isomorphically onto $[\fg,x][2]$. Then $\mathsf{Y}/\mathsf{Y}'$ is symmetric of dimension $6$, and since its degrees are even, its part of degree at most $0$ has dimension $3$. The orbit of $(P'',x)$ under $H$ is $H/B''$, with $x$ fixed. Its tangent space $\Lie H/\Lie B''$ lies in the kernel of the differential, so it embeds in $\mathsf{Y}/\mathsf{Y}'$, and it has degree $0$ and dimension $3$. Hence $(\mathsf{Y}/\mathsf{Y}')_{\le0}=\Lie H/\Lie B''$. Each graded part of $[\fg,x]$ is a representation of the semisimple group $H$, so its weight is zero. Therefore
\[
\mathrm{wt}(\mathsf{Y}_{\le0})=\mathrm{wt}(\Lie H/\Lie B'')=-\mathrm{wt}(\mathfrak{n}_{B''}).
\]

We compute the left side from \eqref{eq:tangent}. The first term contributes $\mathrm{wt}((\fg/\mathfrak{p}'')_{\le0})=-\mathrm{wt}(\mathfrak{n}''_{\ge0})$. The second contributes $\mathrm{wt}(\mathfrak{n}''_{\le-2})=\mathrm{wt}(\mathfrak{n}''_{<0})$. The space $[\mathfrak{l}''_1,d]$ is the sum of the line of $d$, of the line of the coroot $\gamma^\vee$ and of the root spaces of the roots $\delta$ of $\mathfrak{l}''_1$ with $\langle\delta,\gamma^\vee\rangle=-1$. The two lines have weight zero for $T$. The roots $\delta$ of negative degree among these are the negatives of the roots of $\mathfrak{w}_+$, because $\delta=-\beta'$ with $\langle\beta',\gamma^\vee\rangle=1$. The third term contributes $-\mathrm{wt}(\mathfrak{w}_+)$. Comparing with \eqref{eq:lhs} gives the lemma.
\end{proof}

\needspace{4\baselineskip}
\subsection{Proof of \texorpdfstring{\cref{thm:local}}{the theorem}}\label{ss:proof-local}
By \cref{lem:subquotient} and the exactness of the functor, $J(t)_{U,\psi_x}$ is a subquotient of $I(\sigma)_{U,\psi_x}$.

(a) Let $H$ be split. Consider one of the quotients of \cref{prop:strata}, attached to $P''$, and use the notation of \cref{ss:exponents}. By \eqref{eq:sigma}, \cref{lem:rootvector} and \cref{prop:minimal}(b), the space $\mathcal{L}_{P''}$ is zero or a line, on which $z\in T(k)$ acts through $\sigma''$ by $\chi''(z)\,|\det(\operatorname{Ad}(z)|\mathfrak{w}_+)|^{1/2}$, where $\chi''$ is the conjugate of $\chi$. The unipotent radical of $B''(k)$ is generated by commutators, so it acts trivially on the line. Since $\delta_{P''}(z)=|\det(\operatorname{Ad}(z)|\mathfrak{n}'')|$, \eqref{eq:stalk} and \cref{lem:weights} give
\[
\varsigma(z)=\chi''(z)\,\bigl|\det(\operatorname{Ad}(z)|\mathfrak{n}_{B''})\bigr|^{1/2}=\chi''(z)\,\delta_{B''}(z)^{1/2}.
\]
So the quotient attached to $P''$ is zero or the unramified principal series induced, with normalization, from the restriction of $\chi''$ to $T$. By \eqref{eq:sigma} and \cref{prop:X}(c), this restriction takes the values $u_1\,u_2$ and $u_2$ at $\beta_1^\vee(\pi)$ and $\beta_2^\vee(\pi)$. By \eqref{eq:uv} these values are $t_1/t_2$ and $t_2/t_3$. Fix an isomorphism of $H$ with $\SL_3$ over $k$ that carries $B''$ and $T$ to the upper triangular and the diagonal subgroups. The class of the principal series is that of $\operatorname{diag}(t_1,t_2,t_3)$ if $\beta_1$ is carried to the root $\operatorname{diag}(a_1,a_2,a_3)\mapsto a_1/a_2$, and that of $\operatorname{diag}(t_3^{-1},t_2^{-1},t_1^{-1})$ otherwise; another such isomorphism differs from this one by conjugation by a diagonal element of $\GL_3(k)$, which changes neither case, or by its composite with $g\mapsto J\,{}^t\!g^{-1}J$, $J$ the antidiagonal matrix of ones, which exchanges the two simple roots and the two classes. This gives the filtration of $I(\sigma)_{U,\psi_x}$ and, by restriction, that of its subquotient. An unramified principal series has finite length, and for every hyperspecial maximal compact subgroup $K$ of $H$ its vectors fixed by $K$ form a line, since $H=B''K$, and the irreducible subquotient containing them has the Satake class of the inducing character, $K$ being conjugate under $H$ to the stabilizer of a vertex of the apartment of $T$.

After the conjugation of \cref{ss:X}, the two cases correspond to the two rows of the table of \cref{lem:flags}(b), through \cref{prop:X}(c),(d): the simple root $\beta_1$, at which the pair is $(1,1)$, is $\tilde\alpha-\alpha_8$ in the first row and $\alpha_8$ in the second. Let $w_A$ and $w_H$ be the longest elements of the Weyl groups of $A$ and of $H$. The element $-w_Aw_H$ of the Weyl group of $G$, which contains $-1$, maps the positive roots of $A$ to positive roots of $A$ and exchanges $\alpha_8$ and $\tilde\alpha-\alpha_8$, so it exchanges the two rows.

(b) Let $H$ be quasi-split and not split over $k$, and suppose that $X(k)\cap\mathcal{P}^h$ contains a point $P''$. Then $B''=H\cap P''$ is a Borel subgroup of $H$ defined over $k$ by \cref{prop:X}(a). All parabolic subgroups in $\mathcal{P}(k)$ are conjugate under $G(k)$, and $P''$ is its own normalizer, so the character $\varpi''_1$ of $P''$ is defined over $k$. So is its restriction to $B''$. The Galois group of $\bar k$ over $k$ acts on the two simple coroots of the Borel subgroup $B''$ of the non-split quasi-split group $H$ of type $A_2$ through the non-trivial permutation, and it fixes a character defined over $k$. This character has the same value on the two simple coroots. By \cref{prop:X}(c) the two values are $1$ and $0$. This contradiction shows that $X(k)\cap\mathcal{P}^h$ is empty, and $I(\sigma)_{U,\psi_x}=0$ by \cref{prop:strata}. \qed

\section{The cuspidal representation of \texorpdfstring{$\GL_3$}{GL₃} and the proof of Takanashi's conjecture}\label{sec:cuspidal}

We return to the number field $F$ and to the space $\mathcal{D}$ of functions on $[H]$ of \cref{ss:functions-on-H}, which is not zero by \cref{prop:whittaker-D}. In this section we show that $H$ is split, that the functions in $\mathcal{D}$ are cuspidal, and that their spectral decomposition produces the representations $\sigma$ and $\tau$ of \cref{thm:descent}. The only information on the Hecke action on $\mathcal{D}$ that is used is \cref{thm:local}, at almost all places.

\subsection{The splitting of \texorpdfstring{$H$}{H}}\label{ss:split}

\begin{proposition}\label{prop:split}
The group $H$ is split over $F$. So $H$ is isomorphic to $\SL_3$ over $F$.
\end{proposition}

\begin{proof}
By \cref{prop:forms-over-F}, $H$ is simply connected, quasi-split and of type $A_2$. If it is not split, it is the special unitary group in three variables of a quadratic extension $F'$ of $F$, and it is not split over $F_v$ at the infinitely many places $v$ of $F$ that are inert in $F'$. Let $\varphi\in\cE$ with $D(\varphi)\ne0$, and let $v\notin S_\varphi$ be such a place, with $S_\varphi$ as in \cref{prop:residue}(b). The span $V_v$ of the right translates of $\varphi$ under $G(F_v)$ is isomorphic to the representation $J(t_v)$ of \cref{sec:local}. For $\varphi'\in V_v$, $n\in U(F_v)$ and $g\in H(\A)$ we have, by \eqref{eq:D},
\[
D(R(n)\varphi')(g)=\int_{[U]}\varphi'\bigl(n'\,(gng^{-1})\,g\bigr)\psi_x(n')^{-1}\,dn'=\psi_x(n)\,D(\varphi')(g),
\]
since $gng^{-1}\in U(\A)$ and $H$ fixes $\psi_x$. It follows that the map $\varphi'\mapsto D(\varphi')$ from $V_v$ to $\mathcal{D}$, which commutes with $H(F_v)$, factors through the twisted Jacquet module $J(t_v)_{U,\psi_x}$, formed with the component of $\psi$ at $v$. The residue characteristic of $v$ is odd, and the groups $A$ and $H$ and the elements $x$ and $h$ satisfy the conditions of \cref{sec:local} over $F_v$, by \cref{prop:forms-over-F}. By \cref{thm:local}(b) the twisted Jacquet module is zero. Hence $D(\varphi)=0$, a contradiction.
\end{proof}

We fix an isomorphism of $H$ with $\SL_3$ over $F$ which takes $B_H$ and $T_H$ to the groups of upper triangular and of diagonal matrices. It identifies the dual group of $H$ with $\PGL_3(\C)$, as in \cref{sec:local}. There is a finite set $S_H\supset S$ of places of $F$ such that for $v\notin S_H$ the group $K^H_v=H(F_v)\cap K_v$ corresponds to $\SL_3(\mathcal{O}_v)$. For such $v$ let $\mathcal{H}_v$ be the algebra, under convolution, of the compactly supported functions on $H(F_v)$ that are invariant under $K^H_v$ on both sides, the Haar measure giving $K^H_v$ the volume one. It is commutative. It acts on the functions $\phi$ on $H(\A)$ that are right invariant under $K^H_v$ by $R(T)\phi(g)=\int_{H(F_v)}T(y)\phi(gy)\,dy$. By the Satake isomorphism its characters are the $\chi_s$, for the semisimple conjugacy classes $s$ in $\PGL_3(\C)$, where $\chi_s$ gives the action of $\mathcal{H}_v$ on the line of $K^H_v$-fixed vectors in the unramified representation with Satake class $s$. Let $\mathfrak{m}_v^+$ and $\mathfrak{m}_v^-$ be the kernels of $\chi_{t_v}$ and of $\chi_{t_v^{-1}}$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:hecke}
Let $D\in\mathcal{D}$. There is a finite set $S_D\supset S_H$ of places such that, for every $v\notin S_D$, the function $D$ is right invariant under $K^H_v$ and is annihilated by a power of the ideal $\mathfrak{m}_v^+\mathfrak{m}_v^-$ of $\mathcal{H}_v$.
\end{lemma}

\begin{proof}
If $D=0$ take $S_D=S_H$. Otherwise let $D=D(\varphi)$ with $\varphi\ne0$ and $S_D=S_\varphi\cup S_H$. For $v\notin S_D$ the function $\varphi$ is fixed by $K_v$, so $D$ is fixed by $K^H_v$. As in the proof of \cref{prop:split}, $D$ lies in the image $\mathcal{D}_v$ of a homomorphism from $J(t_v)_{U,\psi_x}$ to $\mathcal{D}$ that commutes with $H(F_v)$. By \cref{thm:local}(a), $\mathcal{D}_v$ has a finite filtration by subrepresentations of $H(F_v)$ whose successive quotients are subquotients of unramified principal series with class $t_v$ or $t_v^{-1}$. Taking the vectors fixed by $K^H_v$ is an exact functor, and the space of such vectors in an unramified principal series is a line. So the space of $K^H_v$-fixed vectors of $\mathcal{D}_v$ has a filtration by $\mathcal{H}_v$-submodules whose successive quotients are zero or lines on which $\mathcal{H}_v$ acts by $\chi_{t_v}$ or by $\chi_{t_v^{-1}}$. It is annihilated by $(\mathfrak{m}_v^+\mathfrak{m}_v^-)^n$, where $n$ is the length of the filtration.
\end{proof}

The kernel of a character of $\mathcal{H}_v$ is a maximal ideal, a character is determined by its kernel, and distinct classes $s$ give distinct characters $\chi_s$. If the kernel of $\chi_s$ contains a power of $\mathfrak{m}_v^+\mathfrak{m}_v^-$, then, being prime, it contains $\mathfrak{m}_v^+$ or $\mathfrak{m}_v^-$, and so it is equal to one of them. Hence, for $v\notin S_H$,
\begin{equation}\label{eq:two-classes}
\text{if $\chi_s$ vanishes on a power of $\mathfrak{m}_v^+\mathfrak{m}_v^-$, then $s$ is the class of $t_v$ or of $t_v^{-1}$.}
\end{equation}
A power of $\mathfrak{m}_v^+\mathfrak{m}_v^-$ has finite codimension in $\mathcal{H}_v$, since $\mathcal{H}_v$ is a finitely generated commutative algebra and $\mathfrak{m}_v^+$ and $\mathfrak{m}_v^-$ are maximal ideals with residue field $\C$.

\subsection{Functions with vanishing constant terms}\label{ss:decay}
The functions in $\mathcal{D}$ are smooth and of uniform moderate growth. In this subsection and the next nothing more is assumed of a function: neither the action of the center of the enveloping algebra nor, on a Levi subgroup, that of the split center is given. So the statements on constant terms that we need are proved for such functions.

Let $G'$ be the group $H$ or a standard Levi subgroup of $H$ isomorphic to $\GL_2$. Its diagonal torus is $T_H$. We fix a norm $\|\cdot\|$ on $G'(\A)$, defined by a faithful representation \cite[I.2.2]{MW95}. A smooth function $\phi$ on $G'(F)\backslash G'(\A)$ of uniform moderate growth, as in \cref{ss:eisenstein}, has an exponent $n_0$ such that every derivative $R(Y)\phi$, for $Y$ in the enveloping algebra of the Lie algebra of $G'(F\otimes\mathbb{R})$, is bounded by a multiple of $\|g\|^{n_0}$. For a parabolic subgroup $P'$ of $G'$ with unipotent radical $N'$ we write $\phi_{P'}(g)=\int_{[N']}\phi(ng)\,dn$ for the constant term of $\phi$ along $P'$. We write $G'(\A)^1$ for the group of the $g\in G'(\A)$ with $|\chi(g)|=1$ for all rational characters $\chi$ of $G'$, and $A_{G'}^+$ for the group of the elements of the center of $G'(F\otimes\mathbb{R})$ that are scalar in the coordinate of $\GL_2$, with the same positive real entry at all archimedean places. These are the elements $\operatorname{diag}(a,a,a^{-2})$ or $\operatorname{diag}(a^{-2},a,a)$ for a Levi subgroup, and $A_{G'}^+$ is trivial for $G'=H$. So $G'(\A)=G'(\A)^1\times A_{G'}^+$. The quotient $G'(F)\backslash G'(\A)^1$ has finite volume.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:decay}
Let $\phi$ be a smooth function on $G'(F)\backslash G'(\A)$ of uniform moderate growth, right invariant under a compact open subgroup $K'$ of $G'(\A_f)$, whose constant terms along all proper parabolic subgroups of $G'$ vanish. Then $\phi$ is bounded on $G'(\A)^1\,\Omega$ for every compact subset $\Omega$ of $A_{G'}^+$. In particular the functions $g\mapsto\phi(ga)$ on $G'(F)\backslash G'(\A)^1$, for $a\in A_{G'}^+$, are square integrable, and they depend continuously on $a$ in the norm of $L^2$.
\end{lemma}

\begin{proof}
A function on $G'(F)\backslash G'(\A)^1$ whose constant terms along all proper parabolic subgroups vanish is equal to its truncation $\Lambda^T$ for every $T$. So, after restriction of scalars to $\mathbb{Q}$, \cite[Lemma~1.4]{Art80}, with $S$ a point in Arthur's notation, bounds $|\phi(xa)|$, for $x$ in a Siegel set of $G'(\A)^1$ and $a\in A_{G'}^+$, by a constant times $\sum_i\sup_y|R(X_i)\phi(ya)|\,\|y\|^{-n_0}$ for finitely many elements $X_i$ of the enveloping algebra. Since $A_{G'}^+$ is central and $\|ya\|\le\|y\|\,\|a\|$, uniform moderate growth bounds this uniformly for $a\in\Omega$. The last assertion follows, by dominated convergence on a space of finite volume.
\end{proof}

\subsection{Constant terms and the Satake transform}\label{ss:satake}
In this subsection the Hecke relations satisfied by a function on $G'$ are carried to its constant terms by the Satake transform (\cref{lem:satake-ct}), and \cref{lem:hecke-cusp} then attaches to the function a cuspidal representation of a Levi subgroup whose Satake classes satisfy the same relations.

Let $G'$ be as in \cref{ss:decay}, with diagonal torus $T_{G'}=T_H$, and let $P'=M'N'$ be a standard parabolic subgroup of $G'$ with $M'\supset T_{G'}$, the group $G'$ itself included. So $M'$ is $G'$ or $T_{G'}$ or, when $G'=H$, a standard Levi subgroup isomorphic to $\GL_2$, to which \cref{lem:decay} and the notation of \cref{ss:decay} apply. For a finite place $v$ let $\mathcal{H}^{M'}_v$ be the Hecke algebra of $M'(F_v)$ with respect to $M'(\mathcal{O}_v)$, defined as $\mathcal{H}_v$ was. Its characters are the $\chi^{M'}_s$, for the orbits $s$ of the Weyl group of $M'$ in the dual torus $\hat T_{G'}$ of $T_{G'}$, and $\chi^{M'}_s$ gives the action on the $M'(\mathcal{O}_v)$-fixed line of the unramified representation of $M'(F_v)$ with Satake class $s$. The map
\[
\mathcal{S}_{P'}\colon\mathcal{H}^{G'}_v\to\mathcal{H}^{M'}_v,\qquad\mathcal{S}_{P'}(T)(m)=\delta_{P'}(m)^{-1/2}\int_{N'(F_v)}T(nm)\,dn ,
\]
with the Haar measure for which $N'(\mathcal{O}_v)$ has volume one, is a homomorphism of algebras, equal to the identity when $P'=G'$. The algebra $\mathcal{H}^{M'}_v$ is a finitely generated module over its image, and $\chi^{M'}_s\circ\mathcal{S}_{P'}=\chi^{G'}_s$, where on the right $s$ stands for the conjugacy class in the dual group of $G'$ of the elements of the orbit. For $M'=T_{G'}$ these are \cite[Section~4.2, Theorem~4.1, Corollaries~4.1 and~4.2 and~(35)]{Car79}. The general case follows from this case for $G'$ and for $M'$, since $\mathcal{S}_{P'}$ followed by the map of $M'$ for its standard Borel subgroup is the map of $G'$ for the standard Borel subgroup $B'\subset P'$, by integration in stages, and the map of $M'$ is injective; it identifies $\mathcal{H}^{M'}_v$ with a submodule of $\mathcal{H}^{T_{G'}}_v$, which is a finitely generated module over the image of $\mathcal{H}^{G'}_v$, a finitely generated algebra, so $\mathcal{H}^{M'}_v$ is finitely generated over the image of $\mathcal{S}_{P'}$. For $G'=H$ and $v\notin S_H$ the group $G'(\mathcal{O}_v)$ is $K^H_v$, so $\mathcal{H}^{G'}_v$ is $\mathcal{H}_v$ with $\chi^{G'}_s=\chi_s$, and $\hat T_{G'}$ is the diagonal torus $\hat T$ of $\PGL_3(\C)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:satake-ct}
Let $D$ be a smooth function on $G'(F)\backslash G'(\A)$, let $v$ be a finite place at which $D$ is right invariant under $G'(\mathcal{O}_v)$, and let $c(m)=\delta_{P'}(m)^{-1/2}D_{P'}(m)$ for $m\in M'(\A)$, where $D_{G'}=D$. Then $c$ is right invariant under $M'(\mathcal{O}_v)$, and for $T\in\mathcal{H}^{G'}_v$ the function attached in the same way to $R(T)D$ is $R(\mathcal{S}_{P'}(T))\,c$. If an ideal $J_v$ of finite codimension in $\mathcal{H}^{G'}_v$ annihilates $D$, then the ideal $I_v$ of $\mathcal{H}^{M'}_v$ generated by $\mathcal{S}_{P'}(J_v)$ annihilates $c$, the quotient $\mathcal{H}^{M'}_v/I_v$ has finite dimension, and for every character $\chi^{M'}_s$ that vanishes on $I_v$ the character $\chi^{G'}_s$ vanishes on $J_v$.
\end{lemma}

\begin{proof}
By the Iwasawa decomposition $G'(F_v)=N'(F_v)M'(F_v)G'(\mathcal{O}_v)$, with the Haar measure $\delta_{P'}(m)^{-1}dn\,dm\,dk$, we get for $m\in M'(\A)$
\[
(R(T)D)_{P'}(m)=\int_{M'(F_v)}\delta_{P'}(m')^{-1}\int_{N'(F_v)}T(n'm')\,dn'\,D_{P'}(mm')\,dm',
\]
where the variable $n'$ has been absorbed in the integral over $[N']$ that defines $D_{P'}$. Multiplying by $\delta_{P'}(m)^{-1/2}$ gives the first assertion. Thus $R(\mathcal{S}_{P'}(T))\,c=0$ for $T\in J_v$, and since $\mathcal{H}^{M'}_v$ is commutative, $I_v$ annihilates $c$. The algebra $\mathcal{H}^{M'}_v$ is finite over $\mathcal{H}^{G'}_v$, so $\mathcal{H}^{M'}_v/I_v$ has finite dimension. If $\chi^{M'}_s$ vanishes on $I_v$, then $\chi^{G'}_s=\chi^{M'}_s\circ\mathcal{S}_{P'}$ vanishes on $J_v$.
\end{proof}

From such relations the next lemma draws a cuspidal representation of $M'$ and one exponent $\lambda$ on its split center, and the exponent is found from the Hecke relations at one finite place. Let $X^*(M')$ be the group of rational characters of $M'$, let $\mathfrak{a}=\operatorname{Hom}(X^*(M'),\mathbb{R})$, and let $H_{M'}\colon M'(\A)\to\mathfrak{a}$ be the homomorphism with $\langle\chi,H_{M'}(m)\rangle=\log|\chi(m)|$. For a cuspidal automorphic representation $\rho$ of $M'(\A)$ and a complex linear form $\lambda$ on $\mathfrak{a}$, we write $\rho_\lambda$ for the representation of $M'(\A)$ on the functions $m\mapsto e^{\langle\lambda,H_{M'}(m)\rangle}u'(m)$ with $u'$ in the space of $\rho$. When $M'=T_{G'}$, a cuspidal automorphic representation of $M'(\A)$ is a character of $T_{G'}(F)\backslash T_{G'}(\A)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:hecke-cusp}
Let $D$ be a non-zero smooth function on $G'(F)\backslash G'(\A)$ of uniform moderate growth, right invariant under a compact open subgroup of $G'(\A_f)$. Let $S_1$ be a finite set of places, containing the archimedean ones, such that for every $v\notin S_1$ the function $D$ is right invariant under $G'(\mathcal{O}_v)$ and is annihilated by an ideal $J_v$ of finite codimension in $\mathcal{H}^{G'}_v$. Let $P'=M'N'$ be a standard parabolic subgroup of $G'$ that is minimal among those with $D_{P'}\ne0$, where $D_{G'}=D$. Then there are a finite set $S_2\supset S_1$ of places, a unitary cuspidal automorphic representation $\rho$ of $M'(\A)$ and a complex linear form $\lambda$ on $\mathfrak{a}$ such that, for every $v\notin S_2$, the representation $\rho_\lambda$ is unramified at $v$ and the character $\chi^{G'}_s$ of $\mathcal{H}^{G'}_v$ attached to its Satake class $s$ vanishes on $J_v$. If $D_{P'}(1)\ne0$, one can take $S_2=S_1$.
\end{lemma}

\begin{proof}
Let $g\in G'(\A)$ with $D_{P'}(g)\ne0$, and take $g=1$ if $D_{P'}(1)\ne0$. Since $D$ is right invariant under $G'(\mathcal{O}_v)$ for $v\notin S_1$, we may take $g_v=1$ for almost all $v$. Let $S_2$ be the union of $S_1$ and of the set of places $v$ with $g_v\ne1$. The right translate of $D$ by $g$ satisfies the hypotheses of the lemma with $S_2$ in place of $S_1$ and with the same $P'$, and its constant term along $P'$ does not vanish at $1$. We therefore assume that $D_{P'}(1)\ne0$, and we prove the assertion with $S_2=S_1$.

Let $c(m)=\delta_{P'}(m)^{-1/2}D_{P'}(m)$ for $m\in M'(\A)$. It is a smooth function on $M'(F)\backslash M'(\A)$, of uniform moderate growth and right invariant under a compact open subgroup of $M'(\A_f)$. Its constant term along a proper standard parabolic subgroup $P''\cap M'$ of $M'$, where $P''\subset P'$, is the restriction of a multiple of $D_{P''}$, which is zero by the choice of $P'$. Let $v\notin S_1$. By \cref{lem:satake-ct}, $c$ is right invariant under $M'(\mathcal{O}_v)$ and annihilated by the ideal $I_v$ of $\mathcal{H}^{M'}_v$ generated by $\mathcal{S}_{P'}(J_v)$, and $\mathcal{H}^{M'}_v/I_v$ has finite dimension.

\emph{The space $\mathfrak{a}$.} Let $r$ be the rank of $X^*(M')$. The kernel of $H_{M'}$ is $M'(\A)^1$, and $H_{M'}$ maps the subgroup $A_{M'}^+$ of the center of $M'(F\otimes\mathbb{R})$ isomorphically onto $\mathfrak{a}$. Here $A_{M'}^+$ is defined in \cref{ss:decay} if $M'$ is not a torus, and for $M'=T_{G'}$ it is the group of the diagonal matrices in $T_{G'}(F\otimes\mathbb{R})$ with positive real entries, the same at all archimedean places. We write $X\mapsto e^X$ for the inverse isomorphism. For $X\in\mathfrak{a}$ and a function $c'$ on $M'(\A)$ let $c'_X(m)=c'(me^X)$ for $m\in M'(\A)^1$. Let $\mathcal{C}$ be the smallest space of functions on $M'(\A)$ that contains $c$ and is stable under the operators $R(T)$, for $T$ in the Hecke algebras $\mathcal{H}^{M'}_v$ with $v\notin S_1$. Its elements are finite combinations of right translates of $c$. By \cref{lem:decay}, applied to $M'$ if $M'$ is not a torus, and because $M'(F)\backslash M'(\A)^1$ is compact if $M'=T_{G'}$, the functions $c'_X$ for $c'\in\mathcal{C}$ lie in $L^2(M'(F)\backslash M'(\A)^1)$ and depend continuously on $X$. They lie in the subspace $L^2_{\mathrm{cusp}}$ of the functions whose constant terms along the proper parabolic subgroups vanish, which is the Hilbert direct sum of irreducible representations of $M'(\A)^1$ \cite[Chapter~III, Section~7.2, pp.~389--390]{GGPS69}, applied to $\operatorname{Res}_{F/\Q}M'$ after decomposing under the compact group $Z(M')(F)\backslash (Z(M')(\A)\cap M'(\A)^1)$, with $Z(M')$ the center of $M'$, and extending each summand trivially across $A_{M'}^+$.

\emph{A cuspidal representation of $M'$.} Since $c_0$, the restriction of $c$ to $M'(\A)^1$, is not zero, there is an irreducible subrepresentation of $L^2_{\mathrm{cusp}}$ on which the orthogonal projection $u$ of $c_0$ is not zero. The projection commutes with $M'(\A)^1$, so $u$ is fixed by $M'(\mathcal{O}_v)$ for $v\notin S_1$. We extend $u$ to a function on $M'(\A)$ invariant under $A_{M'}^+$. The closed span of the right translates of $u$ is an irreducible unitary representation $\rho$ of $M'(\A)$, a cuspidal automorphic representation on which $A_{M'}^+$ acts trivially. For $v\notin S_1$ it is unramified at $v$, and $\mathcal{H}^{M'}_v$ acts on $u$ by a character $\chi_{\rho,v}$. For $c'\in\mathcal{C}$ let
\[
\mathsf{B}(c')(X)=\int_{M'(F)\backslash M'(\A)^1}c'(me^X)\,\overline{u(m)}\,dm\qquad(X\in\mathfrak{a}).
\]
This is a continuous function on $\mathfrak{a}$, and $\mathsf{B}(c)(0)=\|u\|^2\ne0$.

\emph{The Hecke operators.} Let $v\notin S_1$, let $y\in M'(F_v)$, let $T_y\in\mathcal{H}^{M'}_v$ be the characteristic function of $M'(\mathcal{O}_v)yM'(\mathcal{O}_v)$, and let $Y=H_{M'}(y)$. We claim that for $c'\in\mathcal{C}$
\begin{equation}\label{eq:hecke-translation}
\mathsf{B}(R(T_y)c')(X)=\chi_{\rho,v}(T_y)\,\mathsf{B}(c')(X+Y).
\end{equation}
Indeed $H_{M'}$ is equal to $Y$ on the double coset. For $y'$ in it, $y'e^{-Y}\in M'(\A)^1$ and $c'(me^Xy')=c'_{X+Y}(m\,y'e^{-Y})$. Therefore
\[
\mathsf{B}(R(T_y)c')(X)=\int T_y(y')\int c'_{X+Y}(m)\,\overline{u(my'^{-1})}\,dm\,dy'=\bigl\langle c'_{X+Y},R(T_y^\vee)u\bigr\rangle,
\]
where $T^\vee_y(y')=T_y(y'^{-1})$ and we used that $u$ is invariant under $A_{M'}^+$. The operator $R(T_y^\vee)$ on $\rho$ is the adjoint of $R(T_y)$, so it multiplies $u$ by the complex conjugate of $\chi_{\rho,v}(T_y)$. This proves \eqref{eq:hecke-translation}.

\emph{One exponent.} Fix a place $v_1\notin S_1$. Let $Z_{M'}$ be the largest split torus in the center of $M'$. It has dimension $r$, and it is the center of $M'$ unless $M'=\SL_3$, when it is trivial and $\mathfrak{a}=0$. Let $z_1,\dots,z_r\in Z_{M'}(F_{v_1})$ be the values at a uniformizer of a basis of its cocharacters. The vectors $X_i=H_{M'}(z_i)$ form a basis of $\mathfrak{a}$. Let $L$ be the lattice they span. The operator $R(z_i)$ is $R(T_{z_i})$, and it is invertible. Since $\mathcal{H}^{M'}_{v_1}/I_{v_1}$ has finite dimension, so has the space $\mathcal{C}_1$ spanned by the translates of $c$ under $Z_{M'}(F_{v_1})$, and by \eqref{eq:hecke-translation} its image $\mathsf{B}(\mathcal{C}_1)$ is a non-zero space of finite dimension that is stable under the translations by $L$. These commute, so there are $c_1\in\mathcal{C}_1$ and a complex linear form $\lambda_0$ on $\mathfrak{a}$ with $b_1=\mathsf{B}(c_1)\ne0$ and
\[
b_1(X+X')=e^{\langle\lambda_0,X'\rangle}\,b_1(X)\qquad(X\in\mathfrak{a},\ X'\in L).
\]
The character of $L$ on the line spanned by $b_1$ determines $\lambda_0$ only modulo $2\pi iL^\vee$, where $L^\vee=\{\ell\in\mathfrak{a}^*:\ell(L)\subset\Z\}$. The function $e^{-\langle\lambda_0,X\rangle}b_1(X)$ is continuous, periodic under $L$ and not zero. So one of its Fourier coefficients is not zero: there is a complex linear form $\lambda$ on $\mathfrak{a}$, with $\lambda-\lambda_0$ taking values in $2\pi i\mathbb{Z}$ on $L$, such that
\[
\Phi(c_1)\ne0,\qquad\text{where}\quad\Phi(c')=\int_{\mathfrak{a}/L}\mathsf{B}(c')(X)\,e^{-\langle\lambda,X\rangle}\,dX .
\]
Here $\Phi$ is defined on the smallest space $\mathcal{C}_2$ that contains $c_1$ and is stable under the operators $R(T)$, with $T$ as before. It is contained in $\mathcal{C}$. For $c'\in\mathcal{C}_2$ the integrand is periodic under $L$, by \eqref{eq:hecke-translation}, since translations commute. When $M'=\SL_3$ this reads $c_1=c$, $\lambda=0$ and $\Phi(c')=\mathsf{B}(c')(0)$. A change of variable in \eqref{eq:hecke-translation} now gives
\begin{equation}\label{eq:Phi}
\Phi(R(T_y)c')=e^{\langle\lambda,H_{M'}(y)\rangle}\chi_{\rho,v}(T_y)\,\Phi(c')\qquad(c'\in\mathcal{C}_2,\ v\notin S_1,\ y\in M'(F_v)).
\end{equation}
The representation $\rho_\lambda$ of $M'(\A)$ is cuspidal automorphic, in general not unitary, and the right side of \eqref{eq:Phi} is $\chi_{\rho_\lambda,v}(T_y)\Phi(c')$, where $\chi_{\rho_\lambda,v}$ is the character of $\mathcal{H}^{M'}_v$ on the unramified vector of $\rho_\lambda$ at $v$. The functions $T_y$ span $\mathcal{H}^{M'}_v$. The Hecke algebras are commutative and $R(z)$ for $z\in Z_{M'}(F_{v_1})$ is the action of an element of $\mathcal{H}^{M'}_{v_1}$, so the ideal $I_v$ annihilates $c_1$, for every $v\notin S_1$. Applying \eqref{eq:Phi} to $c'=c_1$ and to the elements of $I_v$ we find that $\chi_{\rho_\lambda,v}$ vanishes on $I_v$. This character is $\chi^{M'}_s$, for the Satake class $s$ of $\rho_\lambda$ at $v$, so $\chi^{G'}_s$ vanishes on $J_v$ by \cref{lem:satake-ct}.
\end{proof}

\subsection{Cuspidality of the functions in \texorpdfstring{$\mathcal{D}$}{D}}\label{ss:cuspidality}

\begin{proposition}\label{prop:cuspidal}
The constant term of every function in $\mathcal{D}$ along every proper parabolic subgroup of $H$ vanishes.
\end{proposition}

The proof is by contradiction. By \cref{lem:hecke-cusp}, a non-zero constant term leads to an isobaric automorphic representation of $\GL_3(\A)$ that is not cuspidal and whose adjoint has the Satake classes of $\Pi$, and this is incompatible with the cuspidality of $\Pi$.

\begin{proof}
Every parabolic subgroup of $H$ defined over $F$ is conjugate under $H(F)$ to a standard one, and the functions in $\mathcal{D}$ are invariant under $H(F)$. It suffices to consider standard parabolic subgroups. Suppose that the proposition fails for a function $D\in\mathcal{D}$, and let $P'=M'N'$ be a standard proper parabolic subgroup that is minimal among those with $D_{P'}\ne0$. The function $D$ is a smooth function on $H(F)\backslash H(\A)$, of uniform moderate growth and right invariant under a compact open subgroup of $H(\A_f)$, by \cref{prop:residue}(a) and \eqref{eq:D}, and for $v\notin S_D$ it is annihilated by a power of $\mathfrak{m}_v^+\mathfrak{m}_v^-$ (\cref{lem:hecke}), an ideal of finite codimension in $\mathcal{H}_v$ by the remark after \eqref{eq:two-classes}. The group $M'$ is $T_H$ or is isomorphic to $\GL_2$. So \cref{lem:hecke-cusp}, for $G'=H$, gives a cuspidal automorphic representation $\rho_\lambda$ of $M'(\A)$, in general not unitary, such that for almost all $v$ the character of $\mathcal{H}_v$ attached to its Satake class at $v$, an orbit in $\hat T$, vanishes on a power of $\mathfrak{m}_v^+\mathfrak{m}_v^-$. By \eqref{eq:two-classes} this class lies in the conjugacy class of $t_v$ or of $t_v^{-1}$ in $\PGL_3(\C)$.

Suppose first that $M'=T_H$. Then $\rho_\lambda$ is a character of $T_H(F)\backslash T_H(\A)$, and it is given by two characters $\mu_1,\mu_2$ of $F^\times\backslash\A^\times$ through $\operatorname{diag}(a,b,(ab)^{-1})\mapsto\mu_1(a)\mu_2(b)$. Its Satake class at $v$ is the class of $\operatorname{diag}(\mu_1(\pi_v),\mu_2(\pi_v),1)$, for a uniformizer $\pi_v$ of $F_v$. Applying $\Ad$, we see that for almost all $v$ the class $c(\Pi_v)=\Ad(t_v)=\Ad(t_v^{-1})$ is the Satake class of the isobaric sum of the eight characters $1$, $1$, $\mu_1^{\pm1}$, $\mu_2^{\pm1}$ and $(\mu_1\mu_2^{-1})^{\pm1}$ of $\GL_1(\A)$. The characters $\mu_i$ need not be unitary. A cuspidal representation of $\GL_r(\A)$ is the twist of a unitary one by a real power of $|\det|$ \cite[(4.2)]{JS81}, so by strong multiplicity one for isobaric representations \cite[Theorem~4.4]{JS81} the representation $\Pi$ is this isobaric sum. This contradicts the cuspidality of $\Pi$.

Suppose now that $M'$ is isomorphic to $\GL_2$. The isomorphism can be taken to be the inverse of $g\mapsto\operatorname{diag}(g,\det g^{-1})$ or of $g\mapsto\operatorname{diag}(\det g^{-1},g)$. If $\operatorname{diag}(r_1,r_2)\in\GL_2(\C)$ represents the Satake class of the cuspidal representation $\rho_\lambda$ of $\GL_2(\A)$ at $v$, the corresponding orbit in $\hat T$ contains the class of $\operatorname{diag}(r_1,r_2,1)$ in the first case and of $\operatorname{diag}(1,r_1,r_2)$ in the second. The image of this element under $\Ad$ has the eigenvalues $(r_1/r_2)^{\pm1}$, $1$, $1$, $r_1^{\pm1}$ and $r_2^{\pm1}$. The ratios $r_1/r_2$ and $r_2/r_1$ do not change when $\rho_\lambda$ is twisted by a character, and a twist of $\rho_\lambda$ by a real power of $|\det|$ is a unitary cuspidal representation $\rho^u$. If $\rho^u$ is not isomorphic to its twist by any non-trivial character, the theorem of Gelbart and Jacquet \cite[Theorem~9.3]{GJ78} applies to $\rho^u$. Otherwise $\rho^u$ is induced from a character of a quadratic extension, and its lift is an isobaric sum of a character and a representation of $\GL_2(\A)$, or of three characters \cite[(3.7) and Remark~9.9]{GJ78}. In both cases the lift of $\rho^u$ is an isobaric automorphic representation of $\GL_3(\A)$ whose Satake classes at almost all places have the eigenvalues $r_1/r_2$, $1$, $r_2/r_1$; we write $\operatorname{Ad}^0\rho_\lambda$ for it, since these ratios are those of $\rho_\lambda$. Hence $c(\Pi_v)$ is, for almost all $v$, the Satake class of the isobaric sum
\[
\operatorname{Ad}^0\rho_\lambda\isosum1\isosum\rho_\lambda\isosum\rho_\lambda^\vee
\]
of $\GL_8(\A)$, and $\Pi$ is equal to this sum by strong multiplicity one. Again this contradicts the cuspidality of $\Pi$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:descent}}{the theorem}}\label{ss:proof-descent}
By \cref{prop:whittaker-D} there is $D\in\mathcal{D}$ with $D\ne0$. By \cref{prop:split} it is a function on $\SL_3(F)\backslash\SL_3(\A)$. It is smooth, of uniform moderate growth and right invariant under a compact open subgroup of $\SL_3(\A_f)$, for $v\notin S_D$ it is annihilated by a power of $\mathfrak{m}_v^+\mathfrak{m}_v^-$ (\cref{lem:hecke}), as in the proof of \cref{prop:cuspidal}, and its constant terms along the proper parabolic subgroups vanish, by \cref{prop:cuspidal}. So \cref{lem:hecke-cusp} applies with $G'=P'=H$, where $\mathfrak{a}=0$. It gives a unitary cuspidal automorphic representation $\sigma$ of $\SL_3(\A)$ such that, for almost all $v$, $\sigma$ is unramified at $v$ and the character $\chi_{c(\sigma_v)}$ of $\mathcal{H}_v$ vanishes on a power of $\mathfrak{m}_v^+\mathfrak{m}_v^-$. By \eqref{eq:two-classes},
\[
c(\sigma_v)\in\{t_v,\ t_v^{-1}\}\qquad\text{and}\qquad\Ad(c(\sigma_v))=\Ad(t_v)=c(\Pi_v)\qquad\text{for almost all $v$},
\]
because $\Ad(t_v^{-1})$ has the same eigenvalues as $\Ad(t_v)$. This proves \cref{conj:takanashi}.

By the theorem of Labesse and Schwermer \cite[Theorems~1.1.1 and~5.2.2]{LS19}, $\sigma$ occurs in the restriction to $\SL_3(\A)$ of a cuspidal automorphic representation $\tau$ of $\GL_3(\A)$.

At almost all places $v$ the representation $\tau$ is unramified and $\sigma_v$ is the unramified constituent of the restriction of $\tau_v$ to $\SL_3(F_v)$, so $c(\sigma_v)$ is the image of $c(\tau_v)$ in $\PGL_3(\C)$, and
\[
\Ad(c(\tau_v))=\Ad(c(\sigma_v))=c(\Pi_v)
\]
for almost all $v$. This completes the proof of \cref{thm:descent}. If $\Pi$ is the adjoint lift of a cuspidal representation $\tau_0$ given in advance, the proof does not decide whether $\tau$ is a twist of $\tau_0$ or of $\tau_0^\vee$, since \eqref{eq:two-classes} gives $t_v$ or $t_v^{-1}$ without saying which. \qed

\appendix
\section{The computations in the descent}\label{sec:computations}

This appendix gives, as words in the simple reflections, the elements of the Weyl group of $E_8$ used in \cref{lem:bigrading}(e), \cref{lem:E6grading}(d) and \cref{lem:torus}, which can be checked by hand, and the enumeration behind \cref{lem:flags}. They were found with the programs of \cite{Record}, which also made the count of roots in \cref{lem:E6grading}(b). As in \cref{ss:group}, the labels of a cocharacter are its values at $\alpha_1,\dots,\alpha_8$. We write $s_i$ for the reflection in $\alpha_i$; it changes the labels of a cocharacter by subtracting its $i$-th label times the $i$-th row of the Cartan matrix.

\subsection{The conjugate in \texorpdfstring{\cref{lem:bigrading}}{the lemma on the bigrading}(e)}\label{ss:comp-bigrading}
The labels of $h_7+\varpi_2$ are $(2,-14,2,2,2,2,2,2)$. The reflections in $\alpha_i$ for
\[
i=2,4,3,5,1,4,6,2,3,5,4,7,2,3,5,6,5,4,8,7,1,3,1,2,5,6,4,5,4,2,3,4,8,
\]
in this order, each at a negative label, end at $(0,0,0,2,0,0,0,2)$.

\subsection{The conjugate in \texorpdfstring{\cref{lem:E6grading}}{the lemma on the second bigrading}(d)}\label{ss:comp-E6}
The labels of $h^\circ+z_3^\circ$ are $(2,2,2,0,2,2,-12,2)$. The reflections in $\alpha_i$ for
\[
i=7,6,8,5,4,7,2,3,6,5,4,1,3,1,2,5,4,6,5,2,3,4,2,3,6,7,6,5,4,8,
\]
in this order, each at a negative label, end at $(0,0,0,2,0,0,0,2)$.

\subsection{The element \texorpdfstring{$w_1$}{w₁} of \texorpdfstring{\cref{lem:torus}}{the lemma on the torus}}\label{ss:comp-torus}
The labels of $c_1$ and $c_2$ are $(0,-2,1,0,0,0,1,0)$ and $(1,-4,0,1,0,1,0,1)$. The product of $39$ simple reflections
\begin{multline*}
w_1=s_1s_3s_4s_6s_7s_8s_5s_4s_3s_2s_4s_5s_6s_5s_4s_2s_1s_7s_8s_6\\
s_3s_1s_4s_3s_2s_5s_6s_7s_4s_5s_3s_2s_1s_6s_4s_3s_5s_4s_2,
\end{multline*}
whose rightmost factor is applied first, takes $c_1$, $c_2$ and $\varpi_2$ to $\varpi_1$, $\varpi_6$ and the cocharacter with labels $(-2,1,1,0,1,-3,1,1)$.

\subsection{The enumeration in \texorpdfstring{\cref{lem:flags}}{the lemma on the flags}}\label{ss:comp-flags}
The stabilizer of $(\varpi_1,\varpi_6)$ is the Weyl group of $L'$, of order $192\cdot6$, in the Weyl group of $G$, of order $696{,}729{,}600$, so $\Lambda$ has $604{,}800$ elements. The program lists them, as the orbit of $\varpi_1+100\varpi_6$, which has the same stabilizer as the pair, keeps those that are dominant for $A$ and for $H$, one in each class, and counts in each the positive roots of $A$ at which both entries of $\lambda$ vanish. 
There are $54$ classes; the number of positive roots of $A$ in $\Phi_\lambda$ is $3$ for nine of them, $4$ for six, $5$ for six, $6$ for eleven, $7$ for twelve and $12$ for ten, so that no class has fewer than three, as \cref{lem:flags}(a) says, and nine have exactly three.

\needspace{15\baselineskip}
For the dominant element $\lambda$ of each of the nine classes, the following table gives the labels of $\lambda_1$ and of $\lambda_6$, the number of positive roots of $A$ in $\Phi_\lambda$, the number of these in the component of type $D_4$, and the pairs $\langle\beta,\lambda\rangle$ at the positive roots $\beta$ of $H$.
\begin{center}
\small\setlength{\tabcolsep}{3.5pt}\begin{tabular}{@{}ccccccc@{}}
\toprule
labels of $\lambda_1$&labels of $\lambda_6$&in $\Phi_\lambda$&in $D_4$&$\langle\alpha_8,\lambda\rangle$&$\langle\tilde\alpha-\alpha_8,\lambda\rangle$&$\langle\tilde\alpha,\lambda\rangle$\\
\midrule
$(1,0,0,0,0,1,-2,0)$&$(0,0,1,0,1,0,-3,0)$&$3$&$0$&$(0,0)$&$(0,0)$&$(0,0)$\\
$(1,0,0,0,0,1,-2,0)$&$(0,0,0,1,0,1,-3,0)$&$3$&$2$&$(0,0)$&$(0,1)$&$(0,1)$\\
$(1,0,0,0,0,1,-2,0)$&$(1,0,0,1,0,0,-3,1)$&$3$&$2$&$(0,1)$&$(0,0)$&$(0,1)$\\
$(0,0,1,0,0,0,-1,0)$&$(0,0,0,1,0,1,-3,0)$&$3$&$2$&$(0,0)$&$(1,1)$&$(1,1)$\\
$(0,0,0,0,1,0,-2,1)$&$(1,0,0,1,0,0,-3,1)$&$3$&$2$&$(1,1)$&$(0,0)$&$(1,1)$\\
$(0,0,1,0,0,0,-1,0)$&$(0,1,0,0,1,0,-2,0)$&$3$&$2$&$(0,0)$&$(1,2)$&$(1,2)$\\
$(0,0,0,0,1,0,-2,1)$&$(0,1,1,0,0,0,-3,2)$&$3$&$2$&$(1,2)$&$(0,0)$&$(1,2)$\\
$(0,0,1,0,0,0,-1,0)$&$(1,1,0,0,0,1,-3,1)$&$3$&$3$&$(0,1)$&$(1,1)$&$(1,2)$\\
$(0,0,0,0,1,0,-2,1)$&$(1,1,0,0,0,1,-3,1)$&$3$&$3$&$(1,1)$&$(0,1)$&$(1,2)$\\
\bottomrule
\end{tabular}
\end{center}
The last two rows are the two elements of \cref{lem:flags}(b).
In the first seven rows the three roots are not all in the component of type $D_4$; these are the classes that the proof of \cref{prop:X}(d) excludes, since there the three roots are the positive roots of a system of type $A_2$ containing the root of a vector of $\mathfrak{l}''_1$.
 The element $-w_Aw_H$ of \cref{ss:proof-local}, which exchanges them, fixes the first row and exchanges the second with the third, the fourth with the fifth, the sixth with the seventh and the eighth with the ninth, and with them the columns of $\alpha_8$ and of $\tilde\alpha-\alpha_8$.

The two elements are obtained from $(\varpi_1,\varpi_6)$ as follows. Put $\delta=\alpha_2+\alpha_3+\dots+\alpha_8$ and
\[
\delta_1=\delta+\alpha_4+\alpha_5+\alpha_6+\alpha_7,\qquad\delta_2=\delta-\alpha_3,\qquad\delta_3=\delta_1+\alpha_1,\qquad\delta_4=(\delta-\alpha_8)+\alpha_1+\alpha_4+\alpha_3 .
\]
These five are roots: a sum of simple roots with connected support and coefficients $1$ is a root, and each further simple root, added in the order displayed, pairs to $-1$ with the sum before it. Let $r_i$ be the reflection in $\delta_i$, and let $w=r_3r_2r_1$. Then
\begin{align*}
w\varpi_1&=\varpi_1-\delta_3=\varpi_3-\varpi_7,\\
w\varpi_6&=\varpi_6-2\delta_1+\delta_2-\delta_3=\varpi_1+\varpi_2+\varpi_6-3\varpi_7+\varpi_8 .
\end{align*}
The reflection $r_4$ fixes $w\varpi_6$ and subtracts $\delta_4$ from $w\varpi_1$, which gives $\varpi_5-2\varpi_7+\varpi_8$. So $\Lambda$ contains the two elements $\lambda$ with $\lambda_6=\varpi_1+\varpi_2+\varpi_6-3\varpi_7+\varpi_8$ and with $\lambda_1=\varpi_3-\varpi_7$ or $\lambda_1=\varpi_5-2\varpi_7+\varpi_8$. Both are dominant for $A$. The simple roots of $A$ at which the labels of $\lambda_1$ and of $\lambda_6$ both vanish are $\alpha_4,\alpha_5$ for the first and $\alpha_3,\alpha_4$ for the second, so these two roots and their sum are the positive roots of $A$ in $\Phi_\lambda$. In both cases $\langle\delta,\lambda\rangle=(0,0)$, and $\delta$ pairs to $-1$ with $\alpha_4$ and is not in the span of the two simple roots. The component of $\Phi_\lambda$ that contains them has rank at least three, and it is the one of type $D_4$. The pairs at $\alpha_8$ are read off the labels. The coefficients of $\tilde\alpha$ are $(2,3,4,6,5,4,3,2)$, which gives $\langle\tilde\alpha,\lambda\rangle=(1,2)$ in both cases, and subtracting the pair at $\alpha_8$ gives the pair at $\tilde\alpha-\alpha_8$. In particular both elements are dominant for $H$, and no root of $H$ is in $\Phi_\lambda$. Being dominant and distinct, they lie in different classes, so they are the dominant elements of the two classes in which all three roots lie in the component of type $D_4$, the last two rows of the table.
\section{The minimal representation of the adjoint group of type \texorpdfstring{$D_4$}{D₄}}\label{sec:minimal-adjoint}
This appendix proves \cref{prop:minimal}, on the twisted Jacquet modules of the minimal representation $\Omega_{\min}$ of the adjoint group $L_1$. We realize $\Omega_{\min}$ as a subspace $\Xi$ of a degenerate principal series $I_1$ of $L_1$ (\cref{lem:minimal-image,lem:omega-xi}), show that it is unitarizable (\cref{lem:GK}) and find its character near the identity (\cref{lem:minimal-irreducible}), and from these we deduce part~(a); then we prove the vanishing of \cref{lem:GK-pairing}, which is used for the model on the cone (\cref{prop:cone}), define the character $\eta$ of $T_1$ that the model leaves undetermined, show that it is trivial on $T_1^d$ (\cref{lem:eta}), and prove part~(b). The field $k$, the character $\psi$, the form $\kappa$ and the groups $L_1$ and $T_1$ are those of \cref{sec:local}, and so are $b$, $d$ and $V_b$ in the statement of the proposition.

Let $(\mathsf{V},\mathsf{q})$ be a split quadratic space of dimension $8$ over $k$, with a hyperbolic basis $\mathsf{e}_{\pm i}$, $1\le i\le4$, in which the roots are those of the coordinates $e_1,\dots,e_4$ of \cref{ss:inducing}, and let $\mathsf{q}(x,y)$ be the polar form of $\mathsf{q}$, with $\mathsf{q}(\mathsf{e}_i,\mathsf{e}_{-j})=\delta_{ij}$ and $\mathsf{q}(\mathsf{e}_i,\mathsf{e}_j)=\mathsf{q}(\mathsf{e}_{-i},\mathsf{e}_{-j})=0$. Most of the proofs up to \cref{lem:GK-pairing} take place on $\mathrm{O}(\mathsf{V})$, and we set up the objects there. Let $R_1=M_1N_1$ be the stabilizer in $\mathrm{O}(\mathsf{V})$ of the line of $\mathsf{e}_1$, with $M_1=\GL_1\times\mathrm{O}(\mathsf{V}_1)$ for the orthogonal complement $\mathsf{V}_1$ of the plane of $\mathsf{e}_{\pm1}$. Its radical $N_1$ is abelian, with the roots $e_1\pm e_j$, $j=2,3,4$. For $s\in\C$ let $I(s)$ be the representation of $\mathrm{O}(\mathsf{V})$ induced with normalization from the character $(a,g)\mapsto|a|^s$ of $R_1$. We put $I=I(-1)$ and $I'=I(1)$, which is the contragredient of $I$. Let $w\in\mathrm{O}(\mathsf{V})$ exchange $\mathsf{e}_1$ and $\mathsf{e}_{-1}$ and fix $\mathsf{V}_1$. The element $w$ has determinant $-1$. Its product with the element of $\mathrm{O}(\mathsf{V}_1)$ that exchanges $\mathsf{e}_4$ and $\mathsf{e}_{-4}$ lies in $\mathrm{SO}(\mathsf{V})$, and the second factor lies in $M_1$, in the kernel of the inducing character; we call this product the representative of $w$ in $\mathrm{SO}(\mathsf{V})$. Let $K$ be the stabilizer in $\mathrm{O}(\mathsf{V})$ of the lattice spanned by the $\mathsf{e}_{\pm i}$, so that $\mathrm{O}(\mathsf{V})=R_1K$. Let $\mathcal{M}_s$ be the operator from $I(s)$ to $I(-s)$ given by the integral of $f(wn)$ over $n\in N_1$, for the measure that gives $N_1\cap K$ the volume $1$. The integral converges for $\Re s>2$, and $\mathcal{M}_s$ continues meromorphically in $s$.

The group $L_1$ is the quotient of the group of proper similitudes of $\mathsf{V}$ by its center, and the image of $\mathrm{SO}(\mathsf{V})$ in $L_1$ is a normal subgroup $L_1^0$ with finite abelian quotient. Let $R_1^{\mathrm{ad}}=M_1^{\mathrm{ad}}N_1$ be the stabilizer in $L_1$ of the line of $\mathsf{e}_1$; its radical is the image of $N_1$, with which we identify it. The character $2e_1$ of $T_1$ extends to a character $\nu$ of the Levi subgroup $M_1^{\mathrm{ad}}$, which generates the group of rational characters of $M_1^{\mathrm{ad}}$. On $M_1^{\mathrm{ad}}\cap L_1^0$, which is the image of $\GL_1\times\mathrm{SO}(\mathsf{V}_1)$, it is $(a,g)\mapsto a^2$. Let $I_1$ be the representation of $L_1$ induced with normalization from the character $|\nu|^{-1/2}$ of $R_1^{\mathrm{ad}}$. Its restriction to $\mathrm{SO}(\mathsf{V})$ is the restriction of $I$, since $L_1$, $\mathrm{O}(\mathsf{V})$ and $\mathrm{SO}(\mathsf{V})$ all act transitively on the isotropic lines. Let $\mathcal{M}_s^{\mathrm{ad}}$ be the operator given by the integral over $N_1$, formed with the image in $L_1$ of the representative of $w$ in $\mathrm{SO}(\mathsf{V})$, on the representation of $L_1$ induced with normalization from $|\nu|^{s/2}$, with values in the one induced from $|\nu|^{-s/2}$; \cref{lem:minimal-image}(a) says that it agrees with $\mathcal{M}_s$ on $\mathrm{SO}(\mathsf{V})$.

The \emph{Fourier--Jacobi functor} $\mathcal{F}$ of Gurevich and Kazhdan \cite[Definition~2.2]{GK25} is formed with the stabilizer in $\mathrm{O}(\mathsf{V})$ of the isotropic plane spanned by $\mathsf{e}_1$ and $\mathsf{e}_2$. The unipotent radical $\mathsf{W}$ of this stabilizer is a Heisenberg group, whose center $\mathsf{Z}$ is the root group of $\theta=e_1+e_2$, and its Levi subgroup contains $\SL_2(k)\times\mathrm{O}(\mathsf{V}_2)$ for a split quadratic space $\mathsf{V}_2$ of dimension $4$. The functor takes a smooth representation $\rho$ of $\mathrm{O}(\mathsf{V})$ to the space $\mathcal{F}(\rho)$ of homomorphisms, over $\mathsf{W}$, from the Weil representation $\omega_\psi$ of $\mathsf{W}$ with central character $\psi$ to the quotient $\rho_{\mathsf{Z},\psi}$ of $\rho$ on which $\mathsf{Z}$ acts by $\psi$; this space is a representation of $\SL_2(k)\times\mathrm{O}(\mathsf{V}_2)$. We use the functor twice. It takes $I$ to a principal series of $\SL_2(k)$, which gives $\mathcal{F}(\Xi)$ (\cref{lem:minimal-image}), and it is the test of minimality of Gan and Savin \cite[Definition~3.6(ii)]{GS05}, which we apply to the restriction of $\Xi$ to the spin group (\cref{lem:minimal-irreducible}).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:minimal-image}
\begin{enumerate}
\item The operators $\mathcal{M}_s$ and $\mathcal{M}_s^{\mathrm{ad}}$ are regular at $s=1$, and their values there are not zero on the unramified vector. We write $\mathcal{M}$ for the value of the first, the standard intertwining operator from $I'$ to $I$; on $\mathrm{SO}(\mathsf{V})$ the value of the second agrees with it.
\item As a representation of $\Spin(\mathsf{V})(k)$, and so also of $\mathrm{SO}(\mathsf{V})$ and of $\mathrm{O}(\mathsf{V})$, $I$ has length two, and for each of these groups its unique irreducible subrepresentation is the image $\Xi$ of $\mathcal{M}$. The Fourier--Jacobi functor of \cite[Definition~2.2]{GK25} takes $\Xi$ to the trivial representation of $\SL_2(k)$ of dimension one.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{The two operators.} Restriction of functions to $\mathrm{SO}(\mathsf{V})$ identifies the representation of $L_1$ induced from $|\nu|^{s/2}$ with $I(s)$, as representations of $\mathrm{SO}(\mathsf{V})$: the character $|\nu|^{s/2}$ restricts to $(a,g)\mapsto|a|^s$, and $L_1$, $\mathrm{O}(\mathsf{V})$ and $\mathrm{SO}(\mathsf{V})$ all act transitively on the isotropic lines. So, by the choice of the representative of $w$ in $\mathrm{SO}(\mathsf{V})$, the two integrals over $N_1$ agree for $\Re s>2$, that is, $\mathcal{M}_s^{\mathrm{ad}}$ agrees with $\mathcal{M}_s$ on $\mathrm{SO}(\mathsf{V})$, and so do their continuations. It suffices to prove (a) for the operator $\mathcal{M}_s$ from $I(s)$ to $I(-s)$.

\emph{The unramified vector.} At the element $(a,1)$ of $M_1$ the square root of the modulus of $R_1$ is $|a|^3$, since each of the six roots $e_1\pm e_j$ of $N_1$ takes the value $a$ there. Inducing in stages, we embed the restriction of $I(s)$ to $\mathrm{SO}(\mathsf{V})$ in the normalized principal series with the exponents $(s,-2,-1,0)$ in the coordinates $e_1,\dots,e_4$; the last three are those of the inverse square root of the modulus of the Borel subgroup of $\mathrm{SO}(\mathsf{V}_1)$. Number the simple roots $e_1-e_2$, $e_2-e_3$, $e_3-e_4$, $e_3+e_4$ from $1$ to $4$. The product of the reflections $1,2,3,4,2,1$ changes the signs of the first and the fourth coordinate, as the representative above does, and the values of the exponents on the coroots that occur at the six steps are
\[
r=s+2,\ s+1,\ s,\ s,\ s-1,\ s-2 .
\]
When the representatives of the six reflections are moved to the left, the composite of the six intertwining integrals of rank one becomes the integral over the product of the six root groups of $N_1$, which commute. So for $\Re s>2$ the operator $\mathcal{M}_s$ is this composite, and each factor is the intertwining integral of a group $\SL_2$ on a principal series whose exponent $r$ is in the list.

By \cite[Th\'eor\`eme~IV.1.1, and the definition of a rational operator on p.~277]{Wal03}, applied to $\mathrm{SO}(\mathsf{V})$, its parabolic subgroup $R_1\cap\mathrm{SO}(\mathsf{V})$ and the opposite one, and the trivial representation of $\GL_1\times\mathrm{SO}(\mathsf{V}_1)$, there is a non-zero Laurent polynomial $\Delta(q^{-s})$ such that $\Delta(q^{-s})\mathcal{M}_s$ takes every flat section to a finite combination of flat sections with Laurent polynomials in $q^{-s}$ as coefficients; the representative of $w$ in $\mathrm{SO}(\mathsf{V})$ lies in $K$, so translation by it preserves flat sections. This is the common denominator used below. On the unramified vector each factor of rank one is that of the formula of Gindikin and Karpelevich quoted in \cref{ss:eisenstein} before \eqref{eq:GK}, with $q^{-r}$ in the place of $z_\beta$: it is $\zeta(r)/\zeta(r+1)$, where $\zeta(r)=(1-q^{-r})^{-1}$. Hence $\mathcal{M}_s$ multiplies the unramified vector by
\[
c(s)=\prod_r\frac{\zeta(r)}{\zeta(r+1)}=\frac{\zeta(s-2)\zeta(s)}{\zeta(s+3)\zeta(s+1)},\qquad c(1)=-\frac{(q+1)^2(q^2+1)}{q^5}.
\]

\emph{Regularity at $s=1$.} The group $R_1$ has three orbits on the isotropic lines of $\mathsf{V}$: the line of $\mathsf{e}_1$, which is closed, the other lines orthogonal to $\mathsf{e}_1$, and the lines not orthogonal to $\mathsf{e}_1$, which form the open orbit. The sections supported on the open orbit, and those supported on its union with the middle orbit, filter $I(s)$, and the three quotients are the spaces of sections with compact support on the three orbits \cite[1.8 and~1.16]{BZ76}. We find the action of $(a,1)$ on the coinvariants of $N_1$ in each quotient. Write a section $f$ as a function $\tilde f$ of the isotropic vector $\mathsf{v}=g^{-1}\mathsf{e}_1$, so that $\tilde f(t\mathsf{v})=|t|^{-3-s}\tilde f(\mathsf{v})$ for $t\in k^\times$ and a group element $g$ takes $\tilde f$ to $\tilde f(g^{-1}\mathsf{v})$. On the line of $\mathsf{e}_1$ the group $N_1$ acts trivially and $(a,1)$ acts by $|a|^{3+s}$. On the middle orbit write $\mathsf{v}=y+t\,\mathsf{e}_1$, with $t\in k$ and with a non-zero isotropic vector $y$ of $\mathsf{V}_1$ chosen locally on its line. An element of $N_1$ translates $t$ by its pairing with $y$, which takes all values in $k$, and $(a,1)$ replaces $t$ by $t/a$. On the open orbit $N_1$ translates the variable $n$ of $f(wn)$, and $wn\,(a,1)=(a,1)^{-1}w\,(n/a)$, where $n/a$ is the conjugate of $n$ by $(a,1)^{-1}$, because $w$ inverts $(a,1)$ and $(a,1)$ scales $N_1$ by $a$. The coinvariants of $N_1$ are given by integration, over $N_1$ on the open orbit and over $t$, fiber by fiber, on the middle orbit \cite[1.14, 2.35(b) and~2.36]{BZ76}. The substitutions
\[
\int_k\phi(t/a)\,dt=|a|\int_k\phi(t)\,dt,\qquad|a|^{-3-s}\int_{N_1}\phi(n/a)\,dn=|a|^{3-s}\int_{N_1}\phi(n)\,dn
\]
show that $(a,1)$ acts on them by $|a|$ on the middle orbit and by $|a|^{3-s}$ on the open orbit.

Suppose that $\mathcal{M}_s$ has a pole at $s=1$. By the common denominator it has a leading coefficient $\Theta$ there on all of $I'$, a non-zero intertwining operator from $I'$ to $I$. The linear form $f\mapsto(\Theta f)(1)$ on $I'$ is not zero, since its values on the translates of $f$ are the values of $\Theta f$. It is invariant under $N_1$, and $(a,1)$ multiplies it by $|a|^2$, as it does $f\mapsto f(1)$ on $I$. It vanishes on the sections supported on the open orbit: for these $n\mapsto f(wn)$ is a function of compact support on $N_1$, which we can keep fixed as $s$ varies, and its integral has no pole. So it is a non-zero form on the coinvariants of $N_1$ in the quotient of $I'$ by these sections. By the above, with $s=1$, these coinvariants have a filtration with two quotients, on which $(a,1)$ acts by $|a|$ and by $|a|^4$, and neither is $|a|^2$. This contradiction shows that $\mathcal{M}_s$ is regular at $s=1$. Its value there is the standard intertwining operator $\mathcal{M}$ from $I'$ to $I$, and it multiplies the unramified vector by $c(1)\ne0$.

(b) The groups $\mathsf{W}$ and $\mathsf{Z}$ are products of root groups, on which the covering $\Spin(\mathsf{V})(k)\to\mathrm{SO}(\mathsf{V})$ is an isomorphism. So $\mathcal{F}$ is defined in the same way for a smooth representation $\rho$ of $\Spin(\mathsf{V})(k)$, and for such a representation, as for those of $\mathrm{O}(\mathsf{V})$,
\[
\mathcal{F}(\rho)=\operatorname{Hom}_{\mathsf{W}}(\omega_\psi,\rho_{\mathsf{Z},\psi}),\qquad \rho_{\mathsf{Z},\psi}\cong\omega_\psi\otimes\mathcal{F}(\rho)
\]
\cite[Definition~2.2]{GK25}, \cite[Section~3.5]{GS05}. By this decomposition and the exactness of $\rho\mapsto \rho_{\mathsf{Z},\psi}$ \cite[2.35(b)]{BZ76}, the functor $\mathcal{F}$ is exact.

\emph{Length and the subrepresentation.} As a representation of $\Spin(\mathsf{V})(k)$, $I$ is the degenerate principal series $I(-1)$ of Weissman \cite[Definition~4.2.1]{Wei03} for $Q$ the parabolic subgroup over $R_1$ \cite[Section~1.4(2)]{Wei03}: his character $\chi$ is $(a,1)\mapsto|a|$, since the half-sum of the roots of $N_1$ is $3e_1$ and pairs to $3$ with $e_1-e_2$, and $\mathrm{SO}(\mathsf{V})$ is the product of $R_1\cap\mathrm{SO}(\mathsf{V})$ and of the image of $\Spin(\mathsf{V})(k)$. Its reducibility points are $\pm1$ and $\pm3$ \cite[Proposition~5.2.2 and Table~5.2.3]{Wei03}. So $I$ has length two and a unique irreducible subrepresentation $\Xi_0$, which contains the unramified vector $f$ of $I$ \cite[Corollary~5.1.2 and Proposition~6.3.1]{Wei03}; for $\mathrm{SO}(\mathsf{V})$ and $\mathrm{O}(\mathsf{V})$ see also \cite[Propositions~5.1(2) and~3.2(2)]{BJ03}. The subspace $\Xi_0$ is stable under $\mathrm{O}(\mathsf{V})$, which normalizes the image of $\Spin(\mathsf{V})(k)$, so $I$ has length two under each of the three groups, and $\Xi_0$ is its unique irreducible subrepresentation under each, since a non-zero subrepresentation under $\mathrm{SO}(\mathsf{V})$ or $\mathrm{O}(\mathsf{V})$ contains an irreducible one under $\Spin(\mathsf{V})(k)$. The pairing $\langle f',f''\rangle=\int_Kf'f''$ identifies $I'$ with the contragredient of $I$, so the orthogonal of $\Xi_0$ is the unique maximal proper subrepresentation of $I'$. The unramified vector $f'$ of $I'$ is not in it, since $\langle f',f\rangle=1$, so $f'$ generates $I'$, and the image of $\mathcal{M}$ is generated by $\mathcal{M}f'=c(1)f$, a non-zero vector of $\Xi_0$. Hence $\Xi=\Xi_0$.

\emph{The functor on $\Xi$.} The representations $\Xi$ and $I/\Xi$ of $\Spin(\mathsf{V})(k)$ are irreducible and not of dimension one: this group has no non-trivial character, and the trivial representation is a subquotient of Weissman's $I(s)$ only for $s=\pm3$ \cite[proof of Lemma~5.1.1]{Wei03}. So $\mathcal{F}$ vanishes on neither \cite[Corollary~6.1.4]{Wei03}, and by exactness $\mathcal{F}(\Xi)$ is a subrepresentation of $\mathcal{F}(I)=\Sigma_{-1}$ other than $0$ and $\Sigma_{-1}$, where $\Sigma_{-1}$ is the normalized principal series of $\SL_2(k)$ induced from $|\cdot|^{-1}$ \cite[Proposition~2.3(3), with $2n=8$ and $\chi_K=1$]{GK25}. The only such subrepresentation is the line of constants, since $\Sigma_{-1}$ has length two and the constants are its unique irreducible subrepresentation \cite[p.~105, after the proof of Proposition~2.1]{GK25}. So $\mathcal{F}(\Xi)$ is the line of constants.
\end{proof}

Restriction to $\mathrm{SO}(\mathsf{V})$ identifies $I_1$ with $I$, as we saw, and from now on $\Xi$ is also the corresponding subspace of $I_1$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:omega-xi}
The subspace $\Xi$ of $I_1$ is stable under $L_1$ and irreducible under $\Spin(\mathsf{V})(k)$, $\mathrm{SO}(\mathsf{V})$ and $L_1$, and $\Omega_{\min}=\Xi\subset I_1$.
\end{lemma}

\begin{proof}
By \cref{lem:minimal-image}(a) the subspace $\Xi$ of $I_1$ is the image of the value at $s=1$ of the operator $\mathcal{M}_s^{\mathrm{ad}}$, which commutes with $L_1$ and is not zero on the unramified vector. So $\Xi$ is stable under $L_1$, and it contains the unramified vector of $I_1$. By \cref{lem:minimal-image}(b) it is irreducible under $\Spin(\mathsf{V})(k)$, whose image in $\mathrm{SO}(\mathsf{V})$ is an open normal subgroup of finite index; hence it is irreducible under $\mathrm{SO}(\mathsf{V})$, and under $L_1$, which contains the image $L_1^0$ of $\mathrm{SO}(\mathsf{V})$.

The Satake class of $\Xi$, the unramified constituent of $I_1$, is, in the convention of \cref{ss:group}, the value at $q$ of the sum of $e_1$, for the character $|\nu|^{-1/2}$, and of $2e_2+e_3$, for the inverse square root of the modulus of the Borel subgroup of the Levi subgroup. This sum lies in the root lattice, and
\[
e_1+(2e_2+e_3)=(1,2,1,0)\ \sim\ (2,1,1,0)=\mu_1,
\]
the conjugacy being the exchange of the first two coordinates. So $\Omega_{\min}=\Xi\subset I_1$.
\end{proof}

\needspace{8\baselineskip}
\begin{lemma}\label{lem:GK}
The representation $\Xi$ of $\mathrm{O}(\mathsf{V})$ is unitarizable, and so is its restriction to $\Spin(\mathsf{V})(k)$.
\end{lemma}

\begin{proof}
The group $\Spin(\mathsf{V})$ is the split simply connected group of type $D_4$ over $k$. Let $\pi_{\mathrm{GS}}$ be the irreducible representation of $\Spin(\mathsf{V})(k)$ whose space of vectors fixed by an Iwahori subgroup is the reflection representation of the affine Hecke algebra \cite[Section~7.1]{GS05}. It is unitarizable \cite[Theorem~12.3, p.~88]{GS05}, and it is unramified \cite[Corollary~7.4]{GS05}. By \cite[Section~7.5 and Proposition~7.6]{GS05} it has the exponent $\chi$ with $\chi\circ\alpha^\vee=|\cdot|^{-n_\alpha}$ at the simple roots $\alpha$, where $n_\alpha=0$ for $\alpha=e_2-e_3$, the root adjacent to the three others, and $n_\alpha=1$ for the three others; in the coordinates $e_1,\dots,e_4$ this is the exponent $(-2,-1,-1,0)$. These exponents are normalized \cite[Section~6.5]{GS05}, so by Frobenius reciprocity $\pi_{\mathrm{GS}}$ is a subrepresentation of the normalized principal series with this exponent.

By the proof of \cref{lem:minimal-image}(a), the restriction of $I$ to $\mathrm{SO}(\mathsf{V})$ is a subrepresentation of the normalized principal series with the exponent $(-1,-2,-1,0)$. The spinor norm is already surjective on the split torus, so $\mathrm{SO}(\mathsf{V})$ is the product of its Borel subgroup and of the image of $\Spin(\mathsf{V})(k)$, and the restriction of this principal series to $\Spin(\mathsf{V})(k)$ is the principal series with the same exponent. The restriction of $\Xi$ is irreducible by \cref{lem:minimal-image}(b), and it is a subrepresentation of the latter. The exponents $(-1,-2,-1,0)$ and $(-2,-1,-1,0)$ are conjugate under the Weyl group.

Let $K_0$ be the hyperspecial subgroup of $\Spin(\mathsf{V})(k)$ whose image fixes the lattice spanned by the $\mathsf{e}_{\pm i}$. It fixes the unramified vector of $I$, which lies in $\Xi$ by \cref{lem:minimal-image}(a). The subspace $\Xi$ is stable under $L_1$ (\cref{lem:omega-xi}). So for $z\in T_1(k)$, acting on $\Spin(\mathsf{V})(k)$ by conjugation, the restriction of $\Xi$ has a non-zero vector fixed by $zK_0z^{-1}$. These groups are the stabilizers of the hyperspecial vertices of the apartment of the split torus, on which $T_1(k)$ acts by translations through the coweight lattice, and every hyperspecial vertex of the building is conjugate to one of these under $\Spin(\mathsf{V})(k)$. So $\pi_{\mathrm{GS}}$, which has a non-zero vector fixed by some hyperspecial subgroup, has one fixed by some $K'=zK_0z^{-1}$, and so does the restriction of $\Xi$. An irreducible representation with a non-zero vector fixed by $K'$ is determined by the character by which the spherical Hecke algebra of $K'$ acts on that vector, and for a subquotient of an unramified principal series this character depends only on the orbit of the exponent under the Weyl group, by the Satake isomorphism. Hence the restriction of $\Xi$ is isomorphic to $\pi_{\mathrm{GS}}$, and it is unitarizable.

A positive definite invariant Hermitian form on the restriction of $\Xi$ is unique up to a positive factor, since this restriction is irreducible and admissible. The image of $\Spin(\mathsf{V})(k)$ in $\mathrm{O}(\mathsf{V})$ is a normal subgroup of finite index, the kernel of the spinor norm on $\mathrm{SO}(\mathsf{V})$. So each $g\in\mathrm{O}(\mathsf{V})$ multiplies the form by a positive factor $c(g)$, and $c$ is a homomorphism to the positive reals that is trivial on a subgroup of finite index, hence trivial. So the form is invariant under $\mathrm{O}(\mathsf{V})$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:minimal-irreducible}
The character of $\Xi$ on $\mathrm{SO}(\mathsf{V})$ near the identity is a combination of the Fourier transform of the invariant measure of the minimal orbit and of a constant.
\end{lemma}

\begin{proof}
We restrict $\Xi$ to $\Spin(\mathsf{V})(k)$. It is irreducible there by \cref{lem:minimal-image}(b), and the functor $\mathcal{F}$ is formed there with the same groups $\mathsf{W}$ and $\mathsf{Z}$, as in the proof of \cref{lem:minimal-image}(b), so $\mathcal{F}(\Xi)$ is still a line.

In $\Spin(\mathsf{V})$ the stabilizer of the plane of $\mathsf{e}_1$ and $\mathsf{e}_2$ is the Heisenberg parabolic subgroup, and the derived group of its Levi subgroup is a product of three copies of $\SL_2$, for the three outer nodes of the diagram of $D_4$. It acts trivially on the line $\mathcal{F}(\Xi)$, since $\SL_2(k)$ is generated by its root groups and their elements are commutators. So the restriction of $\Xi$ is minimal in the sense of \cite[Definition~3.6(ii)]{GS05}. The split simply connected group of type $D_4$ satisfies the hypotheses \textup{(H0)}--\textup{(H3)} of Gan and Savin \cite[Sections~3.2, 3.3 and~6.1]{GS05}, the residue characteristic is odd, and the restriction of $\Xi$ is unitarizable by \cref{lem:GK}. So \cite[Proposition~3.7]{GS05} applies: near the identity the character of this restriction is a combination of the Fourier transform of the invariant measure of the minimal orbit, which is a single orbit over $k$ \cite[Section~3.2, after \textup{(H1)}]{GS05}, and of a constant. The covering $\Spin(\mathsf{V})(k)\to\mathrm{SO}(\mathsf{V})$ is an isomorphism near the identity, and for Haar measures that match there a function supported near the identity and the corresponding function on $\Spin(\mathsf{V})(k)$ give the same operator on $\Xi$, with the same trace. This gives the character of $\Xi$ on $\mathrm{SO}(\mathsf{V})$ near the identity.
\end{proof}

\begin{proof}[Proof of \cref{prop:minimal}(a)]
The homomorphism $\mathrm{SO}(\mathsf{V})\to L_1$ is an isomorphism near the identity, so by \cref{lem:omega-xi,lem:minimal-irreducible} the character of $\Omega_{\min}$ near the identity is a combination of the Fourier transform of the measure of the minimal orbit and of a constant. For the form $\kappa$ and the character $\psi$, the nilpotent orbits that occur in the character expansion of $\Omega_{\min}$ lie in the union of $\{0\}$ and of the minimal orbit of $\mathfrak{l}_1(\bar k)$. We apply the results of M\oe glin and Waldspurger \cite{MW87} to the pair $(d,b)$ (their $f$, $\varphi$ and $\mathrm{tr}$ are $d$, $b$ and $\kappa$). Their hypotheses hold: $\operatorname{Ad}(b(s))d=s^{-2}d$ because $d$ has degree $-2$, and $\psi$ may be taken unramified, as in \cite[I.1]{MW87}, since a change of $\psi$ replaces $d$ by a multiple $td$ with $t\in k^\times$, which changes neither $b$ nor the orbit of $d$ over $\bar k$. Since $b$ is even, it has no weight $1$ on $\mathfrak{l}_1$, so the three unipotent groups attached to the pair in \cite{MW87} are all equal to $V_b$, the character is $\psi_d$, and the space of degenerate Whittaker coinvariants of the pair is $(\Omega_{\min})_{V_b,\psi_d}$. If it is non-zero, the orbit of $d$ under $L_1$ belongs to the set of orbits that carry such coinvariants. The nilpotent orbits of $L_1$ are finite in number, so the orbit of $d$ lies in the closure of an orbit that is maximal in this set, and by \cite[Th\'eor\`eme~I.16]{MW87} the maximal orbits of this set are the maximal orbits of the character expansion. The closure of an orbit in the topology of $k$ lies in its Zariski closure. So $d=0$ or $d$ belongs to the minimal orbit of $\mathfrak{l}_1(\bar k)$.
\end{proof}

Let $\bar N_1$ be the unipotent radical of the stabilizer of the line of $\mathsf{e}_{-1}$. As in \cite[Section~1.1]{GK25}, we identify $\bar N_1$ with $\mathsf{V}_1$ by sending $\bar n$ to the component of $\bar n\,\mathsf{e}_1$ in $\mathsf{V}_1$, and we write $\bar n_u$ for the element that corresponds to $u\in\mathsf{V}_1$. We let $\langle n,u\rangle$ be the value of the Killing form of $\mathfrak{so}(\mathsf{V})$ at $(\log n,\log\bar n_u)$; this is a perfect pairing of $N_1$ with $\mathsf{V}_1$, invariant under $\mathrm{O}(\mathsf{V}_1)$. For $u\in\mathsf{V}_1$ let $\Psi_u(n)=\psi(\langle n,u\rangle)$.

\begin{lemma}\label{lem:GK-pairing}
Let $f\in\Xi$, and let $\phi$ be a locally constant function of compact support on $N_1$ such that $\hat\phi(u)=\int_{N_1}\phi(n)\Psi_u(n)^{-1}\,dn$ vanishes at every isotropic vector $u$ of $\mathsf{V}_1$, zero included. Then $\int_{N_1}f(wn)\phi(n)\,dn=0$.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~2.11(b)]{GK25}. The function $\hat\phi$ is locally constant with compact support, and its support $\Upsilon$ consists of anisotropic vectors.

Let $u\in\Upsilon$. We show that the space of coinvariants of $\Xi$ for $N_1$ and $\Psi_{-u}$ is zero. Let $b$ be the cocharacter of $T_1$ that pairs to $2$ with $e_1$ and to $0$ with $e_2,e_3,e_4$. Its values on the roots are even, $(\mathfrak{l}_1)^b_{\ge2}$ is the sum of the root spaces of the roots $e_1\pm e_j$, so that $V_b=N_1$, and $(\mathfrak{l}_1)^b_{-2}=\Lie\bar N_1$. The form $\kappa$ pairs $\Lie N_1$ and $\Lie\bar N_1$ perfectly, and on $\mathfrak{l}_1$ it is a multiple of the Killing form by an element of $k^\times$. So $\Psi_{-u}=\psi_d$ with $d=cY_u$ for some $c\in k^\times$, where $Y_u=\log\bar n_u$. In $\mathfrak{so}(\mathsf{V})$ this is the operator
\[
Y_u\colon x\mapsto \mathsf{q}(\mathsf{e}_{-1},x)\,u-\mathsf{q}(u,x)\,\mathsf{e}_{-1}:
\]
it lies in $\Lie\bar N_1$, since it kills $\mathsf{e}_{-1}$ and maps $\mathsf{V}_1$ to the line of $\mathsf{e}_{-1}$, and $\exp(Y_u)\,\mathsf{e}_1=\mathsf{e}_1+u-\tfrac12\mathsf{q}(u,u)\,\mathsf{e}_{-1}$. Its square is $x\mapsto-\mathsf{q}(u,u)\,\mathsf{q}(\mathsf{e}_{-1},x)\,\mathsf{e}_{-1}$, which is not zero because $u$ is anisotropic. The minimal non-zero nilpotent orbit of $\mathfrak{l}_1(\bar k)$ is the orbit, under the image of $\mathrm{SO}(\mathsf{V})(\bar k)$, of the root vector $x\mapsto\mathsf{q}(\mathsf{e}_2,x)\,\mathsf{e}_1-\mathsf{q}(\mathsf{e}_1,x)\,\mathsf{e}_2$ of the highest root $e_1+e_2$, whose square is zero because $\mathsf{e}_1$ and $\mathsf{e}_2$ span an isotropic plane; so every element of this orbit has square zero. Hence $d$ is neither zero nor in the minimal orbit, and $(\Omega_{\min})_{N_1,\psi_d}=0$ by \cref{prop:minimal}(a). This is the space of coinvariants of $\Xi$ for $N_1$ and $\Psi_{-u}$, since $\Omega_{\min}=\Xi\subset I_1$ (\cref{lem:omega-xi}) and $N_1\subset\mathrm{SO}(\mathsf{V})$ acts in the same way on $I_1$ and on $I$.

Thus $f$ is a finite sum of terms $n_if_i-\Psi_{-u}(n_i)f_i$ with $n_i\in N_1$ and $f_i\in\Xi$, where $n_if_i$ is the right translate of $f_i$ by $n_i$. The same expression serves for every $u'$ with $\Psi_{u'}(n_i)=\Psi_u(n_i)$ for all $i$, and these $u'$ form a neighborhood of $u$. Finitely many of these neighborhoods cover $\Upsilon$. Let $N_c$ be a compact open subgroup of $N_1$ that contains the support of $\phi$ and all the elements $n_i$ of these finitely many expressions. For $u\in\Upsilon$ the integral of $f(wn)\Psi_u(n)$ over $N_c$ is zero: for a term of the expression that serves for $u$, the substitution $n\mapsto nn_i^{-1}$ in $N_c$ gives $\int_{N_c}f_i(wnn_i)\Psi_u(n)\,dn=\Psi_{-u}(n_i)\int_{N_c}f_i(wn)\Psi_u(n)\,dn$. By Fourier inversion $\phi(n)=\int_{\Upsilon}\hat\phi(u)\Psi_u(n)\,du$ for the dual measure, so
\[
\int_{N_1}f(wn)\phi(n)\,dn=\int_{\Upsilon}\hat\phi(u)\int_{N_c}f(wn)\Psi_u(n)\,dn\,du=0. \qedhere
\]
\end{proof}

\needspace{6\baselineskip}
\begin{proposition}[Savin {\cite[Theorem~6.5]{Sav94}}; Gurevich and Kazhdan {\cite[Theorem~1.2 and~(1.1)]{GK25}}]\label{prop:cone}
Let $\mathsf{C}_0$ be the set of non-zero isotropic vectors of $\mathsf{V}_1$. The restriction of $\Xi$ to $R_1$ has a model on a space $\mathcal{S}$ of locally constant functions $f(y)$ on $\mathsf{C}_0$, with the following properties.
\begin{enumerate}
\item The space $\mathcal{S}$ contains the space $\mathcal{S}_c$ of the locally constant functions of compact support on $\mathsf{C}_0$.
\item An element $n\in N_1$ acts by multiplication by $\Psi_{-y}(n)=\psi(-\langle n,y\rangle)$.
\item An element $(a,g)$ of $\GL_1\times\mathrm{O}(\mathsf{V}_1)$ acts by $f\mapsto|a|^2f(a\,yg)$, where $y\mapsto yg$ is the right action of $\mathrm{O}(\mathsf{V}_1)$ on $\mathsf{V}_1$ with $\langle gng^{-1},y\rangle=\langle n,yg\rangle$.
\item The vectors $nf-f$ with $n\in N_1$ and $f\in\mathcal{S}$ span $\mathcal{S}_c$, so $\mathcal{S}/\mathcal{S}_c$ is the Jacquet module of $\Xi$ along $N_1$, and $N_1$ acts trivially on it.
\end{enumerate}
\end{proposition}

\begin{proof}
This is \cite[Theorem~1.2 and~(1.1)]{GK25} with $n=3$ and $\chi_K=1$; part~(d) is the last step of their proof of Theorem~1.2(3) \cite[p.~110]{GK25}. Two inputs of that proof are supplied here by other arguments: unitarizability, by \cref{lem:GK}, and the vanishing of \cite[Lemma~2.11(b)]{GK25}, by \cref{lem:GK-pairing}.

In detail, the proof \cite[Section~2.3]{GK25} uses three facts about the representation. The first is that it is the unique irreducible subrepresentation of the degenerate principal series and the image of the intertwining operator from its contragredient, whose kernel is therefore the unique irreducible subrepresentation of the latter; for $\Xi$ this is \cref{lem:minimal-image}(b). The second is unitarizability \cite[Proposition~2.4(1)]{GK25}, which enters at one place, the proof of their Lemma~2.11(a), where with the theorem of Howe and Moore it excludes non-zero vectors fixed by $N_1$. For it we use \cref{lem:GK}, which rests on \cite[Theorem~12.3]{GS05}, because for the trivial character the intertwining integral, which their proof of unitarizability uses for $0\le s\le1$, has a pole at $s=0$, the factor $\zeta(s)$ of $c(s)$ in the proof of \cref{lem:minimal-image}(a); and we apply the theorem of Howe and Moore to the restriction of $\Xi$ to $\Spin(\mathsf{V})(k)$, which is irreducible by \cref{lem:minimal-image}(b). The third is the vanishing of their Lemma~2.11(b). For it we use \cref{lem:GK-pairing}, with $n\mapsto f(wn)$ for the restriction of $f\in\Xi$ to the open cell and $\phi$ the conjugate of their test function; in its proof the compact open subgroup of $N_1$ is chosen after the finitely many expressions of $f$ that serve for the support of $\hat\phi$, and the vanishing of the coinvariants for the anisotropic characters, which they deduce from minimality \cite[Proposition~2.4(2)]{GK25}, is a case of \cref{prop:minimal}(a). The rest of their proof uses no other property of the representation than its smoothness, and applies as written.
\end{proof}

The character $\eta$ of $T_1$ is defined as follows. For any $z\in T_1$ let $R(z)$ be the operator $f\mapsto|\nu(z)|\,f(y\cdot z)$ on functions on $\mathsf{C}_0$, where $y\cdot z$ is the linear action of $z$ on $\mathsf{V}_1$ dual to its action on $N_1$. It agrees with the action of \cref{prop:cone} when $z$ lies in the image $L_1^0$ of $\mathrm{SO}(\mathsf{V})$. The operator $\Omega_{\min}(z)$ preserves $\mathcal{S}_c$, which is the kernel of the projection to the Jacquet module along $N_1$. On $\mathcal{S}_c$, the operator $\Omega_{\min}(z)R(z)^{-1}$ commutes with $N_1$, hence with multiplication by locally constant functions, so it is multiplication by a function, and it commutes with $\GL_1\times\mathrm{SO}(\mathsf{V}_1)$, so this function is a constant $\eta(z)$. The map $\eta$ is a character of $T_1$, trivial on $T_1\cap L_1^0$, hence of finite order.

Let $\gamma=e_1-e_2$, let $d$ be a non-zero vector in the root space of $-\gamma$, and let $T_1^d$ be the group of the elements of $T_1$ that fix $d$. The neutral element of $d$ is $\gamma^\vee$, and its eigenvalues on $\mathfrak{l}_1$ are $0$, $\pm1$, $\pm2$, with $(\mathfrak{l}_1)^{\gamma^\vee}_2$ the root space $\mathfrak{l}_\gamma$ and $(\mathfrak{l}_1)^{\gamma^\vee}_1$ the sum $\mathfrak{w}$ of the root spaces of the roots $\beta$ of $L_1$ with $\langle\beta,\gamma^\vee\rangle=1$, of dimension $8$. Let $\mathfrak{w}_0=\mathfrak{w}\cap\Lie N_1$ be the sum of the root spaces of $e_1\pm e_3$ and $e_1\pm e_4$, a Lagrangian subspace of $\mathfrak{w}$ for the form $\kappa(d,[\cdot,\cdot])$, and $V_0=\exp(\mathfrak{l}_\gamma\oplus\mathfrak{w}_0)$. It is the subgroup of $N_1$ on which the coordinate of the root $e_1+e_2$ vanishes.

The next lemma shows that $\eta$ is trivial on $T_1^d$. The idea is that a character of finite order with positive values is trivial, and that the values of $\eta$ on $T_1^d$ are seen to be positive on $I_1$, where $T_1^d$ acts on a twisted Jacquet module through positive characters.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:eta}
The space $(\Omega_{\min})_{V_0,\psi_d}$ is a line. The character $\eta$ is trivial on $T_1^d$, and an element $z$ of $T_1^d$ acts on this line by
\begin{equation}\label{eq:w0}
|\nu(z)|=|2e_1(z)|=|\det(\operatorname{Ad}(z)|\mathfrak{w}_0)|^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
The characters $\Psi_{-y}$ of $N_1$ that restrict to $\psi_d$ on $V_0$ are those of the vectors $y$ in one coset of the annihilator of $V_0$ in $\mathsf{V}_1$. This annihilator is the line of one of the basis vectors $\mathsf{e}_{\pm2}$, and the coset does not contain $0$, because $\psi_d$ is not trivial. It contains exactly one isotropic vector $y_d$, a multiple of the other of the two vectors $\mathsf{e}_{\pm2}$. Hence $(\mathcal{S}_c)_{V_0,\psi_d}$ is the line of values at $y_d$. Since $\psi_d$ is non-trivial on $V_0$ and $N_1$ acts trivially on $\mathcal{S}/\mathcal{S}_c$, we get that $(\Omega_{\min})_{V_0,\psi_d}$ is a line, on which the evaluation $f\mapsto f(y_d)$ is an isomorphism, and that it equals the twisted Jacquet module along $N_1$ for the character $\Psi_{-y_d}$.

Let $z\in T_1^d$. We claim that $\eta(z)>0$. Then $\eta$, which has finite order, is trivial on $T_1^d$, and since $y_d\cdot z=y_d$, the element $z$ acts on the line by $|\nu(z)|=|2e_1(z)|$. This is \eqref{eq:w0}, since the roots of $\mathfrak{w}_0$ add up to $4e_1$.

To prove the claim we compute the twisted Jacquet module of $I_1$ along $N_1$, for the character $\Psi_{-y_d}$, as a representation of $T_1^d$. The three orbits of $R_1^{\mathrm{ad}}$ on the isotropic lines of $\mathsf{V}$ give the filtration of $I_1$ used in the proof of \cref{lem:minimal-image}(a), whose three quotients are the spaces of sections with compact support on the orbits. The open orbit is one free orbit of $N_1$. The orbits are stable under $N_1T_1$, and so is the filtration.

\emph{The closed orbit and the open orbit.} On the quotient at the closed orbit, the line of $\mathsf{e}_1$, the group $N_1$ acts trivially and the twisted Jacquet module vanishes. The quotient on the open orbit is the space of locally constant functions of compact support on $N_1$, and its twisted Jacquet module is a line, given by integration against $\Psi_{-y_d}^{-1}$.

\emph{The middle orbit.} The lines of the middle orbit are spanned by the vectors $y+t\,\mathsf{e}_1$ with $y\in\mathsf{C}_0$ and $t\in k$. They are fibered over the set of lines in $\mathsf{C}_0$, the group $N_1$ preserves the fibers, and it acts on the fiber of $y$ by translations of $t$ by a fixed non-zero multiple of $\langle n,y\rangle$. So the twisted Jacquet module of the functions on one fiber vanishes unless $y$ is proportional to $y_d$, when it is a line, given by integration against a character of $t$. The functions on the middle orbit form a sheaf over the set of lines in $\mathsf{C}_0$, whose stalks are the spaces of functions on the fibers \cite[1.14 and the example after it]{BZ76}, and taking twisted coinvariants under $N_1$ commutes with taking stalks \cite[2.36]{BZ76}. The twisted Jacquet module of the quotient on the middle orbit is this line.

\emph{The action of $T_1^d$.} An element $z\in T_1^d$ fixes the base points of the open orbit and of this fiber, and it acts on the functions on $N_1$ and on the fiber by a linear substitution, multiplied by the value of the positive character $|\nu|^{-1/2}\delta_{R_1^{\mathrm{ad}}}^{1/2}$ at an element of $T_1$. It multiplies the two integrals by positive numbers. Hence $T_1^d$ acts by positive characters on the two lines that compose the twisted Jacquet module of $I_1$, and on its subquotient, the line of $\Omega_{\min}$. On that line $z$ acts by $\eta(z)|\nu(z)|$. This proves the claim.
\end{proof}

\begin{proof}[Proof of \cref{prop:minimal}(b)]
The Weyl group of $L_1$ is transitive on the roots and has representatives in $L_1$, so we may assume $\gamma=e_1-e_2$. Then $\mathfrak{w}$, $\mathfrak{w}_0$ and $V_0$ are those of \cref{lem:eta}, and by that lemma $(\Omega_{\min})_{V_0,\psi_d}$ is a line on which $T_1^d$ acts by \eqref{eq:w0}.

Let $\mathfrak{h}=\mathfrak{w}\oplus\mathfrak{l}_\gamma$. The group $\exp\mathfrak{h}$ is a Heisenberg group with center $\exp\mathfrak{l}_\gamma$, the form on $\mathfrak{w}$ being $\kappa(d,[\cdot,\cdot])$, and $T_1^d$ preserves this form. Let $\Omega_\psi$ be the quotient of $\Omega_{\min}$ on which the center acts by $\psi_d$. By the theorem of Stone and von Neumann it is a multiple of the irreducible representation $\omega_\psi$ of $\exp\mathfrak{h}$ with this central character. For a Lagrangian subspace $\mathfrak{m}$ of $\mathfrak{w}$ the coinvariants of $\exp\mathfrak{m}$ in $\omega_\psi$ form a line. The dimension of $(\Omega_{\min})_{\exp(\mathfrak{m}\oplus\mathfrak{l}_\gamma),\psi_d}$ does not depend on $\mathfrak{m}$, and it is one by the case $\mathfrak{m}=\mathfrak{w}_0$. If $\mathfrak{m}$ and $\mathfrak{m}'$ are Lagrangian subspaces that are sums of root spaces, and $\lambda$ is a non-zero linear form on $\Omega_\psi$ invariant under $\exp\mathfrak{m}$, then
\[
\lambda'(\xi)=\int_{\mathfrak{m}'/(\mathfrak{m}\cap\mathfrak{m}')}\lambda\bigl(\Omega_\psi(\exp Y)\xi\bigr)\,dY
\]
is a non-zero linear form invariant under $\exp\mathfrak{m}'$. In a Schr\"odinger model of $\omega_\psi$ this is a partial Fourier transform, and the integrand has compact support. If $z\in T_1^d$ multiplies $\lambda$ by a scalar, for the action $(z\lambda)(\xi)=\lambda(\Omega_\psi(z)^{-1}\xi)$ on linear forms, the substitution $Y\mapsto\operatorname{Ad}(z)Y$ shows that it multiplies $\lambda'$ by the same scalar times $|\det(\operatorname{Ad}(z)|\mathfrak{m}'/(\mathfrak{m}\cap\mathfrak{m}'))|^{-1}$. The spaces $\mathfrak{m}'/(\mathfrak{m}\cap\mathfrak{m}')$ and $\mathfrak{m}/(\mathfrak{m}\cap\mathfrak{m}')$ are in duality by the form, so the square of this determinant is the quotient of the determinants on $\mathfrak{m}'$ and on $\mathfrak{m}$. With \eqref{eq:w0} this shows that $T_1^d$ acts on the coinvariant line of $\exp(\mathfrak{m}\oplus\mathfrak{l}_\gamma)$ by $|\det(\operatorname{Ad}(z)|\mathfrak{m})|^{1/2}$, for every such $\mathfrak{m}$.

The roots $\beta$ with $\langle\beta,\gamma^\vee\rangle=1$ come in four pairs $\beta$, $\gamma-\beta$. The values of $b$ on the two roots of a pair are even and add up to $\langle\gamma,b\rangle=2$, so exactly one is positive, and it is at least $2$. Hence $\mathfrak{w}_+$ is a Lagrangian subspace, sum of root spaces, and $\exp(\mathfrak{w}_+\oplus\mathfrak{l}_\gamma)\subset V_b$. So $(\Omega_{\min})_{V_b,\psi_d}$ is a quotient of the line for $\mathfrak{m}=\mathfrak{w}_+$, compatibly with $T_1^d$.
\end{proof}
\needspace{10\baselineskip}
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}\addcontentsline{toc}{section}{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\subsection*{Versions}
A first version, a single paper \cite{Jas26v1} that this paper, \cite{Jas26b} and \cite{Jas26d} replace, was posted on December 30, 2026.

\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}